\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{microtype,booktabs,array}
\usepackage[hmargin=27mm,top=26mm,bottom=23mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{00615D}
\definecolor{muted}{HTML}{475663}
\usepackage[unicode,bookmarksnumbered,colorlinks,
  linkcolor=link,citecolor=link,urlcolor=link,
  pdftitle={Optimal blow-up rates and spectral regularity for the classical Kirchhoff string},
  pdfauthor={Jianuo Xu},
  pdfsubject={Analysis of PDEs, nonlinear waves, spectral regularity},
  pdfcreator={},pdfproducer={}]{hyperref}

\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{intersectiontext}{22C2}
  \pdfglyphtounicode{intersectiondisplay}{22C2}
  \newcommand{\mapdelimiters}[1]{%
    \pdfglyphtounicode{parenleft#1}{0028}%
    \pdfglyphtounicode{parenright#1}{0029}%
    \pdfglyphtounicode{bracketleft#1}{005B}%
    \pdfglyphtounicode{bracketright#1}{005D}%
    \pdfglyphtounicode{braceleft#1}{007B}%
    \pdfglyphtounicode{braceright#1}{007D}%
    \pdfglyphtounicode{radical#1}{221A}%
  }
  \mapdelimiters{big}\mapdelimiters{Big}
  \mapdelimiters{bigg}\mapdelimiters{Bigg}
\fi
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}

\newcommand{\HH}{\mathcal H}
\newcommand{\ee}{\mathrm e}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\rot}{\mathcal R}
\newcommand{\op}{\operatorname}
\newcommand{\mt}{\mathsf T}
\newcommand{\D}{\mathcal D}
\newcommand{\eps}{\varepsilon}

\numberwithin{equation}{section}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\rad}{\mathcal R}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\ttt}[1]{\texttt{\small #1}}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Optimal blow-up rates and spectral regularity\\[3pt]
for the classical Kirchhoff string\par}
\vspace{10pt}
{\large Jianuo Xu\par}
\end{center}
\begin{abstract}
For each real $s>1$ we construct a smooth solution of the unforced
classical Kirchhoff equation on a bounded string whose initial data
have finite positive Gevrey-$s$ radius and whose
$D(A)\times D(A^{1/2})$ norm grows like $(T-t)^{-s/(s-1)}$.
More generally, for the spectral weight
$n^\gamma\log^b(\ee+n)$, $0<\gamma<1$ and $b\in\R$, the rate is
$(T-t)^{-1/(1-\gamma)}\log^{b/(1-\gamma)}(1/(T-t))$.
We obtain two-sided estimates throughout the approach to $T$, for
all positive spectral moments of the same solution. A frequency cutoff
depending on the integrated squared norm gives matching lower bounds
for every smooth solution with the prescribed positive initial radius
and unbounded norm. The bounds hold
eventually for the integral and along a sequence for the norm.
We give a general realization criterion in terms of the weight on
geometric frequency intervals. The criterion also gives optimal rates
at every finite depth of iterated logarithms. The initial pair, the smooth orbit
and the smooth weak terminal trace have common positive lower and
finite upper bounds on their spectral radii, despite a strict loss
of energy at the trace.
\end{abstract}
\normalsize

\begingroup
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup
\clearpage
\section{Sharp rates on the integer spectrum}\label{sec:results}

How slowly can a smooth string develop a singularity if one prescribes
the decay of its initial Fourier coefficients? The issue already arises
for the tension law $1+S$, with $S$ the squared $L^2$ norm of the slope.
Energy conservation keeps the wave speed in a compact subinterval of
$(0,\infty)$. A high mode must therefore spend time gaining energy
from an initially small amplitude. We quantify this constraint, and
construct solutions that attain the resulting growth orders.

We study real solutions of
\begin{equation}\label{eq:string}
 u_{tt}+\left(1+\int_0^\pi |u_x(t,x)|^2\dd x\right)Au=0,
 \quad u(t,0)=u(t,\pi)=0,\quad (u,u_t)|_{t=0}=(u_0,u_1),
\end{equation}
where $A$ is the positive Dirichlet Laplacian on $(0,\pi)$. Smoothness
on $[0,T)$ includes all derivatives up to the boundary on each compact
time interval, with right derivatives at zero. Use Lebesgue measure and
the orthonormal basis $e_n(x)=\sqrt{2/\pi}\sin(nx)$, $n\ge1$. For a
state $z=(q,v)$ let $q_n,v_n$ be its coefficients and write
\[
 E_n(z)=n^2 q_n^2+v_n^2,\qquad
 \HH(z)=\|v\|_2^2+\|q_x\|_2^2+\tfrac12\|q_x\|_2^4 .
\]
The latter is twice the conserved energy. With $z(t)=(u(t),u_t(t))$
let $p_n(t)=v_n(t)=\langle u_t(t),e_n\rangle$ and
$\mathcal E_n(t)=E_n(t)=E_n(z(t))$. With $h=T-t$ we use
\begin{align}
 Z_\sigma(t)&=\sum_{n\ge1} n^{4\sigma} E_n(z(t))
 =\|A^{1/2+\sigma}u(t)\|_2^2+\|A^\sigma u_t(t)\|_2^2,\label{eq:Z}\\
 M(t)&=\sqrt{Z_{1/2}(t)},\qquad I(h)=\int_0^{T-h}M(t)^2\dd t.\label{eq:mass}
\end{align}
For a weight $\phi$ on positive frequencies set
\begin{equation}\label{eq:radius}
 G_{\phi,r}(z)=\sum_{n\ge1}\ee^{2r\phi(n)}E_n(z),\qquad
 \rad_\phi(z)=\sup\{r\ge0:G_{\phi,r}(z)<\infty\}.
\end{equation}
We require actual convergence for membership. The radius of a
finite-energy state lies in $[0,\infty]$. We make no convention
about convergence at a finite positive endpoint. The weight acts on
$n$, the square root of the eigenvalue. All comparisons $f\asymp g$
mean $c g\le f\le Cg$ with constants $0<c\le C<\infty$ throughout
the indicated range, eventually in the case of a limit.

\subsection{The power and the logarithm}

Let $0<\gamma<1$ and $b\in\R$. Define
\begin{equation}\label{eq:parameters}
 \phi_{\gamma,b}(x)=x^\gamma\log^b(\ee+x),\quad
 P=\frac1{1-\gamma},\quad k=2P-1,\quad
 f(h)=h^{-P}\log^{bP}(1/h)
\end{equation}
for $x>0$ and $0<h<1$. In comparisons of weights we use
the same formula for $\phi_{\delta,d}$ for all
$(\delta,d)\in\R^2$. In particular $k=(1+\gamma)/(1-\gamma)$
and $hf(h)^2=h^{-k}\log^{2bP}(1/h)$.

\begin{theorem}[Attainment]\label{thm:power}
For each $(\gamma,b)$ as above there are real data and a unique
maximal smooth solution of \eqref{eq:string} with finite lifetime
$T>0$ such that
\begin{equation}\label{eq:attainment}
 M(T-h)\asymp f(h),\quad I(h)\asymp hf(h)^2,\quad
 Z_\sigma(T-h)\asymp f(h)^{4\sigma}\quad(\sigma>0).
\end{equation}
The same solution works for all real $\sigma>0$. The estimates hold
for every sufficiently small $h>0$, with constants and a threshold
that may depend on $\sigma$.

In $H^1_0(0,\pi)\times L^2(0,\pi)$ the trajectory has a weak limit
$z_*=(u_*,v_*)$ as $t\uparrow T$. Both components have smooth
representatives vanishing at the endpoints and belong to every
spectral power domain. We have
\begin{equation}\label{eq:loss}
 \HH(z(t))=\HH(z(0))=2\,002\,000,\qquad
 \HH(z(0))-\HH(z_*)\ge1\,001\,000 .
\end{equation}
No sequence of states at times tending to $T$ converges strongly.

There are constants $0<r_0<r_1<\infty$ such that every
$z\in\{z(t):0\le t<T\}\cup\{z_*\}$ satisfies
\begin{equation}\label{eq:common}
 G_{\phi_{\gamma,b},r_0}(z)<\infty,\quad
 G_{\phi_{\gamma,b},r}(z)=\infty\quad(r\ge r_1),\quad
 r_0\le\rad_{\phi_{\gamma,b}}(z)\le r_1.
\end{equation}
At these same states and for every $r>0$, the sum for
$\phi_{\delta,d}$ converges if $(\delta,d)<(\gamma,b)$ in
lexicographic order and diverges if $(\delta,d)>(\gamma,b)$.
All times strictly before $T$ have identical sets of admissible
radii, including any critical endpoint.
\end{theorem}

\begin{theorem}[Necessary growth]\label{thm:necessary}
Let $u$ be any smooth solution of \eqref{eq:string} on $[0,T)$,
$0<T<\infty$, with $M$ unbounded. Suppose
$G_{\phi_{\gamma,b},r}(z(0))<\infty$ for some $r>0$. Put
$E_0=\HH(z(0))$ and
\begin{equation}\label{eq:constant}
 B=\left(\frac{k}{E_0}\right)^k(4rP^b)^{k+1}.
\end{equation}
Then $E_0>0$ and
\begin{equation}\label{eq:necessary}
 \liminf_{h\downarrow0}\frac{I(h)}{h f(h)^2}\ge B,\qquad
 \limsup_{h\downarrow0}\frac{M(T-h)}{f(h)}\ge\sqrt{kB}.
\end{equation}
\end{theorem}

The first inequality gives an eventual bound with any smaller
constant. The second gives arbitrarily late peaks with any smaller
constant. We make no assertion of a universal pointwise lower
bound at this scale for $M$ from the initial radius alone. These statements allow infinite limits. If the true
radius is finite and positive, one may use it for $r$ in
\eqref{eq:constant} by taking a limit from below. An infinite radius
forces both limits in \eqref{eq:necessary} to be infinite. Together
the two theorems give optimal powers and logarithms for $M$ and $I$.
They leave open the best attainable leading constants.

\begin{corollary}[All Gevrey orders]\label{cor:gevrey}
For every real $s>1$ there is a solution as in
Theorem~\ref{thm:power} with finite positive radius for $n^{1/s}$,
satisfying
\[
 M(T-h)\asymp h^{-s/(s-1)},\qquad
 I(h)\asymp h^{-(s+1)/(s-1)},\qquad
 Z_\sigma(T-h)\asymp h^{-4\sigma s/(s-1)}\quad(\sigma>0).
\]
At every state in \eqref{eq:common} all positive radii work for each
order $s'>s$, and none works for $0<s'<s$. Every smooth solution
with positive Gevrey-$s$ radius and unbounded $M$ in finite time
satisfies
\[
 \limsup_{h\downarrow0} h^{s/(s-1)}M(T-h)>0,\qquad
 \liminf_{h\downarrow0} h^{(s+1)/(s-1)}I(h)>0 .
\]
\end{corollary}
\begin{proof}
Take $\gamma=1/s$ and $b=0$. Then $P=s/(s-1)$ and
$k=(s+1)/(s-1)$. The order comparison reverses when passing from
$s'$ to $1/s'$.
\end{proof}

\subsection{Beyond a single power law}

The mechanism controlling these rates can be stated in terms of
two scalar quantities. For a positive increasing weight they are
\[
 W(x)=\frac{\phi(x)}{x},\qquad
 F_\phi(x)=\int_x^\infty W(y)\frac{\dd y}{y}.
\]
On a geometric frequency grid, $W$ describes the lengths of
successive intervals and $F_\phi$ their tails.
Theorem~\ref{thm:schedule} gives a sufficient condition for
$T-t\asymp F_\phi(M(t))$ and for all moment comparisons on one
partition. Theorem~\ref{nat:theorem} expresses that condition
directly in terms of $\phi$. Proposition~\ref{nat:plateau} shows
why convergence of the integral alone leaves a difficulty for this
construction.

The necessary estimates are independent of the construction.
A moving frequency cutoff relates $I(h)$ to $N\phi(N)$.
Theorems~\ref{nec:general} and~\ref{asm:both} allow arbitrary
integer weights by using a monotone lower bound for the cost in
the high frequencies. Under one strict upper dilation bound,
Theorem~\ref{dil:theorem} gives matching estimates in terms of the
ordinary inverse $F_\phi^{-1}$. To construct the example in that
theorem we also require a lower dilation bound.
Theorem~\ref{iv:matching} gives a comparison using only the samples
at the actual frequencies, including when $\phi$ has no monotonicity
or measurability. For more slowly
decreasing tails, comparability at the level of $F_\phi$ can lose
information under inversion.

\begin{theorem}[Near the analytic boundary]\label{thm:doubles}
For
\[
 \phi(x)=\frac{x}{\log(\ee+x)\,[\log\log(\ee^{\ee}+x)]^q},
 \qquad q>1,
\]
there is a maximal smooth solution with all the energy and trace
conclusions of Theorem~\ref{thm:power}, with the common radius
bounds \eqref{eq:common} for this $\phi$, and with
\[
 \log\log M(T-h)\asymp\log\log Z_\sigma(T-h)
     \asymp\log\log I(h)\asymp h^{-1/(q-1)}
     \qquad(\sigma>0).
\]
More generally, use one factor each of the first $n$ iterated
logarithms and the $q$th power of the next one in the denominator,
with the low-frequency convention in \eqref{sch:iter-def}.
For each integer $n\ge0$ the same assertions hold with $n+1$
logarithms on each of the three quantities. At each depth, a smooth solution with positive initial radius
and unbounded $M$ on a finite interval $[0,T)$ requires $q>1$. In that range
the stated growth orders of the iterated logarithms of $I$ and
$M$ are necessary in the lower-limit and upper-limit senses,
respectively.
\end{theorem}

The proof, including the dependence on the radius, is in
Section~\ref{iv:section}. The comparison is at the specified
logarithmic depth. For instance, a factor of two in $\log\log M$
would square $\log M$.

There is a further distinction between the two ends of a trajectory.
Theorem~\ref{nec:defect-rates} strengthens \eqref{eq:necessary}
using the energy lost at the weak limit. For any smooth solution
with $M$ unbounded on $[0,T)$, a positive terminal radius for
$\phi_{\gamma,b}$ gives a pointwise lower bound for every positive
moment. This uses no weighted assumption on the initial data.
See Corollary~\ref{weak:power}.

Even in the absence of weighted data,
any smooth solution with $M$ unbounded on a finite interval satisfies
\[
 \liminf_{h\downarrow0}\sqrt h\,Z_{1/8}(T-h)>0,\qquad
 h^{4\sigma}Z_\sigma(T-h)\longrightarrow\infty
 \quad(\sigma>1/8).
\]
In particular $hM(T-h)\to\infty$. See Theorems~\ref{asm:critical}
and~\ref{asm:prefix}.
The exponents $s/(s-1)$ in Corollary~\ref{cor:gevrey} decrease to
one, ruling out any uniform power improvement for this class.

The terminal state also detects boundedness. It suffices that
it retain the full energy and have finite $Z_{1/8}$, and both
conditions are necessary (Theorem~\ref{asm:trace}). Even with
energy loss, the weak terminal velocity is the strong left
derivative in $L^2$ of the displacement extended to $T$
(Theorem~\ref{nec:terminal-derivative}).

\subsection{Earlier results}

Theorem and equation numbers below refer to the listed arXiv
versions when available.

Arosio and Panizzi \cite[Theorem~2.1]{AP} give local existence and
uniqueness in the Dirichlet scale starting at
$D(A^{3/4})\times D(A^{1/4})$. A finite maximal time forces
$\limsup_{t\uparrow T} Z_{1/4}(t)=\infty$
\cite[Theorem~A, (2.3)]{GGalmost}. Additional decay of the initial
Fourier coefficients can preclude such a time. Nishihara
\cite[Lemma~4 and Theorems~2--3]{Nishihara} treated a weight of order
$n/\log n$. Ghisi and Gobbino \cite[(2.1), Theorem~2.1]{GGqa} removed
the convexity requirement. For the present law their criterion gives
global existence if $\phi$ is continuous, nonnegative and strictly
increasing on $[0,\infty)$ and
\[
 \int_1^\infty \frac{\phi(y)}{y^2}\,dy=\infty,\qquad
 \sum_{n\ge1} n\exp(r_0\phi(n))E_n(0)<\infty
 \quad\text{for some }r_0>0.
\]
Their spectral variable is the square root of the eigenvalue. The
factor $n$ comes from the exponents $3/4$ and $1/4$. When
$\log n=o(\phi(n))$, reducing the radius absorbs this factor.
Changing finitely many weights leaves the convergence set unchanged
at every radius.

There is a separate question of guaranteeing a long interval of
existence from quantitative bounds on the data. For the Cauchy
problem on Euclidean space see Matsuyama and Ruzhansky
\cite[Theorem~1]{MR} and Matsuyama and Neyt
\cite[Theorem~1.1]{MN}. For the same Dirichlet string studied here,
Liu and Xiang \cite[Theorem~1.2]{LX} prove long-time stability on
sets of small Gevrey or analytic data of asymptotically full measure
in their Gaussian model. Our question concerns growth near a finite
singular time and the construction of individual data that attain it.

The idea of assigning durations to transfers at successive
geometric frequencies already appears in Ghisi and Gobbino
\cite[Theorem~2.3, (3.23)]{GGroad}. Assuming an exponentially
asymptotic two-mode connection, they join truncated copies of it
using an external force. For frequencies $\lambda^k$ and
$\lambda^{k+1}$, the bound for the squared Gevrey norm of the force
contains the exponential factor
$\exp(r\lambda^{(k+1)/s}-A_2\lambda^k S_k)$.
Taking $S_k=(k+1)^{-2}$ makes the durations summable and gives a
force continuous into every spatial Gevrey class of order $s>1$
at every positive radius. The data occupy one mode. The same
authors \cite[Theorem~1.1, Corollary~8.1 and Remark~8.2]{GGbill}
construct the required connection for a specially chosen smooth
positive law and obtain a forced example on a geometric spectrum.
The blow-up assertions in \cite[(2.7)]{GGroad} and
\cite[(8.4)]{GGbill} concern upper limits. Here the law is $1+S$,
the spectrum consists of the integer sine frequencies, and the
small high-frequency components must be present in the initial
state of a single unforced solution.

For this very string, Xu \cite[Propositions~2--3, Theorem~1 and
the estimate following it]{Xu} certified a finite chain of
transverse connections and obtained a solution with
$M(T-h)\asymp h^{-1}\log^2(1/h)$. A second paper
\cite[Sections~3--8]{XuG} developed the estimates for long waits used below.
Its Theorem~1 gives a family with finite positive radius for
$n/\log^p(\mathrm e+n)$, $p>1$, and
$\log Z_\sigma(T-h)\asymp h^{-1/(p-1)}$. Its Theorem~9 proves the
necessary Gevrey growth estimates. Section~10.1 gives a separate
solution attaining the power $M(T-h)\asymp h^{-3/2}$ at order three.
Membership of the latter data in orders above three gives only
this same rate. The issue here is to attain the critical rate for
each prescribed order and to resolve the logarithmic factors.

\paragraph{Related energy estimates.}
For a prescribed propagation speed, Ghisi and Gobbino
\cite[Theorem~2.3 and Remark~2.9]{GGloss} quantify the loss of
regularity by balancing two time intervals. A weighted frequency
split for the nonlinear equation occurs in
\cite[Proposition~3.3]{GGqa} and \cite[(2.11)]{GGalmost}.
For the second-order cancellation compare Tarama
\cite[\S3, (3.4)]{Tarama} and Ghisi and Gobbino
\cite[\S3.1, (3.3)--(3.7)]{GGenergy}. We use the modal estimate
of \cite[(9.2)]{XuG}, which integrates the logarithmic derivative of
a positive energy. The new step in the necessary estimate is the
choice of the cutoff and the conversion of its time dependence
into bounds at a prescribed spectral weight.

\section{From spectral weights to waiting times}\label{sec:schedules}

Divide the frequencies into intervals with ratio $a>1$. At level
$j$ an oscillator makes one return in time comparable to $a^{-j}$,
up to a common change of time unit. A transfer by a factor of order
$\exp(c\phi(a^j))$ therefore suggests spending time of order
$\phi(a^j)/a^j$ there. A constraint comes from all the other
oscillators. Their cumulative gains on both sides of the active
interval must remain small compared with the prescribed exponential
decay. We state the scalar condition that will control those gains.

\subsection{A realization theorem}\label{subsec:schedule}

Let $w_0=1$, $w_j>0$, $\sum_{j\ge0}w_j<\infty$ and
\[
 d w_j\le w_{j+1}\le w_j,\qquad ad>1 .
\]
We say that $w$ represents $\phi$ on this grid if
\begin{equation}\label{nat:window}
 \phi(x)\asymp a^j w_j \qquad (Va^j\le x\le Ua^j)
\end{equation}
for every fixed $0<V\le U<\infty$, uniformly in $j\ge0$ and $x$.
Weights given on $[1,\infty)$ may be extended constantly below one.
For $p=1,2$ consider the condition $\mathcal C_p$
\begin{equation}\label{sch:test}
 \lim_{J\to\infty}\sup_{\ell\ge0}
 \frac{\displaystyle\sum_{j\ge0}\min\{1,(J^2a^\ell w_j)^p\}}
      {J^2 a^\ell w_\ell}=0 .
\end{equation}
All sums in this test may equivalently be taken over arbitrary
finite subsets with a uniform bound. Inserting a fixed $Z\ge0$ as a
factor of $J^2a^\ell w_j$ costs at most $\max(1,Z^p)$.
Clearly $\mathcal C_1$ implies $\mathcal C_2$.

\begin{theorem}[Realization]\label{thm:schedule}
There is a number $1<a<18/5$ with the following property.
Suppose $w$ represents $\phi$ and satisfies $\mathcal C_2$.
There is a unique maximal smooth solution for some real data of
\eqref{eq:string}, with finite lifetime $T>0$, a smooth weak limit
in the energy space with both components in all power domains,
the energy and loss in \eqref{eq:loss}, and no strongly convergent
sequence of states tending to the terminal time. It satisfies
\eqref{eq:common} with $\phi$ in place of $\phi_{\gamma,b}$, and
all spectral summability tests with arbitrary nonnegative weights
agree at all times before $T$.

There is a partition $0=t_0<t_1<\cdots\uparrow T$ such that
\begin{align}
 t_{j+1}-t_j&\asymp w_j,\qquad
 T-t\asymp\sum_{k\ge j} w_k
        &&(t_j\le t\le t_{j+1}), \label{eq:partition}\\
 M(t)&\asymp a^j,\qquad
 Z_\sigma(t)\asymp a^{4\sigma j}
        &&(t_j\le t<t_{j+1},\ \sigma>0).\label{eq:bandrate}
\end{align}
The same partition works on replacing $w_j$ in \eqref{eq:partition}
by $\phi(Ra^j)/(Ra^j)$ for any fixed $R>0$. If $\phi$ is eventually
positive and nondecreasing, then as $t\uparrow T$
\begin{equation}\label{eq:cont-clock}
 T-t\asymp F(M(t)),\qquad
 F(x)=\int_x^\infty\frac{\phi(y)}{y^2}\dd y .
\end{equation}
\end{theorem}

The proof occupies Sections~\ref{sec:finite}--\ref{sec:limit}.
We first deduce the power and logarithm laws and give two ways to
check the hypotheses. They involve only scalar functions, even
though the number $a$ is fixed by a transverse connection in a
finite-dimensional Hamiltonian system.

\subsection{Powers with arbitrary logarithmic correction}

\begin{proof}[Proof of Theorem~\ref{thm:power} from Theorem~\ref{thm:schedule}]
Fix $a>1$. Set
\begin{equation}\label{eq:plprofile}
 w_j=a^{(\gamma-1)j}\left(\frac{L+j}{L}\right)^b,\quad
 d=a^{\gamma/2-1},\quad D=a^{(\gamma-1)/2}.
\end{equation}
The consecutive ratio is $a^{\gamma-1}(1+1/(L+j))^b$.
Since $1/a<d<a^{\gamma-1}<D<1$, taking $L>0$ sufficiently large
puts every ratio in $[d,D]$ by continuity at one. This includes
$b=0$ and negative $b$. The sequence is summable with
$\sum_{k\ge j}w_k\asymp w_j$. It satisfies even $\mathcal C_1$.
Indeed, split its numerator at $j=\ell+m$. The first $\ell+m$
terms cost at most $\ell+m$, and the rest cost at most
$J^2a^\ell w_\ell D^m/(1-D)$. The first part divided by the
denominator tends to zero uniformly in $\ell$ for fixed $m$,
since $a^\ell w_\ell\ge(ad)^\ell$. Then let $m\to\infty$.

On the intervals in \eqref{nat:window},
$\log(\ee+x)\asymp L+j$. For the upper bound use
$\log(\ee+x)\le\log(\ee+U)+j\log a$, and for the lower bound
use $\max(1,\log V+j\log a)$. A fixed real power of the ratio
is bounded above and away from zero. Thus
$\phi_{\gamma,b}(x)\asymp a^j w_j$ on the entire window, including
the first generations. We need no monotonicity correction at small
frequencies.

Now take the grid in Theorem~\ref{thm:schedule}. On its $j$th
interval, writing $h=T-t$, we have
\[
 h\asymp a^{-(1-\gamma)j}(L+j)^b,\qquad
 \log(1/h)=(1-\gamma)j\log a-b\log(L+j)+O(1).
\]
The second expression is comparable with $L+j$ as $j\to\infty$.
Raising the first comparison to the power $-P$ gives
$a^j\asymp h^{-P}\log^{bP}(1/h)$. The estimates for $M$ and
all $Z_\sigma$ follow from \eqref{eq:bandrate}. To check the
integral, write $G(h)=hf(h)^2$. We have $G(h)\to\infty$ and
\[
 -G'(h)=f(h)^2\left(k+\frac{2bP}{\log(1/h)}\right).
\]
Since $k>0$, integration of $-I'(h)=M(T-h)^2\asymp-G'(h)$
to a fixed small upper endpoint proves $I\asymp G$.

It remains to check the order comparisons. The quotient
$\phi_{\delta,d}/\phi_{\gamma,b}$ tends to zero for a strictly
smaller pair, by domination of each fixed logarithmic power by
any positive power of $x$. Thus for every fixed $r>0$,
$r\phi_{\delta,d}(n)\le r_0\phi_{\gamma,b}(n)$ eventually.
For a larger pair the quotient tends to infinity, and eventually
$r\phi_{\delta,d}(n)\ge r_1\phi_{\gamma,b}(n)$. Comparison of
nonnegative series proves both assertions. Finitely many terms
affect neither test.
\end{proof}

\subsection{An intrinsic test at physical frequencies}\label{nat:section}

Write $W(x)=\phi(x)/x$ on $[1,\infty)$. The next criterion
allows one to decide whether the quadratic test applies without
finding the frequency ratio of the connection.

\begin{theorem}[Intrinsic criterion]\label{nat:theorem}
Let $\phi$ be positive and nondecreasing on $[1,\infty)$.
There is a profile as above satisfying \eqref{nat:window} and
$\mathcal C_2$ on some grid if and only if the following three
conditions hold.
\begin{align}
 &\exists b>1\quad \phi(bx)\ge2\phi(x) &&(x\ge1), \label{nat:growth}\\
 &\exists C>0\quad W(y)\le C W(x) &&(y\ge x\ge1),\label{nat:durations}\\
 &\forall\varepsilon>0\ \exists B>0\quad
    \log y\ge B\phi(x)\ \Longrightarrow\
       (\log y)W(y)\le\varepsilon W(x) &&(x,y\ge1).\label{nat:tail}
\end{align}
In this case a profile exists for every $a>1$, and
$\int_1^\infty\phi(y)y^{-2}\,dy<\infty$. The equivalence concerns
the scalar test used in the construction. It gives no obstruction to
other mechanisms of singularity formation.
\end{theorem}

\begin{lemma}\label{nat:discrete}
For a normalized profile, $\mathcal C_2$ is equivalent to
\begin{equation}\label{nat:weak}
 \forall\varepsilon>0\ \exists B>0\ \forall\ell,j\ge0,\qquad
 j\ge B a^\ell w_\ell
 \ \Longrightarrow\ (j+1)w_j\le\varepsilon w_\ell .
\end{equation}
\end{lemma}
\begin{proof}
Given $\varepsilon>0$, choose $Q>0$ so the ratio in $\mathcal C_2$
is at most $\varepsilon$ for every $J\ge Q$. Whenever
$J^2a^\ell w_j\ge1$, each index through $j$ contributes one. Thus
$j+1\le\varepsilon J^2a^\ell w_\ell$. In particular
$j\ge\varepsilon Q^2a^\ell w_\ell$ forces $Q^2a^\ell w_j<1$.
Now take $J=(a^\ell w_j)^{-1/2}>Q$. The same prefix estimate gives
\eqref{nat:weak} with $B=\varepsilon Q^2$.

Conversely, for $\delta>0$ use \eqref{nat:weak} with
$\varepsilon=\delta/4$. Set $Y=\varepsilon J^2 a^\ell w_\ell$.
Since $a^\ell w_\ell\ge(ad)^\ell\ge1$, we have $Y\ge1$ and
$Y\ge B a^\ell w_\ell$ simultaneously for all $\ell$ once $J$ is
large enough. Put $n=\lceil Y\rceil$. The first $n$ terms cost
at most $2Y$. For $j\ge n$ we have $J^2 a^\ell w_j\le Y/(j+1)$.
The remaining sum is at most $2Y$, by summing
\[
 \frac{Y^2}{(j+1)^2}
 \le 2Y^2\left(\frac1{j+1}-\frac1{j+2}\right).
\]
The total is at most $4Y=\delta J^2a^\ell w_\ell$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{nat:theorem}]
\emph{Reading the conditions from a grid.}
From \eqref{nat:window} choose $c,C_1>0$ so that
\begin{equation}\label{nat:cell}
 c a^j w_j\le\phi(x)\le C_1 a^j w_j,\qquad
 c w_j\le W(x)\le C_1 w_j\qquad (a^j\le x\le a^{j+1}).
\end{equation}
Monotonicity of $w_j$ gives \eqref{nat:durations} with $C=C_1/c$.
Choose $k\ge1$ with $c(ad)^k\ge2C_1$. The points $x,a^k x$ lie
in cells $k$ apart, and $a^{j+k}w_{j+k}\ge(ad)^k a^j w_j$.
This proves \eqref{nat:growth} with $b=a^k$.

Under \eqref{nat:cell} the two conditions \eqref{nat:weak} and
\eqref{nat:tail} are equivalent. Indeed, take $x,y$ in cells
$\ell,j$ respectively. If $B$ works in \eqref{nat:weak} at
tolerance $\eta>0$, the inequality
$\log y\ge (B+1)c^{-1}(\log a)\phi(x)$ implies
$j+1\ge (B+1)a^\ell w_\ell$, hence $j\ge B a^\ell w_\ell$.
Then
\[
 (\log y)W(y)\le C_1(\log a)(j+1)w_j
 \le \eta C_1 c^{-1}(\log a)W(x).
\]
Conversely, if $B$ works in \eqref{nat:tail} at tolerance $\eta$,
take $x=a^\ell$, $y=a^j$ and $j\ge(1+BC_1/\log a)a^\ell w_\ell$.
Now $j\ge1$ and $\log y\ge B\phi(x)$. This gives
$(j+1)w_j\le 2\eta C_1 w_\ell/(c\log a)$. The constants multiplying
$\eta$ are independent of the indices and of $B$.

\emph{Summability from the tail condition.}
Assume \eqref{nat:growth}--\eqref{nat:tail} and fix any $a>1$.
By \eqref{nat:durations}, $\phi(x)\le Ax$ for $x\ge1$ with
$A=C\phi(1)$. Put $u_j=W(a^j)$ and take an integer $m>a$.
In \eqref{nat:tail} use $\varepsilon=(\log a)/(2m)$ and choose an
integer $n\ge1$ with $n\log a\ge BA$. For $N_\ell=nm^\ell$ we have
\[
 j\ge N_\ell
 \ \Longrightarrow\ j\log a\ge B\phi(a^\ell)
 \ \Longrightarrow\ j u_j\le\frac{u_\ell}{2m}.
\]
Thus $\sum_{N_\ell\le j<N_{\ell+1}}u_j\le u_\ell/2$. With
$S_k=\sum_{j<k}u_j$, summing over $\ell<k$ gives
$S_k\le S_{N_k}\le S_n+S_k/2$. This proves summability without
using any infinite sum in the estimate. On each interval
$[a^j,a^{j+1}]$ the integral of $\phi(y)y^{-2}$ is at most
$(a-1)u_{j+1}$ by monotonicity. Its convergence follows.

\emph{Building the profile.}
Choose $k\ge1$ with $a^k\ge b$ and put
\[
 S'_j=\sup_{n\ge0} a^{-n}\phi(a^{j+n}).
\]
The term $n=0$ and \eqref{nat:durations} give
$\phi(a^j)\le S'_j\le C\phi(a^j)$. Each term increases weakly in $j$.
Applying \eqref{nat:growth} term by term gives the first inequality in
\[
 2 S'_j\le S'_{j+k}\le a^k S'_j.
\]
The second follows by restricting the supremum to indices at least
$k$ in $S'_j$. Take the geometric mean
$G_j=(\prod_{i=0}^{k-1}S'_{j+i})^{1/k}$. Then
\[
 \phi(a^j)\le G_j\le C a^k\phi(a^j),\qquad
 \frac{G_{j+1}}{G_j}=\left(\frac{S'_{j+k}}{S'_j}\right)^{1/k}
       \in[2^{1/k},a].
\]
Consequently $w_j=G_j/(G_0a^j)$ is normalized, summable by the
preceding step, nonincreasing, and has the required lower ratio
$d=2^{1/k}/a$.

Finally \eqref{nat:durations} yields
$\phi(2x)\le 2C\phi(x)$ for $x\ge1$. Iterating this bound and
using monotonicity compares weight values at arguments in any fixed
ratio interval. For the part below one the constant extension gives
the same conclusion. Hence \eqref{nat:window} holds, and the
equivalence proved after \eqref{nat:cell} gives \eqref{nat:weak}.
Lemma~\ref{nat:discrete} finishes the proof.
\end{proof}

\begin{corollary}[Weights with oscillations]\label{nat:oscillations}
For an arbitrary real function $\phi$ on $[1,\infty)$, existence of
a representing profile satisfying $\mathcal C_2$ on one grid is
equivalent to its existence on every grid and
to $\phi(1)>0$ together with
\eqref{nat:growth}--\eqref{nat:tail}.
\end{corollary}
\begin{proof}
The argument from a grid used only \eqref{nat:cell} and the
profile properties. For the converse, iterating \eqref{nat:growth}
from one gives $\phi(b^k)>0$. For each $y\ge1$ choose $b^k\ge y$.
By \eqref{nat:durations}, $W(y)>0$. If $1\le x\le y$, take the
first $z=b^n x>y$, so $z\le by$. Then
$\phi(x)\le\phi(z)\le C b\,\phi(y)$. Consequently
\[
 \psi(y)=\sup_{1\le t\le y}\phi(t),\qquad
 \phi(y)\le\psi(y)\le D\phi(y),\qquad D=Cb,
\]
defines a positive nondecreasing weight. It satisfies
$\psi(by)\ge2\psi(y)$ by taking a supremum over $bt$.
The duration bound holds for $\psi$ with constant $DC$.
Condition \eqref{nat:tail} holds for $\psi$ by using tolerance
$\varepsilon/D$ for $\phi$, since $B\psi(x)\ge B\phi(x)$.
Apply Theorem~\ref{nat:theorem} to $\psi$ and use the comparison
to recover \eqref{nat:window} for $\phi$. Thus the schedule can
be found with a monotone majorant while the radius is tested with
the original values $\phi(n)$. No measurability of $\phi$ is needed
for this discrete conclusion. The series $\sum_{j\ge0}W(a^j)$
converges on every grid by comparison with the series for $\psi$.
If $\phi$ is measurable then
$\int_1^\infty \phi(y)y^{-2}\,dy<\infty$ by the same comparison.
\end{proof}

\subsection{Which part of the phase test is restrictive?}\label{fb:count}

Write $\mathcal C_r$ for \eqref{sch:test} with exponent $r>1$.
Call an index $j$ heavy for $\ell$ at scale $X$ if
$X a^\ell w_j\ge1$. The issue is how many such indices remain
after deleting a band around $\ell$.

\begin{proposition}\label{fb:count-iff}
Under the profile hypotheses, each $\mathcal C_r$ with $r>1$
is equivalent to $\mathcal C_2$. They are also equivalent to the
following condition. For every $\varepsilon>0$ one can choose
$K\in\N$ and find arbitrarily large integers $J$ such that
\[
 \#\{j>\ell+K:J^2 a^\ell w_j\ge1\}
 \le\varepsilon J^2a^\ell w_\ell
 \qquad\text{for all }\ell\ge0.
\]
In particular, under \eqref{nat:window} this last condition is
equivalent to \eqref{nat:tail}.
\end{proposition}

\begin{proof}
Any $\mathcal C_r$ gives the count bound, even with all $j\ge0$.
Conversely, fix $\eta>0$ and use the count bound with
$\varepsilon=\eta/(2a)$. Since
\[
 \ell+K+1\le\bigl(K+1+(ad-1)^{-1}\bigr)a^\ell w_\ell
\]
by $(ad)^\ell\ge1+\ell(ad-1)$, we can choose one good $J$ so
large that adding the omitted indices gives
\[
 N_\ell(Y):=\#\{j\ge0:Y a^\ell w_j\ge1\}
   \le(\eta/a)Y a^\ell w_\ell,\qquad Y=J^2.
\]
For any real $X\ge Y$ choose $m\ge0$ with
$a^m\le X/Y<a^{m+1}$. Then
\[
 N_\ell(X)\le N_{\ell+m+1}(Y)
 \le(\eta/a)Y a^{\ell+m+1} w_{\ell+m+1}
 \le\eta X a^\ell w_\ell.
\]

Fix $r>1$ and a finite set of indices. Let $S_\ell(X)$ be the sum
of $\min\{1,(X a^\ell w_j)^r\}$ on this set. Splitting at phase
$1/2$ gives
\[
 S_\ell(X)\le N_\ell(2X)+2^{-r}S_\ell(2X).
\]
Iterate this inequality at $X,2X,\ldots$ and divide by
$X a^\ell w_\ell$. The remainder tends to zero since the sum
is bounded by the cardinality of the fixed set. This gives
\[
 \frac{S_\ell(X)}{X a^\ell w_\ell}
 \le 2\eta\sum_{k\ge0}2^{(1-r)k}
 =\frac{2\eta}{1-2^{1-r}}
 \qquad(X\ge Y).
\]
The bound is uniform in the finite set and in $\ell$. Letting
$\eta$ decrease proves $\mathcal C_r$. The last equivalence follows
from the comparison between \eqref{nat:weak} and \eqref{nat:tail}.
\end{proof}

Thus improving only the exponent of the small phases cannot
enlarge this class of profiles while charging one unit per heavy
generation. A method which cancels such charges could have a
different range of applicability.
\begin{proposition}[A limitation of the test]\label{nat:plateau}
There is a strictly increasing, $1$-Lipschitz weight on $(0,\infty)$
with $\phi(2x)\ge\frac32\phi(x)$, $\phi(x)/x$ nonincreasing and
$\int_1^\infty\phi(x)x^{-2}\dd x<\infty$ for which no grid admits
a representing sequence satisfying $\mathcal C_2$.
\end{proposition}

\begin{proof}
Put $m_0=1$, $m_{n+1}=m_n+2^{m_n}+11$, $L_n=2^{m_n-n}$ and
\[
 U_j=\sum_{i\ge0}2^{-m_i}(3/4)^{(j-L_i)_+},\qquad w_j=U_j/U_0 .
\]
The $i$th summand costs at most $5\cdot 2^{-i}$ on summing over $j$.
Hence $w$ is summable, and $\frac34 w_j\le w_{j+1}\le w_j$.
For $i<n$ we have $m_n-L_i\ge5n$ by the recursion, and for $i\ge n$
we have $m_i\ge i+2n$. Since $(3/4)^5<1/4$, each summand at
$j=m_n$ is bounded by $2^{-i}4^{-n}$. Thus $U_{m_n}\le 2\cdot4^{-n}$.
On the other hand $2^{m_n}U_j\ge1$ for $0\le j<L_n$.
For every fixed $J^2\ge U_0$ the ratio in \eqref{sch:test} at
$a=2$ and $\ell=m_n$ is at least
\[
 \frac{L_n}{J^2 2^{m_n}w_{m_n}}\ge\frac{U_0}{2J^2}2^n .
\]

Interpolate by
\[
 \phi(x)=\sup_{j\ge0} w_j\min\{x,\sqrt{x}\,2^{j/2}\}.
\]
Monotonicity of $2^{j/2}w_j$ and of $1/w_j$ gives
$\phi(2^j)=2^jw_j$. Each term is $1$-Lipschitz. For $s\ge1$,
$\sqrt s\,\phi(x)\le\phi(sx)\le s\phi(x)$. Shifting the index
by one gives $\phi(2x)\ge\frac32\phi(x)$. Integrating on dyadic
intervals proves the stated convergence. This weight is represented
by $w$ on the dyadic grid. Any other representing sequence there
would be comparable with $w$, so the same diverging count, after
a fixed adjustment of $J$, excludes $\mathcal C_2$.
Theorem~\ref{nat:theorem} rules out every other grid.
\end{proof}

The integral condition is therefore weaker than the uniform phase
test, even under substantial regularity. Existence of a singular
solution for the weight in Proposition~\ref{nat:plateau} remains
outside this argument.

\subsection{Two tests for iterated logarithms}\label{sch:section}

Put $\ell(x)=\log\max\{\ee,x\}$, $\tau_0=1$ and
$\tau_{n+1}=\exp(\tau_n)$. For $q\in\R$ and $L>\tau_n$ set
\begin{equation}\label{sch:iter-def}
 \begin{aligned}
 A_0(y)&=y^{q-1}, & A_{n+1}(y)&=\ell(y)A_n(\ell(y)),\\
 \Phi_{q,n}(x)&=\frac{x}{\ell(x)A_n(\ell(x))},&
 f_n(j)&=\frac1{(L+j)A_n(L+j)} .
 \end{aligned}
\end{equation}
Here $x,y>0$ and $q$ is suppressed in $A_n,f_n$.
We also retain the shifted version at depth one,
\begin{equation}\label{sch:double-def}
 \Phi_q(x)=\frac{x}{\log(\ee+x)\,[\log\log(\ee^{\ee}+x)]^q}.
\end{equation}
Depth zero uses the shifted power schedule of
\cite[Section~8]{XuG}. We give the comparison for both tests because
the difference first occurs at depth one.

\begin{lemma}\label{iv:iter-tail}
Write $L_0(x)=x$ and $L_{k+1}(x)=\log L_k(x)$ wherever defined.
In the notation of \eqref{sch:iter-def}, take $L>\tau_n$.
The series $\sum_{j\ge0} f_n(j)$ converges exactly when $q>1$.
In that case, for every $j\ge0$,
\[
 \frac{L_n(L+j)^{1-q}}{q-1}
 \ \le\ \sum_{k\ge j} f_n(k)
 \le\ \left(\frac1{q-1}+1\right)L_n(L+j)^{1-q}.
\]
For $n=1$ one may take any $L>1$, replacing the last $1$ by
$1/\log L$ and using $f_1(j)=1/((L+j)\log^q(L+j))$ without a floor.
\end{lemma}

\begin{proof}
Above $\tau_n$ all $n$ floors disappear and $L_n(x)>1$.
For $q>1$ set $P_n(x)=L_n(x)^{1-q}/(q-1)$.
Differentiating at depth zero and using
$P_{n+1}=P_n\circ\log$ gives $-P_n'(x)=1/(xA_n(x))$.
The right side decreases. Hence for $x=L+j$,
\[
 f_n(j+1)\le P_n(x)-P_n(x+1)\le f_n(j).
\]
Telescoping and $P_n(\infty)=0$ bound the tail between $P_n(x)$
and $P_n(x)+f_n(j)$. The product
$A_n(x)L_n(x)^{1-q}=\prod_{m=1}^{n}L_m(x)$ is at least one,
with empty product one. Thus $f_n(j)\le L_n(x)^{1-q}$.
At depth one the same proof on $x>1$ uses $x\log x\ge\log L$.
For $q=1$, the increasing function $L_{n+1}(x)$ has derivative
$1/(x A_n(x))$, which decreases. Its integer increments sum to
infinity and are bounded above by the corresponding waits.
For $q<1$ the waits dominate those for $q=1$ on a tail.
\end{proof}

\begin{theorem}\label{sch:classification}
For each fixed $a>1$, a schedule representing $\Phi_{q,n}$ and
satisfying $\mathcal C_2$ exists exactly when $q>1$. For
$\mathcal C_1$ the exact ranges are
\[
 (n=0\ \text{and}\ q>1)\qquad\text{or}\qquad
 (n=1\ \text{and}\ q>2).
\]
The same assertions at $n=1$ hold for $\Phi_q$. In all positive
cases one may take $w_j=f_n(j)/f_n(0)$ with $L$ sufficiently large.
\end{theorem}

\begin{proof}
\emph{Representation.}
For $D\ge1$ and $0<y\le Dx$,
$\ell(y)\le\log D+\ell(x)\le D\ell(x)$. For $q\ge1$ the functions
$A_n$ are nondecreasing, and induction gives
\begin{equation}\label{sch:dilation}
 yA_n(y)\le D^{q+n} x A_n(x).
\end{equation}
In the induction step apply the preceding bound at $\ell(y),\ell(x)$
and use $y\le Dx$. On a fixed window,
\[
 \max\{1,j\log a+\log V\}\le\ell(x)\le j\log a+\log(\ee+U),
\]
so $\ell(x)\asymp L+j$. By \eqref{sch:dilation} in both directions,
$\Phi_{q,n}(x)\asymp a^j f_n(j)$. Moreover $\Phi_q/\Phi_{q,1}$
is continuous and positive on $(0,\infty)$ and tends to one at both
ends, for every real $q$.

If $q\le1$, then $\Phi_{q,n}\ge\Phi_{1,n}$ because every value of $\ell$ is at least one. Taking $x=a^j$ would force summability
of the waits at exponent one, contrary to Lemma~\ref{iv:iter-tail}.
For $q>1$ the proposed $w$ is summable by the same lemma. Choose
$1<R<a$ and increase $L$ until $(1+1/L)^{q+n}\le R$.
Then \eqref{sch:dilation} yields $w_j/R\le w_{j+1}\le w_j$,
so $d=1/R$ works.

\emph{Quadratic sum.}
For the proposed schedule it suffices that $A=A_n$ satisfy
\begin{equation}\label{sch:exp}
 yA(y)=o\bigl(A(\ee^{cy})\bigr)\quad(y\to\infty)
 \qquad\text{for every }c>0.
\end{equation}
Indeed, take $c=\log(ad)$ and $\eta>0$. Choose $B\ge L$ such that
$\ee^{cy}\ge L$ and $yA(y)\le\eta A(\ee^{cy})$ for $y\ge B$.
Assume $\eta J^2\ge\ee^{cB}$. Write $X=J^2a^l$ and
$P=\eta Xw_l$. Since $w_l\ge d^l$, we have
$P\ge\ee^{c(B+l)}>1$. For $j\ge\lceil P\rceil$,
\[
 (L+l)A(L+l)\le (B+l)A(B+l)
 \le\eta A(\ee^{c(B+l)})\le\eta A(L+j).
\]
Thus $Xw_j\le P/(L+j)$. The indices below $\lceil P\rceil$
cost at most $2P$. Those above or at it cost at most
$2P^2/(L+\lceil P\rceil)\le2P$, by telescoping
$y^{-2}\le2(y^{-1}-(y+1)^{-1})$ for $y\ge1$.
The quotient in \eqref{sch:test} is bounded by $4\eta$.

At depth zero \eqref{sch:exp} follows from
$y^q=o(\ee^{c(q-1)y})$. At the next depth put $z=\ell(y)$.
For large $y$, $\ee^{z/2}\le cy$ and $\ell(\ee^{cy})=cy$.
By monotonicity,
\[
 \frac{y A_{n+1}(y)}{A_{n+1}(\ee^{cy})}
 =\frac{zA_n(z)}{c A_n(cy)}
 \le\frac{z A_n(z)}{c A_n(\ee^{z/2})}\longrightarrow0
\]
by the induction hypothesis.

\emph{Linear sum in the positive cases.}
Let $b=ad>1$ and $m_l=\lceil b^l\rceil\le 2a^l w_l$.
By Lemma~\ref{iv:iter-tail},
\[
 \frac1{w_l}\sum_{j\ge m_l}w_j=
 \begin{cases}
 O\bigl((L+l)^q b^{-(q-1)l}\bigr)& n=0,\\
 O\bigl((L+l)^{2-q}\log^q(L+l)\bigr)& n=1 .
 \end{cases}
\]
Here $\log(L+m_l)\ge l\log b$ in the second line. The ratio
tends to zero in the respective ranges. Cutting the sum at $m_l$
bounds the quotient by $2/J^2$ plus this ratio. For any remaining
finite set of $l$, move the cuts far enough to make the tail ratios
small by summability, then let $J\to\infty$.

\emph{Moments forced by the linear sum.}
Now consider any schedule satisfying $\mathcal C_1$. With
$P_0(x)=1$ and $P_{r+1}(x)=\ell(x)P_r(\ell(x))$, we claim
\begin{equation}\label{sch:moments}
 \sum_{j\ge0} P_r(j)w_j<\infty,\qquad
 \sum_{j\ge0} P_r(j)\frac{\phi(a^j)}{a^j}<\infty
 \qquad(r\ge0)
\end{equation}
whenever $w$ represents $\phi$. To see this, first fix $J$ for
which the supremum in \eqref{sch:test} is at most one. The indices
with $J^2a^l w_j\ge1$ form an initial segment of length at most
$J^2a^l w_l$. The remaining terms have total mass at most $w_l$.
Since $w_l\to0$, for each fixed $T\ge1$ we obtain
\[
 \sum_{j:\,a^l\le\max\{T,j\}}w_j\le C_T w_l .
\]
Indeed $a^l>T$ and $J^2w_l\le1$ for large $l$, and summability
handles the finite exceptions.

Set $K=\max\{1,4\log a\}$, $D_j=\lceil\ell(j)/K\rceil$ and
$I_j=\{D_j,\ldots,2D_j\}$. For $l\in I_j$,
\[
 l\log a\le(\ell(j)+K)/2\le\max\{\ell(j),K\},
 \qquad a^l\le\max\{\ee^K,j\}.
\]
Using \eqref{sch:dilation} at exponent one and $\ell(j)\le KD_j$,
\[
 P_{r+1}(j)\le K^{r+1}D_j P_r(D_j)
 \le K^{r+1}\sum_{l\in I_j}P_r(l).
\]
Multiplying by $w_j$ and exchanging the nonnegative sums proves
\[
 \sum_j P_{r+1}(j)w_j
 \le K^{r+1} C_{\ee^K}\sum_l P_r(l)w_l .
\]
This gives \eqref{sch:moments} by induction and comparison at $x=a^j$.

In particular no such $\phi$ can dominate a positive multiple of
$\Phi_{2,1}$ on a tail of the grid. Otherwise the second series
in \eqref{sch:moments} at $r=1$ dominates a constant times
$\sum_{j\ge3}1/(j\log j)$ on a tail. This rules out $n=1$ with
$q\le2$. For $q>1$ and $k\ge0$, \eqref{sch:dilation} with $x=1$
and $A_k(1)=1$ gives
$A_{k+1}(y)\le\ell(y)^{q+k}=o(y)$.
Thus for $n\ge2$ we have $A_n(y)\le\ell(y)^2$ eventually, so
$\Phi_{q,n}\ge\Phi_{2,1}$ eventually. This excludes all remaining
cases for the linear test.
\end{proof}

The obstruction concerns the linear estimate on transfer. The
quadratic estimate admits the entire summable range at each fixed
depth.

\section{A finite system with prescribed counts}\label{sec:finite}

We prove Theorem~\ref{thm:schedule} by constructing exact solutions
on finite subsets of one fixed integer spectrum. A trial consists of
many short arcs, with a separate initial condition for each arc.
A continuous map first matches the active coordinates and keeps
the remaining ones in small balls. We can then estimate the actual
propagators on long intervals. This permits removal of the artificial
constraints and a choice of integers that works at every cutoff.

The connections, the local inversion and the method of selecting
counts are from \cite{Xu,XuG}. We state the inputs we need, check
their uniformity under a change of schedule, and give the additional
argument for the squared phase test in Section~\ref{sec:transfer}.
The main change is to compare actual returns several generations
apart. Grouping them into periods gives a cancellation even when
different visits have different numbers of returns.

\subsection{Finite problems and their local flows}\label{subsec:trial-selection}

We use the four connections of \cite[Proposition~3]{Xu}, with the
section choices and persistence on a small compact frequency box
of \cite[Section~2.1]{XuG}. The number $1<a<18/5$ comes from
these connections. Fix a profile $w$ on this grid as in
Theorem~\ref{thm:schedule}. Write $j(m)=\lfloor m/4\rfloor$.
A cutoff $N\ge1$ retains the edges $0\le m<4N$, the marks
$0\le m\le4N$, and the labels $F_\ell,G_\ell$ for $0\le\ell\le N$.
In order, the supports of the five marks in generation $j$ are
\[
 (F_j,G_j),\quad(F_{j+1},G_j),\quad(F_{j+1},G_j),\quad
 (F_{j+1},G_{j+1}),\quad(F_{j+1},G_{j+1}).
\]
These sections respectively meet the periodic orbits of types
$L_f,Q_f,L_g,Q_g,L_f$ in the notation of \cite[Section~2.1]{XuG}.
The last mark is also the first of the next generation when present.
On edge $m$ the active labels form the union of the two end supports.
The first and third edges of a generation change a label and are
called switches. Each edge consists of $n_m$ outgoing returns, one
flight between cuts and $n_{m+1}$ incoming returns. At a global end
we omit the missing half. For positive integers $K$ and $J$ we allow
\begin{equation}\label{eq:wait}
 H_{j(m)}\le n_m\le H_{j(m)}+W_0,\qquad
 H_j=\lceil J^2 a^j w_j\rceil,\qquad W_0=2(2K+1).
\end{equation}

Choose the compact box and an exponential rate $\mu>0$ there for
both the approach of each nominal connection to its marked ends
and the gaps in their hyperbolic multipliers. Thus the stable
multipliers and inverses of unstable multipliers on the active
sections have modulus at most $\ee^{-\mu}$. Use
\[
 \alpha=\mu/8,\quad r_*=\alpha/(8a),\quad \xi=r_*/4,\quad
 R_\ell=\ee^{-r_*H_\ell},\quad
 \eps=\ee^{-J},\quad \delta_j=\eps a^{-j}.
\]
First take $K$ large enough in Proposition~\ref{prop:far} and
large enough to separate frequencies more than $K$ generations
apart by a factor greater than two throughout the box. Its choice
uses the coarse local bounds below. It precedes all bounds that
depend on a particular period or the spectral gaps of passive modes.

Fix the period $p=2K+7$ in generations. With $f=1,\ g=18/5$,
take ideal frequencies
$\Omega_{F_\ell}=a^\ell f b_{\ell,F}$ and
$\Omega_{G_\ell}=a^\ell g b_{\ell,G}$, using the periodic factors
of \cite[Section~2.3]{XuG}. The two letters and the $p$ residues
give $2p$ independent factors in a closed interval about one.
Call a label passive on an edge if it lies outside the active union.
A passive label of generation $\ell$ is in its band on
the edges with $|j-\ell|\le K$ of its passive interval. In this
range its factor is free when the active frequencies of the edge
are fixed, by the lower bound on $p$. The nominal passive period
matrices at the incident ends must avoid traces $2\cos(\pi q)$
for $q\in\mathbb Q$. For an edge with two hyperbolic passive ends
there must be no nonzero solution decaying at both ends. For the first
exclusion the trace at trial frequency $\rho$ has expansion
$2-\rho^2\tau\int_0^\tau c(t)\dd t+O(\rho^4)$, where $\tau$
is the end period. Analyticity then removes at most countably
many values of the free factor. For the second, decaying solutions at
distinct frequencies are orthogonal in the separable space
$L^2(\R,c(t)\dd t)$, by integration by parts. The measurability and Fubini argument of
that section applies to the finitely many types and both lifts.
Excluding collisions as well gives uniform relative separation.
Fix the signs on the infinite chain as in Lemma~\ref{rec:signed}.
Repetition of the signed types from generation one suffices since
the slow far region has $j>\ell+K$.

Round $\lambda_i=\lfloor R\Omega_i+1/2\rfloor$ once on the
infinite list, with integer $R\ge\ee^{4J}$. For large $J$ these
are distinct positive integers. In generation $j$ the edge time is $Ra^j$ times
elapsed time in the auxiliary equation. The corresponding oscillator rates satisfy
\[
 \rho_i=\lambda_i/(Ra^j)\asymp a^{\ell-j},\qquad
 |\rho_i-\Omega_i/a^j|\le(2Ra^j)^{-1}=o(\delta_j).
\]
Here and below small errors as $J\to\infty$ are uniform in
cutoff, counts, labels and rows. Constants with subscript $K$
may depend on the chosen periodic array.
We record why the clock estimates used in the local and matching
arguments of \cite{XuG} continue to hold. The unrounded counts grow
by a factor at least $ad>1$. Consequently
\begin{equation}\label{sel:clock}
 \begin{gathered}
 J^2(ad)^j\le H_j\le 2J^2a^jw_j,\qquad
 H_j\le H_{j+1}\le 2aH_j,\\
 \sum_j H_j a^{-j}\le 2J^2\sum_j w_j,\qquad
 H_j\delta_j\le 2J^2\eps w_j .
 \end{gathered}
\end{equation}
For fixed $c>0$, $b\ge0$ and integer $k_0\ge0$,
\begin{equation}\label{sel:tail}
 \sum_{\ell\ge0}a^{b\ell}\ee^{-cH_\ell}=O(\ee^{-cJ^2}),\qquad
 \sum_{\ell+k_0\ge j}a^{b\ell}\ee^{-cH_\ell}=o(\delta_j).
\end{equation}
Indeed $(ad)^\ell\ge1+\ell(ad-1)$ gives a geometric majorant,
and on the second range $a^j\le a^{k_0+\ell}$. For $J^2\ge W_0$
each edge of generation $j$ has at most $(3+4a)H_j$ steps,
including its last incoming half. A switch endpoint involving
generation $\ell$ has depth at least $H_\ell/(2a)$.

\paragraph{The trial set.}
Use pairs $Z_i=(x_i,v_i)$ of frequency times displacement and
velocity in the auxiliary system. In edge time its equations
and conserved energy are
\begin{equation}\label{sel:modal}
 \begin{gathered}
 x_i'=\rho_i v_i,\qquad v_i'=-\rho_i c x_i,\qquad
 c=\beta+S,\qquad S=\sum_i x_i^2,\\
 \sum_i v_i^2+\beta S+\tfrac12 S^2=E,
 \end{gathered}
\end{equation}
with $\beta=1/2000,\ E=1001/2000$. Store one row at each
section node of each edge. At the selected crossing the supported
$F$ has position zero and positive velocity. Omit this pair
from storage. The supported $G$ is internal, and a switch has
one further active pair, called external. At a shared mark equate
the stored rows by physical label, retaining both copies for the
constraints. On the two sides of a switch flight the omitted $F$
or the internal $G$ may change. Use the chart of the receiving
section for the flight output.

Let $u_s^0$ be the nominal retained active vector and $d_s$ the
number of returns from row $s$ to its cut. The nominal vector is
within $C\ee^{-\mu d_s}$ of the marked internal pair with zero
external pair. Denote the actual retained vector by $u_s$, and the
set of passive labels at $s$ by $\mathcal P_s$. Use the maximum
of the component magnitudes on stored
vectors, with the external components multiplied by
$\ee^{\nu d_s}$ in $\|\cdot\|_{s,\nu}$. Euclidean norms on
individual pairs differ by at most a fixed factor. In generation
$j$ impose
\begin{equation}\label{eq:trial-bounds}
\begin{aligned}
 \|u_s-u_s^0\|_{s,\alpha}&\le\eps,\\
 \|Z_{i,s}\|_\infty&\le R_\ell
    &&\text{on passive slots and external endpoints},\\
 \|Z_{i,s^+}-Z_{i,s}\|_\infty&\le C_{\rm slow}\rho_iR_\ell
    &&(\ell<j).
\end{aligned}
\end{equation}
Here $s^+$ is the next row on the same edge. Fix $D_0$ above
all the nominal durations, leaving room for the selected crossing
windows. Since $c$ is bounded by energy and $\rho_i$ is bounded
for $\ell<j$, integration of the linear oscillator on
$[0,D_0]$ supplies a common $C_{\rm slow}$ for initial pairs
of norm at most $R_\ell$.
The trial set is compact and convex. For a point in it use the
nominal active vectors at interior rows, the common marked internal
pairs at endpoints, and zero passive pairs and external endpoints.
The weighted change from the nominal vector at a mark is at most
$C\ee^{-(\mu-\alpha)n_m}=o(\eps^2)$ by \eqref{sel:tail}.

\paragraph{The independently started arcs.}
Restore the omitted velocity by taking the positive square root in
\eqref{sel:modal}. Its nominal radicand has a uniform positive lower
bound and changes by $O(\eps+\sum_\ell R_\ell^2)$.
Solve the full coupled system independently from each row.
On $[0,D_0]$ the sum
\[
 \sum_{i\in\mathcal P_s}(1+\rho_i^2)(c x_i^2+v_i^2)
\]
starts at $O(\sum_\ell(1+a^{2\ell})R_\ell^2)$. While the sum
is at most one, the equations bound $c'$ and $c''$ by constants
on the original box. Indeed the passive terms in each derivative
are controlled by the sum and the active rates are bounded. Each
pair energy in the sum has derivative $c'x_i^2$. Gronwall's
inequality and \eqref{sel:tail} therefore keep the sum below one.
The same identity for a test oscillator in this coefficient gives
a uniform bound on its propagator in either direction, at every
frequency. In particular a passive pair stays within $C R_\ell$.

Let $F_s$ be the ideal active step, with ideal frequencies, zero
passive entries and its own energy lift. Set $A_s=DF_s(u_s^0)$.
For the actual arc use the unique crossing in the prescribed
window around the nominal stop, with duration $T_s$ bounded
above and away from zero. Write $Y_s$ for its retained active
output and $L_{i,s}$ for its oscillator transfer. We use
\cite[Sections~3.2--3.3, (3.2)--(3.4)]{XuG} in the form
\begin{equation}\label{sel:errors}
 \begin{aligned}
 r_s&=Y_s-u_{s^+}^0-A_s(u_s-u_s^0),\qquad
 \|r_s\|_{s^+,\alpha}\le C\eps^2,\\
 \|L_{i,s}-L_{i,s}^0\|&\le C_K\eps
       \quad\text{in a passive band}.
 \end{aligned}
\end{equation}
Here the superscript $0$ uses the nominal input as well as ideal
frequencies. To check these estimates, the error relative to the
ideal flow from the \emph{same} stored input is
$O(\sum_\ell R_\ell^2+R^{-1}a^{-j})=O(\eps^2)$ in the active
variables through one time derivative. This follows by the lift
estimate and Gronwall. The positive normal speed in each crossing
window gives the same order for the stopping error and continuity
of the stopped outputs. On a return the ideal external output has
the form $L(u)u_{\rm ext}$. Its quadratic Taylor remainder gains
$\ee^{-\alpha d_s}$ from either the nominal external value or
the external increment. The matrix error from the actual flow
multiplies the same small coordinate. This gives the receiving
weight since the depth changes by one on a return and vanishes at
both ends of the flight. For the second line of \eqref{sel:errors}
the band rates are bounded in terms of $K$, and changing the
input to the nominal one costs $O(\eps)$.

We call a trial table actively matched if $Y_s=u_{s^+}$ at each
step. For such tables the passive pairs may still differ from the
outputs of the corresponding arcs. All arguments predicting the
transfer of a passive oscillator use the coefficient obtained by
concatenating the independently started arcs in chronological order.

\subsection{A continuous map for every count list}\label{subsec:sel-map}

The linear inverse of \cite[Lemma~4]{XuG} applies on every finite
prefix, also with a shortened final incoming half. Its hypotheses
are a common large lower bound on half lengths and a small angular
tolerance on the external boundary lines. The lines at a switch
are close to the forward unstable line at its source and the forward
stable line at its target. The constants can depend on the fixed
array. The inverse controls the maximum over all rows in either
weight $\nu=\alpha$ or $\nu=0$, using the receiving weight on
the recurrence data and the endpoint weight on the scalar boundary
data. In particular it has no factor equal to the number of steps.

Each label has a passive interval before its introduction and one
after its removal, when those switches occur. Orient the band in
each such interval towards the switch. The earlier band is traversed
forwards, the later one backwards. Its inner endpoint is the switch
endpoint. Write $e$ for a nominal Euclidean unit expanding vector
there in the chosen orientation. Use the corresponding switch line
also for an empty band, as at the introduction of $F_1$.

For a passive return at mark $m$ write $U$ for the ideal period
matrix at the mark and $L,L^0$ for the two transfers in
\eqref{sel:errors}, all in forward time. As in
\cite[(4.2)]{XuG}, define
\[
 W_{i,s}=
 \begin{cases}
 L(L^0)^{-1}U &\text{on entry to the mark},\\
 U(L^0)^{-1}L &\text{on departure from the mark}.
 \end{cases}
\]
Both incident halves have the same $U$, since a change of time
unit rescales frequency and period reciprocally. All three matrices
have determinant one, and $W_{i,s}=U+O_K(\eps)$. On the elliptic
neighborhoods use divisor one and angle
$\theta(W)=\arccos(\op{tr}(W)/2)$. On the hyperbolic neighborhoods
use the modulus of the expanding eigenvalue of $W$ as divisor.
These choices vary smoothly by the finitely many spectral margins.
Flights have divisor one. Write $D_r$ for the product of divisors
up to a node $r$ from the outside of the band, and $\mathsf{Q}_r$ for
the actual transfer in the chosen direction divided by $D_r$.
Write $D,\mathsf{Q}$ for the whole band. Thus $1\le D_r\le D$, with
$D=1,\ \mathsf{Q}=\Id$ for an empty band.

Fix $\chi>0$ below the line tolerance and temporarily let
$0<b_0<1/2$. Use the following version of the boundary data
of \cite[(4.3)--(4.5)]{XuG},
\begin{equation}\label{sel:line}
 \zeta=\frac{\mathsf{Q}^\mt e}{\max(b_0^2,|\mathsf{Q}^\mt e|^2)},\qquad
 h=e+(\Id-ee^\mt)\mathsf{Q}\zeta,\qquad
 h_\chi=e+\frac{\chi(h-e)}{\max(\chi,|h-e|)} .
\end{equation}
Here $|\zeta|\le b_0^{-1}$, $e^\mt h_\chi=1$ and
$|h_\chi-e|\le\chi$. All formulas are continuous on the entire
trial set.

For the updated active coordinates solve
$y_{s^+}-A_s y_s=r_s$ by the weighted inverse. Choose the join
data to equate the two updated internal pairs $u^0+y$. Set
the initial internal correction on the unstable line and the
final one on the stable line. At a switch impose that the full
updated external pair lie on $\R h_\chi$, projecting onto the
normal obtained by rotating $h_\chi/|h_\chi|$ by a quarter turn.
The join and weighted external data cost
$O(\ee^{-(\mu-\alpha)n_m})=o(\eps^2)$.
Thus $\max_s\|y_s\|_{s,\alpha}\le C_K\eps^2$. At an external
endpoint the updated pair satisfies
\begin{equation}\label{sel:end}
 Z_\diamond=\kappa h_\chi,\qquad
 \kappa=e^\mt Z_\diamond,\qquad
 |Z_\diamond|\le C_K\ee^{-\alpha H_\ell/(2a)}=C_K R_\ell^4 .
\end{equation}

Keep this value at every copy of the endpoint. At every other
band node provisionally assign
\begin{equation}\label{sel:trialpass}
 \widehat Z_r=\kappa(D_r/D)\mathsf{Q}_r\zeta .
\end{equation}
Continue from the outer node through the far part by the ordinary
outward transfers. With empty band start at $Z_\diamond$.
On this side of this label multiply all provisional pairs by
the single scalar $R_\ell/\max(R_\ell,\max_r\|\widehat Z_r\|_\infty)$,
where $r$ runs over all provisional entries, excluding the endpoint,
and the inner maximum is zero on an empty list. This leaves
the endpoint itself unchanged. Use a separate scalar on the other
side. Assign by chronological position so that shared rows agree.

On a nonempty band, \eqref{sel:trialpass} propagates the outer value
$\kappa\zeta/D$ by ordinary transfers. By linearity the scaling
preserves every passive transfer except possibly the one incident
on the switch endpoint. If $\ell<j$, removal has
already occurred by edge $4\ell+2$, and the present edge starts
at a mark of index at least $4\ell+4$. Thus its slow increments
obey \eqref{eq:trial-bounds} by integration in the trial coefficient.
The inverse depends continuously on the boundary lines. All radial
denominators are positive, so this is a continuous self-map of the
compact convex trial set. Brouwer's theorem gives a capped fixed
point for every cutoff and count list. There $y_s=u_s-u_s^0$,
so \eqref{sel:errors} gives the exact equation $Y_s=u_{s^+}$.
No long transfer estimate has entered existence.

\section{Two-sided estimates for passive oscillators}\label{sec:transfer}

The short arcs come from the preceding section. We require their
active equations and trial bounds. In particular the following
result applies at every capped fixed point, before any integer
has been selected. We call the two parts $j<\ell-K$ and $j>\ell+K$
of the path the far past and far future of a label in generation
$\ell$. A transfer on a subpath is obtained by using the stiffness
of each successive arc, carrying the test pair unchanged at a seam.

\begin{proposition}\label{prop:far}
For sufficiently large $K$, after fixing the periodic data as above,
there is $J_0$ such that for $J\ge J_0$ and $R\ge\ee^{4J}$ the
following holds on every actively matched table. On every subpath
of complete arcs contained in either far part, the transfer of a
test pair with the given label has norm at most $\exp(\xi H_\ell)$,
in both directions. The estimate is uniform in the cutoff, the
counts, the label, and the two endpoints.
\end{proposition}

Two incomplete end arcs add only a bounded factor, by the
single-arc energy estimate. Our proof of the proposition will use
a different reference stiffness on successive blocks of $p$
generations. The estimates below explain why changing this reference
has bounded total cost.

\subsection{Drift of the passive field}\label{subsec:field-drift}

The two scalar inputs from the passive modes to the active equations
are a sum of squared positions and a sum of squared velocities. We need
their change between corresponding visits one period apart. The
positions also enter the stiffness throughout each visit. We give both
estimates on the entire trial set, using the constraints
\eqref{eq:trial-bounds} and the short arcs of
Section~\ref{subsec:trial-selection}.

Write $j(s)$ for the generation of the edge containing row $s$ and
$\mathcal P_s$ for the labels passive on that edge. At a common
endpoint the edge specifies which of the two rows is meant. Put
\[
 P_s=\sum_{i\in\mathcal P_s}x_{i,s}^2,\qquad
 Q_s=\sum_{i\in\mathcal P_s}v_{i,s}^2,\qquad
 X_s(t)=\sum_{i\in\mathcal P_s}x_i(t)^2,
\]
where the last expression uses the full finite flow started at $s$
in the time unit of this edge. Let $D_0$ be the common upper time
bound for the local comparisons.

\begin{lemma}[Drift over a fixed number of generations]\label{lem:field-drift}
Uniformly in the cutoff, the waits and the trial table, as
$J\to\infty$,
\begin{equation}\label{eq:field-inside}
 \sup_{0\le t\le D_0}|X_s(t)-P_s|=o(\delta_{j(s)}).
\end{equation}
For each fixed integer $p\ge0$, whenever
$j=j(s)\le j(s')\le j+p$, one has
\begin{equation}\label{eq:field-block}
 |P_s-P_{s'}|+|Q_s-Q_{s'}|\le C_p w_j .
\end{equation}
The same bound holds if each row uses only labels strictly older
than its own generation. The positions of the rows within their edges
are arbitrary.
\end{lemma}

\begin{proof}
Set $A_1=\sum_{\ell\ge0}a^\ell R_\ell^2$. We have
$A_1=o(\eps)$, since $H_\ell\ge J^2(ad)^\ell$ and $ad>1$.
In particular,
\[
 \sum_{\ell\ge j}R_\ell^2\le a^{-j}A_1=o(\delta_j).
\]
Each generation has two labels. On the independent arc at $s$,
a passive pair of generation $\ell$ is bounded by $C R_\ell$.
Integrating its oscillator equation gives a displacement at most
$C a^{\ell-j}R_\ell$ on $[0,D_0]$. Factoring the difference of
squares and summing bounds the left side of
\eqref{eq:field-inside} by $C a^{-j}A_1$.

For two consecutive rows of one edge, the slow increment constraint
gives the same displacement bound on labels with $\ell<j$. For the
other passive labels use $2R_\ell$ in the componentwise norm, which
is at most $2a^{\ell-j}R_\ell$. Thus the change in each sum is at
most $C a^{-j}A_1$. This estimate also holds next to a switch.
It uses only information about the stored pairs.

Across two copies of a common endpoint the passive lists can change.
Use $j$ from the earlier edge. Every label with $\ell<j$ belongs
to both lists and has identical stored values there. Deleting these
equal terms leaves on either side at most
$2\sum_{\ell\ge j} R_\ell^2$ in each sum. This gives the same order
of error at the endpoint. In particular, replacing a passive sum at
one row by its strictly older part costs $o(\delta_j)$.

For large $J$ we may charge $C\delta_k$ per step or endpoint in
generation $k$. Each generation contains four edges, each with at
most $(3+4a)H_k$ steps. At a change of generation the last incoming
half is included in this count. Summing along the interval between
the two rows, with either order allowed if $j(s)=j(s')$, costs at most
\[
 C\sum_{k=j}^{j+p} H_k\delta_k
 \le 2C J^2\ee^{-J}\sum_{k=j}^{j+p} w_k
 \le 2C(p+1)J^2\ee^{-J}w_j .
\]
Here $H_k\ge1$ covers endpoints and the two possible deletions.
This proves \eqref{eq:field-block}.
\end{proof}

The estimate for adjacent inputs at the end of
\cite[Section~3.4]{XuG} treats two visits on a single stay. For the quadratic test
\eqref{sch:test} we keep the factor $w_j$ after crossing all the
intervening edges and changing the passive lists. Its summability
will control changes of the reference stiffness between successive
periods. The argument permits the full passive sums in the energy
lift, including the labels that have just changed roles.

\subsection{Variation during a stay}
\label{subsec:stationary}

We first work with arbitrary trial rows satisfying the active equations.
On a half of length $n$ write $I_s=\int_0^{T_s}c_s(t)\dd t$ and
$V_s=\max(\delta_j,\|u_{s^+}-u_s\|)$.
The following consequences of \cite[Lemma~5]{XuG} apply uniformly,
\begin{equation}\label{sel:stationary}
 \sum_s V_s\le C_K,\qquad
 V_s\le C_K\delta_j\quad(n/3\le d_s\le2n/3).
\end{equation}
The actual means $I_s/T_s$ have bounded variation per generation.
The variation of $W_{i,s}$ on returns with both depths at least
$D_*$ tends uniformly to zero, taking first the upper limit as
$J\to\infty$ and then $D_*\to\infty$.

Here are the clock inputs to that lemma. For consecutive sources
the passive term in \cite[(3.5)]{XuG} is bounded by
$C a^{-j}\sum_\ell a^\ell R_\ell^2=o(\delta_j)$, by the slow
constraint for $\ell<j$ and the radii for $\ell\ge j$. For the
internal increment $\nu_s=(u_{s^+}-u_s)_{\rm int}$, subtracting
consecutive active returns gives
\[
 |\nu_{s^+}-A\nu_s|
 \le \theta |\nu_s|+C_K(\delta_j+\ee^{-\alpha\min(d_s,d_{s^+})}),
\]
on the deep interval, with $A$ the marked internal derivative.
One may take $\theta$ arbitrarily small by taking the depth and
then $J$ large. The stable and unstable sums in the proof of
that lemma absorb this term and give two exponentially decreasing
endpoint errors in addition to $C_K\delta_j$.
On depths above $D_*$ these errors are bounded by a constant
times $\eps+\ee^{-\alpha D_*}$ multiplied by geometric factors
from the two ends. Their sums are bounded and in the central
third the errors are $o(\delta_j)$ by \eqref{sel:tail}. The constant part sums to
$O_K(H_j\delta_j)=o(1)$. This proves the indicated specialization,
including the variation statements by the local difference estimate
and the geometric convergence of $L^0$ to $U$.
Across consecutive arcs within an edge the active positions agree,
so the jump of $c$ is $o(\delta_j)$ by
\eqref{eq:field-inside} and the same adjacent input bound.
A change of edge leaves all stored values at the join unchanged,
including any positions whose labels change roles. The omitted
position is zero in both charts at the join.

\subsection{Pairing returns from different generations}\label{rc:subsection}

Consider a finite trial table with admissible counts and rounded
frequencies, satisfying the box constraints and the active matching
equations. Use the time unit of each edge separately. A return ends
at the positive crossing in its prescribed window. We compare two
returns with the same signed edge type on the same side of the central
flight. Order their retained slots by the common signed chart. In this
ordering the ideal frequency arrays agree. At sufficiently large
source depths the two stopping windows select the same local branch
about the marked period. In the common chart write $F$ for the ideal
return map and $\tau$ for its duration. The rounded arrays can differ.

For a return with source $s$ in generation $j$, denote its next
node by $s^+$ and its retained active coordinates by $u_s$. Set
\[
 V_s=\max\{\delta_j,\|u_{s^+}-u_s\|\},\qquad
 P_s=\sum_{i\in\mathcal P_s}x_{i,s}^2,\qquad
 Q_s=\sum_{i\in\mathcal P_s}v_{i,s}^2,
\]
where $\mathcal P_s$ consists of all modes passive on this edge.
Here $\delta_j=\exp(-J)a^{-j}$, and the norm is the maximum over
the stored scalar coordinates. The slot omitted at both ends of a
return is zero in the stored table. Its inclusion in the maximum
would give exactly the same $V_s$. Before each arc we restore it on
the positive velocity branch. Write $T_s$ for
the measured stopping time, $c_s$ for the full stiffness and
$I_s=\int_0^{T_s}c_s(t)\,dt$ for its integral.

\begin{lemma}\label{rc:pair}
For a fixed finite pattern there are $D_*\in\N$ and $C>0$ such that, for
all sufficiently large $J$, any two such return sources $s_1,s_2$
of depths at least $D_*$ satisfy
\begin{equation}\label{rc:bound}
 |T_{s_1}-T_{s_2}|+|I_{s_1}-I_{s_2}|
 \le C\bigl(V_{s_1}+V_{s_2}+|P_{s_1}-P_{s_2}|+|Q_{s_1}-Q_{s_2}|\bigr).
\end{equation}
The bound is uniform in the truncation, the counts, the two
generations and the positions within the two stays.
\end{lemma}

\begin{proof}
Use subscripts $1,2$ for the two visits and denote the parenthesis
in \eqref{rc:bound} by $e$. At the limiting mark $u_*$ the derivative
$A=DF(u_*)$ on the full retained section has one contracting and one
expanding direction for each retained pair
\cite[Section~2.1]{XuG}. In particular this holds for the external pair
on a switch. At the mark that pair vanishes, so the derivative splits
into two blocks since the external contribution to the energy and
stiffness is quadratic. Neither block has a fixed nonzero vector.
The finite list of signed types and sides gives a common $M>0$ with
\[
 \|v\|\le M\|v-Av\|.
\]
Write $\theta=1/(4M)$. On a sufficiently small ball about each
mark, smoothness of the ideal branches gives
\begin{equation}\label{rc:taylor}
\begin{aligned}
 \|F(u_1)-F(u_2)-A(u_1-u_2)\|&\le\theta\|u_1-u_2\|,\\
 |\tau(u_1)-\tau(u_2)|&\le L\|u_1-u_2\|.
\end{aligned}
\end{equation}
Here $L$ may be fixed on the original neighborhoods. The geometric
tails of the reference sections and the trial widths place both
inputs in these balls once $D_*$ and $J$ are large.

We prove a mixed estimate for distinct rounded arrays. The short-arc
bounds of \cite[Section~3.2]{XuG} apply separately to both arcs.
Use $[0,T_0]$ for their common interval of definition and $X_i(t)$
for the sum of the passive squared positions on arc $i$. The
single-arc drift bound and the rounding estimate give
\[
 \sup_t|X_i(t)-P_i|\le\delta_{j_i},\qquad
 \|\rho_i-\eta\|\le\delta_{j_i},
\]
where $\rho_i$ is the actual active rate array and $\eta$ the common
ideal array. The first estimate follows from \eqref{eq:field-inside}.
For the second estimate, nearest-integer rounding costs at most
$(2R a^{j_i})^{-1}$ at dilation $R\ge\exp(4J)$.
In particular $\sup_t|X_1-X_2|\le 2e$ and
$\|\rho_1-\rho_2\|\le e$. For a small $\zeta>0$ set
\[
 D=\|u_1-u_2\|+2e/\zeta.
\]
The last two errors are bounded by $\zeta D$. The constants in the
following estimates in terms of $D$ are uniform for $0<\zeta\le1$.

Let $f_i$ be the active trajectory including the restored slot and
$g_i$ its ideal counterpart from the same stored input. Put
$b_i=\beta+\sum_{\mathrm{act}}(g_i^x)^2$, with the superscript $x$
denoting the position coordinates. Then
$c_i=\beta+\sum_{\mathrm{act}}(f_i^x)^2+X_i$.
Let $\kappa$ bound the individual errors
$\|f_i-g_i\|_\infty$, $\|X_i\|_\infty$, $Q_i$,
$\|\rho_i-\eta\|$ and $|T_i-\tau_i|$, where
$\tau_i=\tau(u_i)$. We may fix $\kappa$ arbitrarily small,
then $\zeta\le\kappa$, and finally increase $J$.
The restored velocity is the positive square root of
\[
 E-Q_i-\sum_{\mathrm{retained}}v^2
   -\beta\Big(P_i+\sum_{\mathrm{retained}}x^2\Big)
   -\tfrac12\Big(P_i+\sum_{\mathrm{retained}}x^2\Big)^2.
\]
The sums in the radicand run over retained active slots.
The radicand has a positive margin on a small convex neighborhood
of $(u_*,0,0)$ in the variables $(u,P,Q)$. With $\Delta$ denoting
first visit minus second visit, the bounded first and second
derivatives of this lift give
\[
 \|\Delta f(0)\|+\|\Delta g(0)\|\le C D,\qquad
 \|\Delta f(0)-\Delta g(0)\|\le C\kappa D .
\]
Indeed changing $(P_1,Q_1)$ to $(P_2,Q_2)$ costs $O(e)$, and the
derivative in the retained input changes by $O(\kappa)$
when the passive sums are set to zero.

In the active variables the vector field is
$(x,v)\mapsto(\rho v,-\rho c x)$ componentwise. Uniform
boundedness and Gronwall's inequality first give
\[
 \|\Delta f\|_\infty+\|\Delta g\|_\infty+
 \|\Delta c\|_\infty+\|\Delta b\|_\infty+
 \|\Delta g'\|_\infty\le C D .
\]
For $U=\Delta f-\Delta g$, the difference of the two quadratic
terms satisfies
\[
 |\Delta c-\Delta b|\le C\|U\|+C\kappa D .
\]
To see this, write each difference of squares as a sum times a
difference. In subtracting the two products, the difference of
the sums is $O(\kappa)$ and the ideal difference is $O(D)$.
The same product rule gives
$\|U'\|\le C\|U\|+C\kappa D$.
In this step replacing $\rho_2$ by $\rho_1$ in the second actual
vector field costs $O(\zeta D)$, since the state and stiffness
are bounded. The remaining frequency correction $\rho_1-\eta$
multiplies a difference of order $D$. Thus Gronwall gives
$\|U\|_\infty\le C\kappa D$. No derivative of $X_i$ enters
this comparison.

We include the argument at the two distinct stopping times.
Let $\ell$ extract the common omitted position and define
\[
 t(\lambda)=T_2+\lambda(T_1-T_2),\qquad
 q(\lambda)=\tau_2+\lambda(\tau_1-\tau_2),\qquad 0\le\lambda\le1 .
\]
By taking the input balls small, the ideal crossing has a common
positive normal speed $\ell g_1'(q(\lambda))\ge m$ along the
whole segment. This follows from the transverse ideal crossings,
continuity and the time estimate in \eqref{rc:taylor}.
Since $|t(\lambda)-q(\lambda)|\le\kappa$, the individual
bounds and the uniform time Lipschitz bound on the ideal velocity
give
$\|f_1'(t(\lambda))-g_1'(q(\lambda))\|\le C\kappa$.
In particular $\ell f_1'(t(\lambda))\ge m/2$.
Using $\ell f_i(T_i)=0$ and the bound on $\Delta f(T_2)$ gives
$|T_1-T_2|\le C D$. Set
\[
 Z(\lambda)=f_1(t(\lambda))-f_2(T_2)
              -g_1(q(\lambda))+g_2(\tau_2).
\]
At zero we have $Z(0)=U(T_2)+\Delta g(T_2)-\Delta g(\tau_2)$,
of size $O(\kappa D)$. Moreover
\[
 Z'(\lambda)=(\Delta T-\Delta\tau)g_1'(q(\lambda))
                 +O(\kappa D).
\]
The identity $\ell Z(1)=0$ and the lower bound $m$ imply
$|\Delta T-\Delta\tau|\le C\kappa D$. Integrating the vector
identity now gives $\|Z(1)\|\le C\kappa D$.

Write $u_i^+$ for the retained output at the next node.
The exact active equations and projection to the signed slots give
\[
 \|u_1^+-u_2^+-(F(u_1)-F(u_2))\|\le\theta D
\]
once $\kappa$ is small enough. Combining this with
\eqref{rc:taylor} and $\|u_i^+-u_i\|\le V_i$ yields
\[
 \|u_1-u_2\|\le M(2e+2\theta D),\qquad
 D\le(4M+4/\zeta)e .
\]
With $\zeta$ now fixed, both $|T_1-T_2|$ and $\|c_1-c_2\|_\infty$
are $O(e)$. Integrating on the overlap of the two time intervals
and using boundedness on the unmatched piece gives
$|I_1-I_2|\le C e$. This proves \eqref{rc:bound}.
\end{proof}

The bound uses the full active equations only for the two measured
outputs. Consequently it applies before any passive cap is removed.
Its error depends on the change of the passive field between visits.
A separate absolute bound on that field at each visit could accumulate
over the many returns in a stay.

\subsection{Recurrence of the measured half-stay averages}\label{rec:section}

Keep the actively matched trial table of Section~\ref{rc:subsection}. Number the
edges from zero, with four edges per generation, and let $p$ be the
period of the frequency factors in generations. On edge $m$ put
\[
 g=\lfloor m/4\rfloor,\qquad g'=\lfloor(m+1)/4\rfloor.
\]
In edge time $Ra^g t$ the scaled frequency of a mode with integer
frequency $\lambda_i$ is $\rho=\lambda_i/(Ra^g)$. The ideal
scaled active frequencies repeat after $4p$ edges. We first check
the signs used to match the marked sections.

\begin{lemma}\label{rec:signed}
For $m\ge4$ the selected signed edge types of $m$ and $m+4p$ agree.
\end{lemma}

\begin{proof}
Order the supported pair as $F,G$. For phase $r=m\bmod 4$ let
$\sigma_{r,0},\sigma_{r,1}\in\{\pm1\}^2$ be the signs of the two
ends of the chosen template relative to the marked sections.
These four pairs of endpoint conventions are fixed before the
frequency perturbation. The positive $F$ crossing fixes the first
sign at both ends. With componentwise multiplication denoted by
$\odot$, let $\chi_m$ be the sign pair at mark $m$, starting with
$\chi_0=(1,1)$. The reflection on the edge and the next pair are
\[
 e_m=(\chi_m\odot\sigma_{r,0},1),\qquad
 \chi_{m+1}=\pi_r(e_m)\odot\sigma_{r,1}.
\]
The last slot is the introduced oscillator on a switch. Its sign
can be fixed to $1$ since it vanishes at the source orbit.
On a planar edge this slot is unused. In the order of the two
source slots followed by the new slot, the target projections are
\[
 \pi_0(x,y,z)=(z,y),\quad \pi_2(x,y,z)=(x,z),\quad
 \pi_1(x,y,z)=\pi_3(x,y,z)=(x,y).
\]
Thus phase zero replaces the first sign and phase two replaces
the second. The pair after these three edges is independent of the
pair at the start of the generation. In particular $\chi_7=\chi_3$.
The recurrence gives $\chi_{m+4}=\chi_m$ and $e_{m+4}=e_m$ for
every $m\ge3$. Iterating $p$ times preserves the reflection as
well as the residue modulo $4p$, which determine the signed type.
\end{proof}

Write $\mathcal S_{m,+}$ and $\mathcal S_{m,-}$ for the return
sources on the outgoing and incoming halves of edge $m$. The
central flight is excluded. Their cardinalities are the actual
counts $n_{m,+}=n_m$ and $n_{m,-}=n_{m+1}$ at the incident marks.
Using the measured durations and stiffness integrals of
Section~\ref{rc:subsection}, set
\[
 \bar F_{m,\pm}=\frac1{n_{m,\pm}}\sum_{s\in\mathcal S_{m,\pm}} F_s
 \quad(F=T,I),\qquad
 \Delta_g=w_g+(ad)^{-g}.
\]
Both averages use the time unit of edge $m$, even when $g'=g+1$.

\begin{lemma}\label{rec:measured}
Fix $K$ and the selected periodic pattern. For all sufficiently
large $J$, all admissible $R$ and counts, and every actively matched table
on $4N$ edges, one has
\begin{equation}\label{rec:estimate}
 |\bar F_{m+4p,\pm}-\bar F_{m,\pm}|
 \le C_K\Delta_g\qquad
 (F=T,I,\quad 4\le m,\quad m+4p<4N).
\end{equation}
The constant may depend on the fixed pattern. The sequence
$(\Delta_g)$ is nonincreasing and summable.
\end{lemma}

\begin{proof}
Fix a side and write $S,S'$ for the two sets of sources and $n,n'$
for their sizes. By Lemma~\ref{rec:signed} the two lists use the
same signed chart. For each $s\in S$ and $t\in S'$ the generations
are $g$ and $g+p$. Lemma~\ref{lem:field-drift} gives
\[
 |P_s-P_t|+|Q_s-Q_t|\le C_K w_g .
\]
If both depths are at least $D_*$, Lemma~\ref{rc:pair} now bounds
$|F_s-F_t|$ by $C_K(V_s+V_t+w_g)$. Let $b_s$ be the indicator of
depth less than $D_*$, and define $b_t$ in the same way.
Bounded arc durations and bounded stiffness give, for every pair,
\[
 |F_s-F_t|\le C_K(V_s+b_s+V_t+b_t+w_g).
\]
In chronological order $i=0,\ldots,n-1$ the source depths are
$n-i$ on an outgoing half and $i$ on an incoming half. Hence
$\sum_{s\in S}b_s\le D_*$, even if $n<D_*$. The same bound holds
on $S'$.

By \eqref{sel:stationary}, specialized from \cite[Section~5, (5.1)]{XuG}, we have
$\sum_{s\in S}V_s+\sum_{t\in S'}V_t\le C_K$. Recall why the
clock permits this estimate. With $H_j=\lceil J^2 a^j w_j\rceil$,
the count at either end of an edge in generation $j$ is between
$H_j$ and $C_K H_j$, since $H_j\le H_{j+1}\le a H_j+1$.
Summing the exponentially decreasing end terms costs $O_K(1)$
and the constant term costs $O_K(H_j\delta_j)$, uniformly bounded
by $C_K J^2\ee^{-J}$. The bound $H_j\ge J^2(ad)^j$ gives the
same uniform decay of the passive radii used in that estimate.

Average over all $nn'$ pairs. For either observable,
\[
 \left|\frac1n\sum_{s\in S}F_s-\frac1{n'}\sum_{t\in S'}F_t\right|
 \le\frac1{nn'}\sum_{s\in S}\sum_{t\in S'}|F_s-F_t|
 \le C_K\left(w_g+\frac1n+\frac1{n'}\right).
\]
Both counts are at least $H_g\ge J^2(ad)^g$, which proves
\eqref{rec:estimate}. Finally $ad>1$ and the hypotheses on $w$
give both assertions about $\Delta_g$.
\end{proof}

\subsection{Transport through a period of generations}\label{fb:period}

Use edge time on each arc. For a label $i$ of generation $\ell$, write
$Y=\lambda_i/R$, $\rho_g=Y/a^g$ and $X=J^2a^\ell$. Then
$Y\le Z a^\ell$ for a fixed $Z$ independent of the width $K$. A passive pair satisfies
$x'=\rho_g v$, $v'=-\rho_g c x$ and crosses each seam by the
identity. The tested vector can be chosen independently of the
input that produced $c$. Choose $A\ge1$ independently of the width $K$
with $A^{-1}\le c\le A$.
All arc lengths are in $[d_0,A]$ with $d_0>0$.
The cost $r$ for two nonnegative quantities $U,V$ means that
$U\le \ee^r V$ and $V\le \ee^r U$. Such costs add under
composition. Here $C$ denotes bounds independent of $K$, while $C_K$
may also depend on all data fixed after $K$ and before $J$.

\begin{lemma}\label{fb:block}
Consider a nonempty chain of complete arcs, with durations $T_s$,
stiffness integrals $I_s$ and scaled frequencies $\rho_s$.
For any $b\in[A^{-1},A]$ put
\[
 \tau=\sum_s\rho_s T_s,\qquad e=\sum_s\rho_s(bT_s-I_s).
\]
The cost for $E_b=bx^2+v^2$ between the two ends of the chain is
at most $40A^5\tau^2+4A|e|$.
\end{lemma}

\begin{proof}
Continue the primitive $G'=\rho_s(b-c)$ through the seams,
starting at zero. It ends at $e$ and $|G|\le A\tau$.
For $S=x^2+v^2$ one has $S\le A E_b$ and $|xv|\le S$.
If $4A^2\tau\le1$, the continuous quantity $D=E_b-2G xv$
satisfies $S\le2AD$ and
\[
 D'=-2\rho_s G(v^2-cx^2),\qquad |D'|\le4A^3\rho_s \tau D.
\]
Integrating in both directions gives cost $4A^3\tau^2$. At the
last endpoint $|D-E_b|\le2|e|S$ bounds either quantity by
$(1+4A|e|)$ times the other. If $4A^2\tau\ge1$, direct integration of
$|S'|\le2A\rho_s S$ and the two endpoint comparisons give cost
$2A(1+\tau)\le40A^5\tau^2$. This also covers the zero vector.
\end{proof}

Use the notation of Section~\ref{rec:section}. A block beginning
at generation $j\ge1$ has $4p$ edges, indexed by
$4j\le m<4(j+p)$. The two counts are
\[
 n_{m,+}=J^2 a^g w_g+O_K(1),\qquad
 n_{m,-}=J^2 a^{g'} w_{g'}+O_K(1).
\]
These errors include the ceilings and all permitted integer choices.
For $F=T,I$ define
\[
 \mathcal A_j(F)=\sum_{m=4j}^{4(j+p)-1}
       \left(\bar F_{m,+}+a^{g'-g}\bar F_{m,-}\right),
 \qquad b_j=\frac{\mathcal A_j(I)}{\mathcal A_j(T)}.
\]
The factor $a^{g'-g}$ equals $a$ on the last incoming half of
each generation, and $1$ otherwise. Both durations and integrals
are measured in edge time. We have $\mathcal A_j(T)\ge d_0$,
$\mathcal A_j(T)\le4p(1+a)A$ and $A^{-1}\le b_j\le A$.

Apply Lemma~\ref{rec:measured} to the two measured averages, with
$\Delta_g=w_g+(a d)^{-g}$, where $w_{g+1}\ge d w_g$ and
$a d>1$. The edge weights repeat after $4p$ edges. Since $\Delta$
is nonincreasing,
\[
 |\mathcal A_{j+p}(F)-\mathcal A_j(F)|\le C_K \Delta_j,\qquad
 |b_{j+p}-b_j|\le C_K \Delta_j .
\]
For the second inequality multiply the difference by $\mathcal A_j(T)$,
then use $\mathcal A_{j+p}(I)=b_{j+p}\mathcal A_{j+p}(T)$.
In particular the total variation of these reference values over
consecutive complete blocks is at most $C_K\sum_g \Delta_g<\infty$.

Let $S_j(F)=\sum_s \rho_{g(s)} F_s$ over the entire block, now
including the central flight on each edge. If $j\ge\ell$, then
\begin{equation}\label{fb:measured}
 |S_j(F)-YJ^2 w_j \mathcal A_j(F)|
 \le C_K\bigl(a^{\ell-j}+X(w_j-w_{j+p})\bigr).
\end{equation}
Indeed each flight has bounded $F_s$ and frequency at most
$Za^{\ell-j}$. For a half with mark generation $h=g$ or $g'$,
\[
 \rho_g n_{m,\pm}
 =YJ^2 a^{h-g}w_j+
    O_K\bigl(a^{\ell-j}+X(w_j-w_{j+p})\bigr),
\]
since $j\le h\le j+p$. Multiply by the actual half average,
bounded by $A^2$, and sum. Thus the common main terms cancel in
$e_j=b_j S_j(T)-S_j(I)$, giving
\[
 |e_j|\le C_K\bigl(a^{\ell-j}+X(w_j-w_{j+p})\bigr),\qquad
 0\le \tau_j=S_j(T)\le C_K Xw_j.
\]
Here $a^{\ell-j}\le X w_j$ follows from $J^2a^j w_j\ge1$.
The cancellation uses the signed sum in Lemma~\ref{fb:block}.

\begin{lemma}\label{fb:future}
Assume $\mathcal C_2$ in \eqref{sch:test}.
For each $\xi>0$, choose the width $K$ sufficiently large,
then fix the periodic data and take $J$ sufficiently large.
For each actively matched table, on any interval of complete steps in
$g>\ell+K$, the forward and inverse transfers have operator
norm at most $\exp(\xi H_\ell)$. The bound is uniform in the
finite cutoff, the permitted integer choices and the tested label.
\end{lemma}

\begin{proof}
The generations with $X w_g\le1$ form a suffix. For any nonempty
part of the path in this suffix, let $j_0$ and $j_0+n$ be its first
and last generations. Compare its first endpoint backwards to the start
of $j_0$, traverse $\lfloor n/p\rfloor$ complete periods from there,
then go forward to the last endpoint. Each end piece spans at most
$p$ generations and costs $O_K(1)$ by direct integration, since
$\rho_g H_g\le C Xw_g$ and each generation has at most $C H_g$ arcs.
An empty path costs zero. On successive complete periods starting at $j_0$,
\[
 \sum_j |e_j|\le C_K\left(\sum_{j\ge\ell} a^{\ell-j}
                     +Xw_{j_0}\right)\le C_K
\]
by telescoping. At a change of reference stiffness the two energies
have cost at most $A|b_{j+p}-b_j|$, since $x^2\le A E_b$ for each
admissible $b$. Lemma~\ref{fb:block}, the variation bound and two
outer comparisons with squared Euclidean length now give a total
cost at most $C_K(1+\sum_{Xw_g\le1}(Xw_g)^2)$.

For the earlier generations with $Xw_g>1$, use
the single-arc estimate of \cite[Section~6.1]{XuG} with $b=I_s/T_s$,
which also follows from Lemma~\ref{fb:block}.
The total variation of these actual means on a generation is
bounded by $C_K$ on every actively matched table by Section~\ref{subsec:stationary}.
There are at most $C H_g$ arcs. A whole or partial generation therefore costs
$C_K+C\rho_g^2 H_g$. The coefficient of the quadratic term uses
only the original compact bounds. Indeed, each edge has one
central flight and at most $2H_g+2H_{g+1}$ returns, once $J^2$
exceeds the width of the integer window. Use $H_{g+1}\le2a H_g$.
Since
$Xw_\ell\le H_\ell$ and $H_g\le 2J^2a^g w_g$,
\[
 \sum_{g>\ell+K}\rho_g^2 H_g
 \le C H_\ell\sum_{g>\ell+K}a^{\ell-g}
                  \frac{w_g}{w_\ell}
 \le C' a^{-K}H_\ell .
\]
The full cost is at most
\[
 C'a^{-K}H_\ell+C_K\left(1+
       \sum_g\min\{1,(Xw_g)^2\}\right).
\]
First choose $K$ to make the first term at most $\xi H_\ell/2$.
After fixing the pattern, use the squared test and $H_\ell\ge J^2$
to make the rest at most $\xi H_\ell/2$. Taking square roots
and absorbing the fixed factor between Euclidean and maximum norms into
$\exp(\xi H_\ell/2)$ gives the assertion.
\end{proof}

\subsection{The other far region}\label{fb:past}

The estimate of Lemma~\ref{fb:future} holds also on the part of
the path in $g<\ell-K$. We give the dependence on the general
profile in this argument from \cite[Section~6.1]{XuG}.
Here $\rho_g\asymp a^{\ell-g}$, and $K$ is chosen large.
The short arcs have uniform bounds on $c,c',c''$, with $c$
bounded below by a positive constant. On each arc put
\[
 B=\frac{c'}{2c^{3/2}},\qquad
 D=c^{-1/2}v^2+c^{1/2}x^2+\rho_g^{-1}B xv .
\]
Then $D\asymp x^2+v^2$ and $D'=\rho_g^{-1}B'xv$.
Thus its cost on an arc is $O(\rho_g^{-1})$ in both directions.
Across a seam in the same generation, the cost is at most
$C(|[c]|+\rho_g^{-1})$ by comparison of the two forms.

The active positions at the end of a step agree with the next
stored positions, including the omitted position at the crossing.
For a passive label of generation $k$, the difference of the
squared positions is bounded by $C a^{k-g}R_k^2$. This follows
by integrating on the arc and using the slow increment constraint
if $k<g$, and from the two size bounds if $k\ge g$. At an edge
endpoint the two stored arrays agree. Summing gives
$|[c]|\le C a^{-g}\sum_{k\ge0}a^kR_k^2=o(\delta_g)$.
The total jump size in a generation is at most one for large $J$,
since $H_g\delta_g\le 2J^2\ee^{-J}w_g$.

Returning to squared Euclidean length at the two ends of each
generation portion now gives an overall cost bounded by
\[
 C(\ell+1)+C\sum_{g<\ell-K}H_g a^{g-\ell}
 \le C(\ell+1)+C' a^{-K}H_\ell .
\]
We used monotonicity of $H_g$. Also
$H_\ell\ge J^2(ad)^\ell\ge J^2(1+\ell(ad-1))$. The second
term is absorbed by choosing $K$ and the first by increasing $J$.
The constants multiplying the geometric sum are independent of
the pattern. Taking square roots and comparing the endpoint norms
as before yields the same bound $\exp(\xi H_\ell)$.

This completes the proof of Proposition~\ref{prop:far}.

\subsection{A sharp scalar test}\label{pulse:section}

To separate the role of averaging from the matching equations,
consider $x'=v$, $v'=-c x$ in scaled time. Give generation $g$
length $2\pi Xw_g$, where $X=J^2a^\ell$. In each generation
allow any finite piecewise constant $1/4\le c\le4$ with variation
at most $8$ and mean one. Join $(x,v)$ continuously and allow
jumps of $c$ between generations. A path visits consecutive
generations. The first and last may be shortened arbitrarily,
keeping the variation bound but dropping the mean condition there.

\begin{proposition}\label{pulse:sharp}
Condition $\mathcal C_2$ is equivalent to the following property.
For each $\varepsilon>0$ there is $K$ such that for all sufficiently
large integers $J$, all $\ell$ and every finite path in $g>\ell+K$,
the cost for $x^2+v^2$ is at most $\varepsilon X w_\ell$.
\end{proposition}

\begin{proof}
On a constant piece $cx^2+v^2$ is conserved, and a jump has cost
at most $4|[c]|$ in this energy. The two end comparisons cost at
most $4$ each. This gives cost $40$ on any generation portion.
On a full generation Lemma~\ref{fb:block} with $b=1$ also gives
$40\cdot4^5(2\pi Xw_g)^2$, by parametrizing each constant piece
on $[0,1]$ with rate equal to its length. Thus $\mathcal C_2$
suffices since the two end pieces cost at most $80$ and
$Xw_\ell\ge J^2$.

Conversely, if $Xw_g\ge1$, use $c=1/4$ for time $\pi$ and $c=4$
for time $\pi/4$, in either order, then $c=1$ for the remaining
time. The signed integral errors cancel and the variation is at
most $27/4$. The two quarter turns give
$\operatorname{diag}(-1/4,-4)$ or $\operatorname{diag}(-4,-1/4)$.
Choose the order expanding the larger incoming component.
The final rotation preserves length, so each such generation
multiplies squared length by at least $8$. Since $w$ is
nonincreasing, the heavy generations beyond $\ell+K$ are
consecutive. Starting with unit length and using all of them
bounds their number by $\varepsilon Xw_\ell/\log 8$ under the
asserted property. Proposition~\ref{fb:count-iff} gives
$\mathcal C_2$.
\end{proof}

The necessity here concerns the scalar comparison class. The
pulses are freely chosen and need not arise on a Kirchhoff orbit.

\section{Selection of a common sequence of waits}\label{sec:selection}

We now apply the estimates to the fixed points of
Section~\ref{sec:finite}. We first remove the radial constraints on
the provisional passive variables. The remaining conditions involve
angles of products on bounded bands of generations. To select the
integer counts we must control all possible values of these angles
for a common prefix of a count list.

\subsection{Passive bounds and removal of the constraints}
\label{subsec:sel-remove}

We may now use Proposition~\ref{prop:far}. Its recurrence input
is Lemma~\ref{rec:measured}, obtained from
Lemmas~\ref{lem:field-drift} and~\ref{rc:pair} and
\eqref{sel:stationary}. These estimates use only the trial bounds
and active equations. On any far
subpath, in either direction, the gain is at most
$C_K\ee^{\xi H_\ell}$. This is where the quadratic condition
\eqref{sch:test} replaces the linear sum in \cite[(6.2)]{XuG}.
The coefficient multiplying the geometric error $a^{-K}H_\ell$
was fixed on the original compact box. Terms depending on the
chosen period and inverse constants are absorbed by increasing
$J$ afterwards.

\paragraph{The products inside a band.}
We recall the reduction in \cite[Section~6.2, (6.3)--(6.8)]{XuG}
to specify precisely which angle is tested. Every normalized
subproduct has norm at most $C_K$. Up to signs the full chronological
product is, with uniform error $o(1)$, a product of fixed invertible
flight matrices and the following half matrices. At a hyperbolic
end the factor has rank one. At an elliptic end it is a fixed
invertible matrix on the cut side and a rotation in fixed coordinates
on the mark side, of angle $\sum_s\theta(W_{i,s})$.

Indeed, $\|L-W\|\le C_K\ee^{-\mu d_s}$ by the convergence of
$L^0$ to $U$. The normalized comparison matrices on a half
come from
\[
 F_W(t)=\cos t\,\Id+\sin t\,\frac{W-\cos\theta(W)\Id}{\sin\theta(W)}
 \quad\text{or}\quad
 F_W(t)=\Pi_W+t(\Id-\Pi_W),
\]
respectively in the elliptic and hyperbolic cases. Here $\Pi_W$
is the projection onto the expanding eigenspace along the
contracting line. In the
second formula take the sign of the expanding root out of each
factor and set $t$ equal to the inverse square of its modulus.
In the first formula use $t=\theta(W)$. The parameters compose
by addition or multiplication, respectively. For real angles and
for $0\le t\le1$ in the second case, dependence on $W$ is
uniformly Lipschitz. Compare each partial product with $F_W$
at its last matrix and composed parameter. The error of one
recurrence is bounded by $C_K(\ee^{-\mu d_s}+\|\Delta W\|)$.
Telescoping on all deep subintervals bounds the maximum product
norm by $C_K$ plus itself times an arbitrarily small number,
by the variation bound above. The bounded number of shallow
steps restores the full estimate. Passing first to long halves,
then increasing the shallow cutoff, gives the asserted factors
by the nominal tail limits in \cite[Section~6.2]{XuG}. In particular
the contracting parameter tends to zero, while the whole elliptic
rotation is retained at the mark.

If $L_{\rm ch}$ is the chronological transfer, reverse travel
uses $\op{adj}(L_{\rm ch}/D)=L_{\rm ch}^{-1}/D$, since
$\det L_{\rm ch}=1$. Adjugation preserves the Euclidean operator
norm in dimension two. The inner half of every nonempty band is
hyperbolic in the orientation towards its switch. Its limiting image
is the line of $e$, using the chronological kernel for reverse
travel. Hence $\|(\Id-ee^\mt)\mathsf{Q}\|=o(1)$ on these bands, even if
the limiting product vanishes.

\paragraph{Scalar tests.}
Write each rank-one factor as a nonzero column times a nonzero
row. In chronological order, the scalar for a gap pairs the
earlier column with the later row through the intervening
invertible matrices. At a common hyperbolic mark the intervening contraction
is nonzero by the complementary lines. Across a single flight a
zero would connect the backward decaying line to the forward
decaying line, contrary to the frequency exclusions. The identification
of these lines uses the tail dichotomy of \cite[(6.5)]{XuG}.
In every other gap the elliptic halves occur in complete marks.
Their adjacent rotations add. At the last such mark $m$, the
remaining test in fixed elliptic coordinates is
\begin{equation}\label{sel:test}
 \frac{|b^\mt\rot(\Phi_{i,m})v|}{|b|\,|v|}\ge \tau_*,
 \qquad
 \Phi_{i,m}=\sum_{s\text{ on both halves at }m}\theta(W_{i,s}).
\end{equation}
Here $\rot$ is ordinary planar rotation, $b$ is fixed and
$v$ depends Lipschitz continuously on the earlier angles in that
gap. Both vectors have lengths uniformly bounded above and below
by positive constants, by the finite list of invertible factors
and their inverses. All $2n_m$ returns contribute in forward time,
also for a band after removal.

Take $0<\tau_*<1/4$ so small that
$4\tau_*\le|\sin(2q\theta(U))|$ for every nominal elliptic type
and every integer $1\le q\le W_0$. This uses a finite list of irrational angles
in units of $\pi$, and is vacuous for the empty list.
If all tests in a band pass, its model product has norm bounded
away from zero by the contractions and the exterior invertible
factors. Since $\|\mathsf{Q}\|\le|\mathsf{Q}^\mt e|+\|(\Id-ee^\mt)\mathsf{Q}\|$,
the uniform product error and the perpendicular estimate give
$|\mathsf{Q}^\mt e|\ge 2b_0$ for some fixed $0<b_0<1/2$.
For an empty band $\mathsf{Q}=\Id$. This chooses the floor in
\eqref{sel:line} using only the finite model. The preceding bounds
were uniform over all trial tables satisfying the active equations,
independently of that floor.

Thus we can fix $K$, then the period and factors, then $\chi$
and $b_0$, before taking $J$ large. All further lower bounds on
$J$ are uniform for $R\ge\ee^{4J}$ and precede the choice of
counts. Even before imposing the tests,
$|h-e|\le b_0^{-1}o(1)$ on a nonempty band and $h=e$ otherwise.
Hence $h_\chi=h$ for large $J$. By \eqref{sel:trialpass},
$D_r/D\le1$, the subproduct bound and the far estimate,
\[
 |\widehat Z_r|
 \le C_K\ee^{\xi H_\ell}|Z_\diamond|
 \le C_K\ee^{-(4r_*-\xi)H_\ell}=o(R_\ell).
\]
Thus both radial modifications are inactive at every capped fixed
point. We call such a point a clipped solution, retaining only the
denominator floor in \eqref{sel:line}. All far steps now obey the
ordinary transfer equation. It remains to secure the tests for
every switch.

\subsection{Comparison at a fixed prefix}\label{subsec:sel-prefix}

Consider two clipped solutions at the same $J,R$, retaining the
same test ending at $m$. Their cutoffs may differ. Suppose the
counts agree strictly before $m$ and write $q=n_m^{(2)}-n_m^{(1)}$.
We claim, uniformly in both continuations and both solutions,
\begin{equation}\label{sel:phase}
 \begin{aligned}
 \Phi_{i,m}^{(2)}-\Phi_{i,m}^{(1)}&=2q\theta(U_{i,m})+o(1),\\
 \Phi_{i,h}^{(2)}-\Phi_{i,h}^{(1)}&=o(1)
 \qquad (h<m\text{ elliptic in the gap}).
 \end{aligned}
\end{equation}
We verify the common-prefix argument of \cite[Lemma~7]{XuG}
with the present hypotheses. In particular we use the new
bidirectional far estimate in the comparison of two different
trajectories.

Put $k=j(m)$ and $b'=4(k+1)$. Both halves at $m$ are present,
so $0<m<4N$ at either cutoff and both lists reach mark $b'$.
Use the smaller count at each mark before $b'$ and end on the
planar incoming half at $b'$ after $\lfloor H_{k+1}/2\rfloor$
returns from its cut. This leaves a further genuine central return
in each list. To match a common half of length $n$ to one of
length $n+r$, index returns from the cut starting at zero. Keep
indices below $\lfloor n/2\rfloor$ and add $r$ to the rest.
Match sources of the selected steps, identifying flights directly.
Thus any intervening extra returns occur after the selected step
in chronological order, also when the cut indices decrease.
All skips are in the central third for large $J$, since
$r\le W_0$. They involve at most four marks, in generations
$k-1$ or $k$ when present. Each table has at most $8W_0$
of them. The artificial end and the following step are central
even when $N=k+1$.

Let $A$ be the maximum unweighted active difference on the
matched rows, and $B$ the maximum Euclidean passive difference after
multiplication by $\ee^{-2\xi H_\ell}$. Extend missing slots
by zero and put $\D=\max(A,B)$. At every matched source
\[
 \sum_{i\ {\rm passive}} R_\ell|\Delta Z_i|
 \le 2B\sum_\ell\ee^{-(r_*-2\xi)H_\ell}=o(1)B .
\]
On a matched step in generation $j$, for a common tested label,
\cite[Lemma~3, (3.5)]{XuG} gives
\begin{equation}\label{sel:matched}
 \|\Delta L_{i,s}^{\pm1}\|\le C a^{\ell-j}\D,\qquad
 \|\Delta Y_s-A_s\Delta u_s\|\le o(1)\D .
\end{equation}
Indeed the two matched inputs either use the same nominal step or
both lie deep on one half. In the latter case the derivative at
the common nominal step tends to the marked derivative. The
difference estimate uses equal actual frequencies in the two
systems on every common label. Its passive feedback term is
absorbed by $\sum_\ell a^\ell R_\ell^2=o(1)$ and its lift and
crossing estimates use only the uniform local bounds already proved.
In particular the error in the second estimate is proportional to
the joint difference, which can be much smaller than $\eps^2$.

For this comparison call a label old if $\ell+K+3\le k$.
The active interval and bands of each such label lie strictly
before $m$, since its future band ends by mark $4(\ell+K+1)$.
Both cutoffs retain these bands unchanged. They contain
$O_K(H_\ell)$ steps by \eqref{sel:clock}. Each normalized
factor and each logarithmic divisor changes by $O_K(\D)$.
Telescoping between bounded normalized subproducts and summing
logarithms on the complementary segments gives
\[
 \|\Delta \mathsf{Q}_r\|+|\Delta(D_r/D)|+
 |\Delta\zeta|+|\Delta h|\le C_K H_\ell\D .
\]
Here the exponential is Lipschitz on the nonpositive real axis
and the floor $b_0^2$ is fixed. Projecting the external endpoint
difference perpendicular to the first solution's line therefore
costs $O_K(H_\ell R_\ell^4)\D=o(1)\D$ by \eqref{sel:end}.
For the remaining labels the radii themselves are $o(\delta_k)$
by \eqref{sel:tail}. This covers all missing labels.

On each skip the active change is $O_K(\delta_k)$ by
\eqref{sel:stationary} and $\delta_{k-1}=a\delta_k$ if $k>0$.
Thus the aligned recurrence errors are bounded by
$C_K\delta_k+o(1)\D$. Internal join differences and the initial
perpendicular datum vanish. At the artificial end use the next
return, writing $u,u^+$ for its input and output. The two
increments are $O_K(\delta_k)$, and \eqref{sel:matched} at
that source gives $\Delta u^+=A_{\rm end}\Delta u+o(1)\D$
with the marked derivative. Hyperbolicity bounds
$(\Id-A_{\rm end})^{-1}$, giving the same estimate for the
terminal discrepancy as for the recurrence errors. Applying the
unweighted inverse on the shortened prefix yields
$A\le C_K\delta_k+o(1)\D$.

Throughout an old band \eqref{sel:trialpass} now gives a difference
$O_K(\D)$, since $|\Delta\kappa|\le C A$ and
$H_\ell R_\ell^4$ is bounded. Start at the common outer node
and follow the exact far transfers to a matched row. Insert
identities opposite all skips. If $U_t,V_t$ denote the two
transfer lists in order of travel and $Z_t,Z'_t$ the two
propagated pairs, then
\[
 \Delta Z_{t+1}=U_t\Delta Z_t+(U_t-V_t)Z'_t .
\]
Every remaining product of $U_t$'s is a true far subpath upon
deleting identities, so costs at most $C_K\ee^{\xi H_\ell}$
even across skips. We have $|Z'_t|\le C R_\ell$.
Matched differences sum to at most
$C\sum_j H_j a^{\ell-j}\D\le C J^2a^\ell\D$.
The skips are in the far future of this old label, each with
$\|L-\Id\|\le C a^{1+\ell-k}$ by integration. Thus
\[
 |\Delta Z_i|
 \le C_K\ee^{\xi H_\ell}
 \bigl((1+J^2a^\ell R_\ell)\D+a^{\ell-k}R_\ell\bigr).
\]
Multiplication by $\ee^{-2\xi H_\ell}$ makes the coefficient of
$\D$ uniformly small. For the other term division by $\delta_k$
leaves at most $C_K\ee^J a^\ell\ee^{-(r_*+\xi)H_\ell}=o(1)$.
Together with the recent labels this gives
$B\le o(1)\D+o(\delta_k)$, hence $\D\le C_K\delta_k$.

Finally, at a matched elliptic return in the gap, the nominal
matrices agree except possibly for shifted indices at $m$.
There the nominal mismatch is $O_K(\ee^{-\mu H_k/3})$ by
the depth bound. Smoothness of the angle and \eqref{sel:matched}
therefore give an error $O_K(\delta_k)$ per matched return.
There are $O(H_k)$ of them per mark and $H_k\delta_k=o(1)$.
Each extra return contributes $\theta(U_{i,m})+O_K(\eps)$.
The two halves contribute with the same sign, giving \eqref{sel:phase}.

\subsection{All witnesses and a common subsequence}

\begin{proposition}[Simultaneous finite selection]\label{prop:finite-selection}
For every sufficiently large integer $J$ and every integer
$R\ge\ee^{4J}$ there is an infinite list of counts in
\eqref{eq:wait} with the following property. For every $N\ge1$
clipped solutions exist, and each one gives an exact finite
trajectory of \eqref{sel:modal}. In the auxiliary time each generation
$j<N$ has duration comparable to $J^2w_j/R$. Every retained
label satisfies
\begin{equation}\label{sel:bothways}
 |Z_i(t')|\le C_K\exp(C_KH_\ell)|Z_i(t)|
\end{equation}
for all pairs of times on that trajectory, in either order.
The constants are independent of $N$.
\end{proposition}

\begin{proof}
Consider the entire tree of finite count prefixes. Put the tests
on the infinite itinerary. A cutoff can delete a chronological
suffix of a future band. For a retained label its past band is
complete. Thus every finite test belongs to the original list
with both halves of each intermediate mark present.
At most $W_0$ tests end at any one mark $m$, since the tested
label is passive on its outgoing edge, $|\ell-j(m)|\le K$,
and each label contributes at most once there.

At an arbitrary prefix strictly before $m$, forbid a candidate
integer for a given test if there exists \emph{any} permitted
continuation, cutoff retaining the test and clipped solution
failing \eqref{sel:test}. Suppose two different integers are
forbidden, with difference $q>0$. Use their two witnesses in
\eqref{sel:phase}. The earlier rotations give unit input vectors
that differ by $o(1)$, and the final row $b^\mt$ is fixed.
If $x$ is the angle from $b$ to the first rotated input,
the two failures imply
\[
 4\tau_*\le|\sin(2q\theta(U_{i,m}))|
 \le |\cos x|+|\cos(x+2q\theta(U_{i,m}))|
 \le 2\tau_*+o(1).
\]
This is impossible uniformly for large $J$. Hence each test
forbids at most one integer. Of the $W_0+1$ successors at least
one survives at every prefix. One may choose any surviving
successor recursively. The protection at $m$ holds on the whole
subtree below that choice, even if later counts vary arbitrarily.
The same argument works on any tree of admissible prefixes with
more available successors at each node than tests ending there.
For the full tree this is the argument of
\cite[Proposition~8]{XuG}. Multiple fixed points with identical
counts are allowed throughout.

For the selected list every retained test passes at every clipped
solution. Thus $|\mathsf{Q}^\mt e|\ge2b_0$, so $e^\mt \mathsf{Q}\zeta=1$ and
$\mathsf{Q}\zeta=h$. Formula \eqref{sel:trialpass} now continues exactly
to $Z_\diamond$. All stored equations agree, and at each join
the omitted velocity is the same positive root of the energy
equation on both sides. Returning to the auxiliary time variable gives the
same autonomous system with frequencies $\lambda_i$ on every
arc. Uniqueness joins these arcs.

The duration follows from the upper and lower step bounds and
\eqref{sel:clock}. For \eqref{sel:bothways} use the two far
estimates outside $|j-\ell|\le K$. Within this range there are
at most $C_KH_\ell$ steps by \eqref{sel:clock}. Each has bounded
gain in either direction, including partial steps, by the local
energy estimate for a test oscillator. This applies also to a
label while it is active, since its equation in the actual
coefficient is linear.
\end{proof}

\paragraph{The diagonal choice.}
Keep $J,R$, the infinite frequencies and the selected list fixed.
Choose one trajectory for each cutoff. Extend absent labels by zero
and extend the trajectories constantly past their endpoints to a
common compact time interval, available by $\sum_jw_j<\infty$.
Energy bounds the pairs uniformly and bounds the Lipschitz
constant of each fixed pair by $C\lambda_i$.
By compactness of bounded duration intervals and Arzel\`a--Ascoli,
one diagonal subsequence gives convergence of every fixed step
duration and uniform convergence of each fixed pair. Since counts
are fixed, every fixed generation duration converges as well.
The endpoint times converge to the sum of the limiting durations
by the summable majorant. Consequently the terminal pairs, the
bounds on passive entries and \eqref{sel:bothways} can be used on
this same subsequence in Section~\ref{sec:limit}. The terminal
estimate and the preterminal orbit thus come from the same finite
solutions.

\section{The physical solution and its trace}\label{sec:limit}

We complete the proof of Theorem~\ref{thm:schedule}. We keep the
choices in Proposition~\ref{prop:finite-selection} throughout.
The compactness argument uses the estimates of \cite[Section~8]{XuG}.
We give the details that identify the same limit at interior and
terminal times, and the dependence of its rates on $w$.

\subsection{Passage to the infinite string}

Write $s$ for elapsed time in the equation with constant term $\beta$.
In this variable \eqref{sel:modal} uses $\rho_i=\lambda_i$ on every
edge. Denote the limiting duration of generation $j$ by $d'_j$ and
put
\[
 s_j=\sum_{k<j}d'_k,\qquad T_0=\sum_{k\ge0}d'_k.
\]
We have $0<T_0<\infty$ since $d'_j\asymp J^2 w_j/R$.
Write $Y_i=(x_i,v_i)$ for the uniform limit of the individual
pairs, with the constant extensions used in the diagonal choice.
For each fixed $i$ of generation $\ell$, the last row at every
cutoff $N>\ell$ contains this label as a passive pair or an external
endpoint. The end times converge to $T_0$, so, with a fixed change
of norm,
\begin{equation}\label{eq:terminal-envelope}
 |Y_i(T_0)|\le C\ee^{-r_*H_\ell}.
\end{equation}
The argument takes a limit in each fixed coordinate. We have no
estimate making the unweighted energy in all the remaining
coordinates small uniformly up to $T_0$.

For $b<T_0$ choose $j$ with $s_j>b$. All sufficiently large
truncations reach generation $j$ after $b$. Every label with
$\ell>j$ is then passive on $[0,b]$ and has norm bounded by
$C\ee^{-r_*H_\ell}$ even inside each step. The estimate
\eqref{sel:tail} shows that the limit is uniform on this interval
in each Hilbert norm
\[
 \|Y\|_m^2=\sum_i\lambda_i^{2m}|Y_i|^2,\qquad m=0,1,2,\ldots .
\]
The integral equations and energy identity thus pass to the limit.
As multiplication by $\lambda_i$ is bounded from level $m+1$
to level $m$ and $S=\sum_i x_i^2$ is smooth at level zero,
differentiating the equations inductively gives every time derivative
in every one of these spaces. Hence
\[
 w^{\rm aux}(s,x)=\sum_i\frac{x_i(s)}{\lambda_i}e_{\lambda_i}(x),
 \qquad \partial_s w^{\rm aux}(s,x)=\sum_i v_i(s)e_{\lambda_i}(x)
\]
define a smooth real displacement and velocity up to the spatial
endpoints. Indeed $\sum_i\lambda_i^{-2}<\infty$ by injectivity,
so Cauchy--Schwarz with one more power than required gives locally
uniform convergence of every differentiated series. The functions
and all their even spatial derivatives vanish at both ends.
Orthonormality of the normalized cosines gives
$\|\partial_x w^{\rm aux}\|_2^2=S$. Substitution yields
$w^{\rm aux}_{ss}+(\beta+S)Aw^{\rm aux}=0$.

Now take
\begin{equation}\label{eq:rescale}
 t=\sqrt\beta\,s,\qquad T=\sqrt\beta\,T_0,\qquad
 u(t,x)=\beta^{-1/2}w^{\rm aux}(s,x).
\end{equation}
Then $u_t=\beta^{-1}\partial_s w^{\rm aux}$,
$u_{tt}=\beta^{-3/2}\partial_s^2 w^{\rm aux}$ and
$\|u_x\|_2^2=S/\beta$, which proves \eqref{eq:string}. In particular

\begin{equation}\label{eq:energyconstants}
 E_{\lambda_i}(z(t))=\beta^{-1}x_i(s)^2+\beta^{-2}v_i(s)^2,\qquad
 \HH(z(t))=E/\beta^2=2\,002\,000 .
\end{equation}
Unused positive integers have zero coefficients. This fixed spectrum
persists all the way to the terminal coordinates.

\subsection{Uniform estimates on whole generations}

Put $t_j=\sqrt\beta\,s_j$ and $B_j=\{F_j,G_j,F_{j+1},G_{j+1}\}$.
In the interior of generation $j$ each fixed time eventually lies in
that same generation of the truncations. Away from $B_j$ the
passive bound therefore passes to the limit, and by continuity
holds at both endpoints too. Since $\beta S+S^2/2\le E=\beta+1/2$, we have $S\le1$, so
$E=\sum_i v_i^2+(\beta+S/2)S\le\sum_i|Y_i|^2$.
Increase the initial threshold on $J$
so that $2C^2\sum_\ell \ee^{-2r_*H_\ell}<E/2$.
Thus
\begin{equation}\label{eq:packet}
 \sum_{i\in B_j}|Y_i(s)|^2\ge E/2
 \qquad (s_j\le s\le s_{j+1}).
\end{equation}
The four frequencies are comparable with $Ra^j$. The complement
has bounded contribution to every fixed moment by \eqref{sel:tail}.
Together with \eqref{eq:energyconstants} this proves
\eqref{eq:bandrate}. The single threshold on $J$ was chosen using
the zeroth moment. Once fixed, the exponential tail controls all
powers, with constants allowed to vary with the order.

The generation lengths have a summable majorant proportional to
$w_j$ and are bounded below by a positive multiple of it.
Throughout the closed interval $[t_j,t_{j+1}]$ the remaining time
is between positive constant multiples of $\sum_{k>j}w_k$ and
$\sum_{k\ge j}w_k$, respectively. The former sum is at least
$d$ times the latter. This proves \eqref{eq:partition}.
Taking $V=U=R'$ in \eqref{nat:window} gives the same estimates
with the samples $\phi(R'a^k)/(R'a^k)$ for every fixed $R'>0$.
The sampling factor here is independent of the rounding parameter $R$.

For eventually positive nondecreasing $\phi$, split $[M(t),\infty)$
at $a^kM(t)$, $k=0,1,\ldots$. While $t$ is in the $j$th interval,
each piece has integral of $\phi(y)/y^2$ comparable with
$w_{j+k}$ by \eqref{nat:window} and \eqref{eq:bandrate}. In this
argument the comparison constants are common to all sufficiently
large $j$ and all $k$. This proves convergence and
\eqref{eq:cont-clock}. Inverting a comparison of this type requires
care. Section~\ref{iv:section} illustrates the consequences when
$F$ varies slowly.

\subsection{Energy loss, maximality and the critical radius}

Use $Y_i(T_0)$ in the two sine expansions and scale as in
\eqref{eq:rescale}. By \eqref{eq:terminal-envelope} this defines
a pair $z_*=(u_*,v_*)$ of smooth functions satisfying all the even
boundary conditions. Their spectral power norms are finite at
every real exponent. The convergence of each coordinate to its
terminal value implies weak convergence in $H^1_0\times L^2$ by
density of finite sums and the uniform energy bound.

Let $D=2C^2\sum_{\ell\ge0}\ee^{-2r_*H_\ell}$.
The terminal auxiliary energy is at most $(1+\beta)D+D^2/2$,
which is at most $E/2$ for large $J$. Scaling gives
$\HH(z_*)\le1\,001\,000$, proving \eqref{eq:loss}. Strong
convergence along any sequence would have to be to this weak limit
and would preserve energy, an impossibility.

For a second smooth solution $\widetilde u$ with the same data put
$v=u-\widetilde u$ and $c_u=1+\|u_x\|_2^2$. Integration by parts
on a common compact time interval gives
\[
 \frac{\dd}{\dd t}\big(\|v_t\|_2^2+c_u\|v_x\|_2^2\big)
 =c_u'\|v_x\|_2^2+
  2(c_{\widetilde u}-c_u)\langle A\widetilde u,v_t\rangle .
\]
The right side is bounded above by a constant times the difference
energy by Cauchy--Schwarz. Uniqueness follows from the zero initial
value. A longer smooth solution would therefore give a strong trace,
so $T$ is the maximal smooth lifetime.

For fixed $J,R$ there are constants $0<c_0\le C_0$ such that
\begin{equation}\label{eq:weight-index}
 c_0 H_\ell\le\phi(\lambda_i)\le C_0 H_\ell
 \quad(i=F_\ell,G_\ell).
\end{equation}
This uses only \eqref{nat:window}, $\lambda_i\asymp Ra^\ell$,
and the factor of at most two for rounding the counts. At each
$s<T_0$ all sufficiently high pairs are passive and bounded by
$C\exp(-r_*H_\ell)$. The index where this begins may depend on $s$.

By \eqref{eq:terminal-envelope} the same estimate holds for the
trace. Hence $0<r_0<r_*/C_0$ yields actual convergence of each
series by comparison with $\sum_\ell\exp(-2(r_*-C_0r_0)H_\ell)$.

For the upper cutoff on admissible radii choose for each $j$ a
label $i_j$ in \eqref{eq:packet} with
$|Y_{i_j}(s_j)|^2\ge E/8$. The two-way bound
\eqref{sel:bothways} passes from the finite systems to any two
times up to and including $T_0$. Indeed one can clip both times
at the finite end times before taking the coordinate limits.
Thus, writing $\ell_j\in\{j,j+1\}$ for the generation of $i_j$,
\[
 E_{\lambda_{i_j}}(z)\ge c\exp(-C H_{\ell_j})
\]
at every stated pair $z$, including $z_*$. As these frequencies
go to infinity, for each $r\ge r_1$ with $2r_1c_0>C$ the weighted
terms fail to tend to zero. Choose $r_1>r_0$. This proves the
common bounds, with no assertion that the trace has precisely the
initial radius.

Finally, on each compact time interval before $T$, the derivative
of $p_n^2+c_u n^2 q_n^2$ is $c_u'n^2q_n^2$. Positivity of $c_u$
and boundedness of $c_u'$ there give uniform comparison of the modal
energies in both directions, independent of $n$. Thus every fixed
nonnegative weighted summability test is invariant, including the
one at a critical radius. This completes the proof of
Theorem~\ref{thm:schedule}.

\section{Necessary growth from the initial spectrum}
\label{nec:section}

Let $u$ be any smooth solution on $[0,T)$, where $0<T<\infty$.
We suppose $M$ is unbounded there, except in
Theorems~\ref{nec:virial} and~\ref{nec:terminal-derivative},
which hold without this assumption.
For the normalised Dirichlet modes of frequency $n\ge1$ put
$q_n=\langle u,e_n\rangle$, $p_n=q_n'$, and
$\mathcal E_n=p_n^2+n^2q_n^2$. Write
\[
 S=\sum_n n^2q_n^2,\quad c=1+S,\quad
 E=\sum_n\mathcal E_n+\tfrac12 S^2,\qquad
 U(t)=\int_0^t M(v)^2\,dv,\quad I(h)=U(T-h).
\]
Here $E$ is the conserved doubled energy and
$M^2=\sum_n n^2\mathcal E_n$. We have $1\le c\le C_*:=\sqrt{1+2E}$
and $E>0$ whenever $M$ is unbounded. A radius $r>0$ is admitted for
$\phi$ when
\begin{equation}\label{nec:data}
 \sum_{n\ge1} \exp(2r\phi(n))\mathcal E_n(0)<\infty .
\end{equation}
The values $\phi(n)$ may be arbitrary real numbers.

\subsection{A uniform estimate at a real frequency}

We recall the mode estimate of \cite[Theorem~9, equation (9.2)]{XuG}.
We include the calculation since both the endpoint correction and the
coefficient in the exponent enter the constants below. Put
$K=\sum_n n^2p_n^2$, $V=\sum_n n^4q_n^2$, and
$\beta=c'/(2c^{3/2})$. The equation gives
\[
 M^2=K+V,\qquad (c')^2\le4(c-1)K,\qquad c''=2K-2cV.
\]
An initially zero pair remains zero. Otherwise
$D=c^{-1/2}p_n^2+c^{1/2}n^2q_n^2$ stays positive by uniqueness
for the scalar linear equation. With $L=\log D$, $x=q_np_n/D$ and
$\theta=(p_n^2-cn^2q_n^2)/(p_n^2+cn^2q_n^2)$,
\[
 D'=-\beta(q_np_n)',\qquad
 L'=-\frac{c'}{2c}\theta=-\beta(x'+xL'),\qquad |x|\le(2n)^{-1}.
\]
In $\beta'-\beta L'=c^{-3/2}
 [K-cV-(3-\theta)(c')^2/(4c)]$ the final subtracted term
is between $0$ and $cK$, by $|\theta|\le1$ and $4(c-1)\le c^2$.
Thus $|\beta'-\beta L'|\le M^2$. Taking $\theta=0$ in this
calculation also gives $|\beta'|\le M^2$.
Integrating $L'=-(\beta x)'+(\beta'-\beta L')x$ and comparing
$D$ to $\mathcal E_n$ yields
\begin{equation}\label{nec:mode}
 \mathcal E_n(t)\le C_*\mathcal E_n(0)\exp(Q(t)/n),\qquad
 Q(t)=\frac{|\beta(0)|+|\beta(t)|+U(t)}2\le |\beta(0)|+U(t).
\end{equation}
All differentiations are on compact subintervals before $T$.

We first remove the endpoint term without imposing any weight.
Boundedness of $U$ in \eqref{nec:mode} would bound $M^2$ by
a constant times $M(0)^2$, so $U(t)\to\infty$ as $t\uparrow T$.
For each $d>0$, split the series for $M^2$ at
$N=(|\beta(0)|+U(t))/d$. Below $N$ use the energy bound, and at
$n\ge N$ use the coarse exponent in \eqref{nec:mode}. This gives
\[
 M(t)^2\le E N^2+C_* e^d M(0)^2.
\]
Dividing by $U(t)^2$ and then sending $d$ to infinity proves
$M(t)=o(U(t))$. Since $|\beta(t)|\le M(t)$, we have
\begin{equation}\label{nec:ratio}
 U(t)\longrightarrow\infty,\qquad Q(t)/U(t)\longrightarrow\tfrac12 .
\end{equation}

At each fixed smooth time every polynomial moment of the modal energy
is finite. Indeed the boundary values of $u$ and all its even spatial
derivatives vanish. Inductively, twice differentiating the boundary
identity for $\partial_x^{2j}u$ in time gives
$c\,\partial_x^{2j+2}u=0$ there. The same boundary identities for
$u_t$ follow by differentiation. Repeated integrations by parts in
the sine coefficients now give the claim. In particular for every
$0<d<2r$,
\begin{equation}\label{nec:moment}
 C_d:=C_*\sum_n n^2 e^{d\phi(n)}\mathcal E_n(0)<\infty .
\end{equation}
For $(2r-d)\phi(n)\ge2\log n$ use \eqref{nec:data}. On the
complement use the moment of order $2+2d/(2r-d)$.

Call $G$ a lower bound for the spectral costs if for every sufficiently
large real $N$,
\begin{equation}\label{nec:cost}
 G(N)\le n\phi(n)\qquad\text{for every integer }n\ge N .
\end{equation}
Given $0<z<4r$, choose $z/2<d<2r$. By \eqref{nec:ratio},
$Q(t)\le (d/z)U(t)$ for all sufficiently late $t$. Thus
\begin{equation}\label{nec:cut}
 U(t)\le zG(N)\quad\Longrightarrow\quad M(t)^2\le E N^2+C_d
\end{equation}
uniformly for all such $t$ and all sufficiently large $N$.
Indeed $n\ge N$ implies $Q(t)/n\le d\phi(n)$, while frequencies
$n<N$ cost at most $E N^2$. The uniformity in both variables
allows the use of moving comparison profiles.

\subsection{The continuous clock for a monotone cost}

\begin{theorem}\label{nec:general}
Assume \eqref{nec:data} and \eqref{nec:cost}, and suppose that $G$
is nondecreasing on $[x_0,\infty)$ for some $x_0\ge0$.
For every $0<z<4r$ and all sufficiently small $h>0$,
\begin{equation}\label{nec:positive}
 2\int_{x_0}^{\infty}\frac{(zG(v)-I(h))_+}{v^3}\,dv\le E h,
 \qquad w_+=\max(w,0).
\end{equation}
If $G(v)\to\infty$, then $G(v)/v^3$ is integrable at infinity
and for all sufficiently large $N$ and sufficiently small $h>0$,
\begin{equation}\label{nec:full}
 I(h)\le zG(N)\quad\Longrightarrow\quad
 2z\int_N^\infty\frac{G(v)}{v^3}\,dv\le E h+\frac{I(h)}{N^2}.
\end{equation}
In particular an eventually positive nondecreasing weight admits
$G(v)=v\phi(v)$. Writing $F_\phi(N)=\int_N^\infty\phi(v)v^{-2}\,dv$,
we then have $F_\phi(N)<\infty$ for large $N$ and
\begin{equation}\label{nec:weight}
 I(h)\le zN\phi(N)\quad\Longrightarrow\quad
 E h\ge 2zF_\phi(N)-\frac{I(h)}{N^2}
      \ge z\left(2F_\phi(N)-\frac{\phi(N)}{N}\right).
\end{equation}
\end{theorem}

\begin{proof}
Fix $z<z'<4r$ and put $E'=(z'/z)E$.
Using \eqref{nec:cut} with $z'$ we can choose $N_0>x_0$ and
$t_0<T$ such that for every $x\ge N_0$ and $t_0\le v<T$,
\[
 U(v)\le z'G(x)\quad\Longrightarrow\quad U'(v)\le E' x^2.
\]
Take $t=T-h\ge t_0$, $B=U(t)$ and $L(x)=\max(z'G(x),B)$.
For $a>1$ set $x_j=a^jN_0$, $L_j=L(x_j)$.
Starting at $t_{-1}=t$, choose successive $t_j\in[t_{j-1},T)$
with $U(t_j)=L_j$, which exist by continuity and \eqref{nec:ratio}.
A repeated level takes zero time. For each strict passage,
$U(v)\le L_j=z'G(x_j)$ on its whole interval. Thus with $L_{-1}=B$,
\[
 \frac{L_j-L_{j-1}}{x_j^2}\le E'(t_j-t_{j-1}).
\]
For $j\ge1$, monotonicity gives the rectangle estimate
\[
 \frac{a+1}{a^4}\int_{x_{j-1}}^{x_j}\frac{L(v)}{v^3}\,dv
 \le \frac{a+1}{a^4}\frac{(a-1)L_j}{x_{j-1}^2}
 =\frac{L_j}{x_j^2}-\frac{L_j}{x_{j+1}^2}.
\]
Summing both estimates gives
\[
 \frac{a+1}{a^4}\int_{N_0}^{x_m}\frac{L(v)}{v^3}\,dv
 +\frac{L_m}{x_{m+1}^2}
 \le E'(t_m-t)+\frac{B}{N_0^2}.
\]
For $a=2$ the nonnegative integrand is therefore integrable at
infinity. Letting $m\to\infty$ at arbitrary fixed $a$, dropping the
nonnegative last term on the left, and sending $a\downarrow1$
yields
\[
 2\int_{N_0}^\infty\frac{L(v)}{v^3}\,dv
 \le E'h+\frac{B}{N_0^2}.
\]
Subtract $2\int_{N_0}^\infty Bv^{-3}\,dv=B/N_0^2$.
Since $B\ge0$ we have $(z'/z)(zG-B)_+\le(z'G-B)_+$.
Also $B\ge zG(N_0)$ for small $h$, so the integrand of
\eqref{nec:positive} vanishes up to $N_0$. Division by $z'/z$
now gives \eqref{nec:positive}.

If $G\to\infty$, fix one such $h$ and observe that the positive
part equals $zG(v)-I(h)$ throughout a tail. This proves integrability.
For any qualifying $N,h$, restrict \eqref{nec:positive} to
$[N,\infty)$ and integrate the constant term to get
\eqref{nec:full}. Taking $G(v)=v\phi(v)$ gives \eqref{nec:weight}.
\end{proof}

\paragraph{An envelope for arbitrary sampled weights.}
For each $K_0\ge0$ put
\[
 \widetilde\phi(n)=\max\{\phi(n),1+K_0\log n\},\qquad
 G(v)=\inf_{\substack{n\ge1\\n\ge v}} n\widetilde\phi(n).
\]
The extra weight costs only a polynomial moment, so
\eqref{nec:data} holds for $\widetilde\phi$ at the same $r$.
The envelope is nondecreasing, is at least $v$, and satisfies
\eqref{nec:cost} with $\widetilde\phi$ for every $N\ge0$.
Every nondecreasing function lying below the sampled costs is at
most $G$ by taking the infimum over $n\ge v$.
Hence \eqref{nec:positive} holds with $x_0=0$ and
\eqref{nec:full} applies without any interpolation of the data
between frequencies.

\paragraph{A discrete form uniform over the full time interval.}
If $\phi$ is eventually positive and nondecreasing, let $a>1$ and
$x_j=a^jN$. For all sufficiently large $N$ and all $0<h\le T$,
\begin{equation}\label{nec:grid}
 I(h)\le\frac{r}{2a}N\phi(N)
 \quad\Longrightarrow\quad
 h\ge\frac{(1-a^{-1})r}{E+1}
       \sum_{j\ge0}\frac{\phi(x_j)}{x_j}.
\end{equation}
Indeed the coarse exponent in \eqref{nec:mode} and
\eqref{nec:moment} with $d=r$ give
$U'\le(E+1)x^2$ whenever $x$ is large and
$|\beta(0)|+U\le rx\phi(x)$. Enlarge $N$ so that
$|\beta(0)|\le rN\phi(N)/(2a)$. Starting at $T-h$, follow
$|\beta(0)|+U$ up to successive levels $rx_j\phi(x_j)$.
Each passage starts at most at $1/a$ times its target level.
The derivative bound gives \eqref{nec:grid} first for partial
sums, and then for the full series. Taking $h=T$ proves
convergence independently of the observation time.

\subsection{Generalized cutoffs and instantaneous peaks}
\label{asm:section}

Retain the hypotheses of Theorem~\ref{nec:general}, with
$G(x)\to\infty$. For large $x$ define
\[
 J_G(x)=2\int_x^\infty\frac{G(v)}{v^3}\,dv-\frac{G(x)}{x^2}.
\]
For $G(x)=x\phi(x)$ this is $2F_\phi(x)-\phi(x)/x$.
The endpoint correction will allow us to use the same clock for
the accumulated mass and the instantaneous norm.

\begin{theorem}\label{asm:both}
Let $0<z<4r$, and put
$N(h)=\inf\{x\ge x_0:zG(x)\ge I(h)\}$.
Then $N(h)\to\infty$ as $h\downarrow0$. For all sufficiently small
$h>0$, with $N=N(h)$ and some constant $B$ independent of $h$,
\begin{equation}\label{asm:inverse}
 M(T-h)^2\le E N^2+B,\qquad
 2z\int_N^\infty\frac{G(v)}{v^3}\,dv-\frac{I(h)}{N^2}\le Eh.
\end{equation}
If $G$ is continuous on its monotone tail, then $zG(N)=I(h)$
there and the second inequality reads $zJ_G(N)\le Eh$.

For any $A,\eta>0$ satisfying $\eta\max\{E,A^2\}<4r$ and any
$L>0$, there are arbitrarily small $h>0$ for which
\begin{equation}\label{asm:peaks}
 x=\frac{M(T-h)}{A}>L,\qquad 0<\eta J_G(x)<h .
\end{equation}
These conclusions also hold for the envelope of arbitrary sampled
weights defined above, using the same radius.
\end{theorem}

\begin{proof}
For $x_0\le v<N$ one has $zG(v)<I(h)$. For $v>N$ one has
$zG(v)\ge I(h)$ by monotonicity and the infimum property. In
particular $N(h)\to\infty$ by \eqref{nec:ratio}. Letting $v$
decrease to $N$ in \eqref{nec:cut} gives the mass estimate.
In \eqref{nec:positive} the integrand vanishes below $N$ and we
can remove the positive part above $N$. Integrating the constant
term gives exactly the second expression in \eqref{asm:inverse}.
The value of $G$ at a jump does not enter this computation.

For all sufficiently large $x\le y$, comparison with the two
endpoint values on $[x,y]$ gives
\begin{equation}\label{asm:increments}
 \frac{G(y)-G(x)}{y^2}
 \le J_G(x)-J_G(y)\le
 \frac{G(y)-G(x)}{x^2}.
\end{equation}
Indeed $2\int_x^y v^{-3}\,dv=x^{-2}-y^{-2}$. The representation
$J_G(x)=2\int_x^\infty(G(v)-G(x))v^{-3}\,dv$ gives positivity
since $G$ is unbounded. Also $J_G(x)\to0$ by integrability.

Choose $a>1$ and $z<4r$ with $\eta\max\{E,(Aa)^2\}<z$.
For $x_j=a^j$ set $h_j=\eta J_G(x_j)$. For large $j$,
$I(h_j)>zG(x_j)$, since otherwise \eqref{nec:full} would give
$zJ_G(x_j)\le E h_j$. Fix $B_1$ between $\eta(Aa)^2$ and $z$.
Then $I(h_j)-B_1G(x_j)\to\infty$, so this sequence increases
strictly on infinitely many steps. Each such step satisfies
$h_{j+1}<h_j$ even if $G$ has plateaus. By \eqref{asm:increments},
\[
 I(h_{j+1})-I(h_j)> B_1(G(x_{j+1})-G(x_j))
 \ge (A x_{j+1})^2(h_j-h_{j+1}).
\]
The mean value theorem gives some $h\in(h_{j+1},h_j)$ with
$M(T-h)>A x_{j+1}$. Monotonicity of $J_G$ now gives
\eqref{asm:peaks}. Applying the theorem to the weight with the
logarithmic floor gives the envelope assertion.
\end{proof}

\paragraph{Peak windows on a prescribed grid.}
For an eventually positive nondecreasing $\phi$ and fixed $a>1$,
write $x_j=a^j$ and $R_j=\sum_{k\ge j}\phi(x_k)/x_k$.
Let $\kappa,A>0$ satisfy
$\kappa<(1-a^{-1})r/(E+1)$ and
$\kappa A^2<r(a-1)/(2a)$. For infinitely many $j$ there exists
$h$ such that
\begin{equation}\label{asm:grid-peaks}
 \kappa R_{j+1}<h<\kappa R_j,\qquad M(T-h)>A x_j.
\end{equation}
In fact \eqref{nec:grid} implies
$I(\kappa R_j)>r x_j\phi(x_j)/(2a)$ for large $j$.
Choose $\kappa A^2/(a-1)<B_2<r/(2a)$. Apply the increasing-step
argument to $I(\kappa R_j)-B_2x_j\phi(x_j)$, using
\[
 B_2\big(x_{j+1}\phi(x_{j+1})-x_j\phi(x_j)\big)
 \ge B_2(a-1)x_j\phi(x_j)
 > A^2x_j^2\kappa(R_j-R_{j+1}).
\]

\paragraph{Comparison of clocks and an independent radius bound.}
For any $a>1$ and $N>0$ on the positive monotone tail, put
$R(N)=\sum_{k\ge0}\phi(a^kN)/(a^kN)$. Integrating the two
constant bounds on each geometric interval gives
\begin{equation}\label{asm:tail}
 (1-a^{-1})R(N)\le F_\phi(N)\le(a-1)R(aN).
\end{equation}
The comparisons of finite sums prove simultaneous convergence
or divergence. In particular convergence is independent of the
dilation and of the starting point on this tail. The inequality
$\phi(N)/N\le F_\phi(N)$ also gives $\phi(N)/N\to0$ whenever
the tail converges. Thus divergence of the quasianalytic integral
excludes unbounded $M$ under \eqref{nec:data}.

In any construction with $M(t)\asymp a^{i(t)}$, $i(t)\to\infty$,
$T-t\asymp\sum_{j\ge i(t)}w_j$ and $\phi(x)\asymp a^jw_j$
uniformly on each fixed window $V a^j\le x\le U a^j$,
the points $a^kM(t)$ lie in one such window at index $i(t)+k$.
Consequently $R(M(t))\asymp\sum_{j\ge i(t)}w_j$ and
\eqref{asm:tail} gives $T-t\asymp F_\phi(M(t))$.
This argument uses neither an inverse nor any stability of an
inverse under constant factors.

More generally, suppose $h\le C F_\phi(M(T-h))$ eventually for some $C>0$.
Then every admitted radius satisfies
\begin{equation}\label{asm:radius}
 4r\le C\max\{E,\sqrt E\}.
\end{equation}
Indeed $F_\phi(x)\ge\min\{A,1\}F_\phi(Ax)$ for all large $x$
by monotonicity and a change of variables, while
$J_G(x)\ge F_\phi(x)$ for $G(x)=x\phi(x)$.
Take $A=\sqrt E$ in \eqref{asm:peaks} and let $\eta$ increase
to $4r/E$. The resulting upper bound for the initial radius uses
no information on the lower size of any particular Fourier packet.
It applies to each smooth state by propagation of the set of radii.

\paragraph{Weights without monotonicity.}
Suppose the window estimates hold with $a>1$, $w_0=1$,
$w_{j+1}\ge d w_j$ and $ad\ge1$. In this section $\psi$ denotes the lower
envelope. Define
\[
 \psi(x)=\inf_{y\ge x}\phi(y),\qquad x>0.
\]
For any fixed $V>0$, the lower window estimate on
$[Va^j,Va^{j+1}]$ gives $\phi(y)\ge c_V a^j w_j$ there.
Since $a^jw_j$ is nondecreasing, the same lower bound holds for
all $y\ge Va^j$. Taking $V=x$, $j=0$ shows $\psi(x)>0$.
Thus $\psi$ is nondecreasing and satisfies the original window
estimates, the upper one following from $\psi\le\phi$.
Using $V=1$, $U=a$ for both weights gives a single $K>0$ with
$\psi\le\phi\le K\psi$ on $[1,\infty)$.
Every admitted positive radius for $\phi$ is admitted for $\psi$.
Conversely an admitted radius for $\psi$ divided by $K$ works for
$\phi$. Their numerical critical radii need not be identified.

In particular the construction has $T-t\asymp F_\psi(M(t))$.
Any corresponding upper bound $T-t\le C F_\psi(M(t))$
bounds each admitted radius for $\phi$ by \eqref{asm:radius}.
For any solution with unbounded $M$ and positive radius at $\phi$,
\eqref{asm:peaks} applied to $G(x)=x\psi(x)$ and $A=1$
gives arbitrarily large $M(T-h)$ at arbitrarily small $h$ with
$\eta F_\psi(M(T-h))<h$ for $\eta\max\{E,1\}<4r$, $\eta>0$.
The original weight need not be measurable. If it is measurable,
$F_\psi\le F_\phi\le K F_\psi$ on $[1,\infty)$
by comparison of the integrands. The band comparison then holds
with $F_\phi$ itself, and the peak bound holds with
$(\eta/K)F_\phi$.

\paragraph{A bound without a spectral hypothesis.}
Every smooth solution with unbounded $M$ satisfies
\begin{equation}\label{asm:smooth}
 \frac{hI(h)}{\log^2(1/h)}\longrightarrow\infty,\qquad
 \limsup_{h\downarrow0}\frac{hM(T-h)}{\log(1/h)}=\infty .
\end{equation}
Indeed the polynomial moments give \eqref{nec:data} for
$\phi(x)=\log x$ at every $r>0$. Set $\ell=\log(1/h)$ and
$N=\ell/h$. For $r>2(E+1)$ and small $h$, if
$I(h)\le r N\log N/4$, then \eqref{nec:grid} with $a=2$ gives
\[
 h\ge\frac{r}{2(E+1)}\frac{\log N}{N}
   \ge\frac{r}{2(E+1)}h>h.
\]
Thus $hI(h)/\ell^2>r/4$. Sending $r$ to infinity proves the
first assertion. An eventual bound $M(T-h)\le C\ell/h$ would,
upon integration of the square up to a fixed small time remaining,
give $I(h)=O(\ell^2/h)$, a contradiction. The second assertion
only concerns peaks.

\subsection{Power weights with a logarithmic correction}

\begin{theorem}\label{nec:rates}
Suppose \eqref{nec:data} holds for
$\phi(x)=x^\gamma(\log(e+x))^b$, with $0<\gamma<1$ and
$b\in\mathbb R$. Put
\[
 P=\frac1{1-\gamma},\qquad k=2P-1,\qquad
 B_E(r)=\left(\frac{k}{E}\right)^k(4rP^b)^{k+1}.
\]
For $0<h<1$ let $\ell(h)=\log(1/h)$,
$R(h)=h^{-P}\ell(h)^{bP}$ and $J(h)=h R(h)^2$.
Then
\begin{equation}\label{nec:bounds}
 \liminf_{h\downarrow0}\frac{I(h)}{J(h)}\ge B_E(r),\qquad
 \limsup_{h\downarrow0}\frac{M(T-h)}{R(h)}
       \ge\sqrt{kB_E(r)} .
\end{equation}
\end{theorem}

\begin{proof}
The weight is eventually increasing since its logarithmic
derivative multiplied by $x$ tends to $\gamma>0$.
Thus $G(x)=x\phi(x)$ satisfies \eqref{nec:cost}. For every $A>0$,
$R(h)\to\infty$ and $\log(e+AR(h))/\ell(h)\to P$.
It follows, for either sign of $b$, that
\begin{equation}\label{nec:profile}
 \frac{G(AR(h))}{J(h)}\longrightarrow A^{1+\gamma}P^b,\qquad
 -J'(h)=R(h)^2\left(k+\frac{2bP}{\ell(h)}\right).
\end{equation}
Indeed $P(1+\gamma)=k$ and $bP(1+\gamma)+b=2bP$.

Fix $c_0<B_E(r)$. We can choose $A>0$, $0<z<4r$ and $B>0$ with
\begin{equation}\label{nec:choose}
 c_0< B,\qquad \frac{E}{k}A^2<B<z A^{1+\gamma}P^b .
\end{equation}
To see this, put $A_*=(4rkP^b/E)^P$. Then
$E A_*^2/k=B_E(r)=4r A_*^{1+\gamma}P^b$.
Choose $A<A_*$ sufficiently close to $A_*$ that $EA^2/k>c_0$,
then take $z$ close enough to $4r$ and $B$ between the two bounds.

Set $H=BJ$. By \eqref{nec:profile} and \eqref{nec:choose},
for every sufficiently small $d>0$,
\[
 H(d)\le z G(AR(d)),\qquad E A^2 R(d)^2+C_{\mathrm{rem}}\le -H'(d),
\]
where $C_{\mathrm{rem}}$ here denotes the fixed remainder in \eqref{nec:cut}
for the chosen $z$. Thus for all sufficiently small $y,d>0$,
\begin{equation}\label{nec:comparison}
 I(y)\le H(d)\quad\Longrightarrow\quad M(T-y)^2\le -H'(d).
\end{equation}

The independence of the two time variables is important. Given
small $h>0$ choose $\delta>0$ with $h+\delta$ in the range of
\eqref{nec:comparison}. The function
$f(y)=H(y+\delta)-I(y)$ tends to $-\infty$ as $y\downarrow0$.
Where $f>0$, \eqref{nec:comparison} gives
$f'=H'(y+\delta)+M(T-y)^2\le0$. If $f(h)>0$, the mean value
theorem between the last zero and $h$ gives a contradiction.
Consequently $H(h+\delta)\le I(h)$. Letting $\delta\downarrow0$
gives $I(h)\ge B J(h)>c_0 J(h)$ for every sufficiently small $h$.
This proves the first assertion of \eqref{nec:bounds}.

If $M(T-h)\le c_1 R(h)$ eventually for some
$0\le c_1<\sqrt{kB_E(r)}$, choose $c_1^2/k<c_2<B_E(r)$.
Then $M(T-h)^2\le -c_2J'(h)$ for all small $h$ by
\eqref{nec:profile}. Integrating from $h$ to a fixed small time
remaining gives $I(h)\le c_2J(h)+O(1)$, contradicting the first
assertion since $J(h)\to\infty$.
\end{proof}

\paragraph{Optimal orders and the radius test.}
The integral estimate holds eventually with every smaller constant.
The bound for $M$ holds along arbitrarily late times with every
smaller constant. This distinction allows oscillation between peaks.
In particular $M(T-h)=o(R(h))$ and $I(h)=o(J(h))$ are both
impossible, excluding any smaller power or, at the same power, any
smaller logarithmic exponent. Two-sided examples at these orders
therefore establish optimality of the exponents. This argument does
not establish attainment of the numerical constants.
When $b=0$, setting $\gamma=1/s$ recovers the constants of
\cite[Theorem~9]{XuG}.

An eventual bound $M(T-h)\le C R(h)$ forces
$\sqrt{kB_E(r)}\le C$ at every admitted radius. Likewise
$I(h)\le C J(h)$ forces $B_E(r)\le C$. These inequalities pass
to a finite positive supremum of the admitted radii by continuity,
including when the series diverges at that supremum. If every positive
radius is admitted, then $I(h)/J(h)\to\infty$ and
$\limsup_{h\downarrow0} M(T-h)/R(h)=\infty$.
Thus a matching upper bound combined with one admitted positive radius
proves that the initial spectral radius is strictly positive and finite.

\subsection{How much energy must escape?}
\label{nec:defect-section}

The necessary constants improve when we charge only the energy
that is missing at the terminal state. Let $P_n^*=\lim_{t\uparrow T}nq_n(t)$
and $Q_n^*=\lim_{t\uparrow T}p_n(t)$. Both limits exist because the
energy and the modal equations bound each fixed coordinate and its
derivative. Define
\begin{equation}\label{nec:defect}
 S_*=\sum_n(P_n^*)^2,\qquad
 E_*=\sum_n(Q_n^*)^2+S_*+\tfrac12 S_*^2,\qquad
 \Delta=E-E_*.
\end{equation}
Taking limits first on finite sets and then over the spectrum proves
$E_*\le E$. If $E>0$, some initial mode is nonzero and
$|\mathcal E_n'|\le(C_*-1)n\mathcal E_n$ prevents this mode
from vanishing at finite time. In that case $E_*>0$ and
$0\le\Delta<E$. If $E=0$, then $E_*=\Delta=0$.
Coordinate convergence and boundedness give weak convergence in the
energy space.

\begin{theorem}\label{nec:defect-clock}
Retain the hypotheses of Theorem~\ref{nec:general}, together with
the additional assumptions on the weight or the cost in each
of the conclusions cited below.
For any $D>\Delta$, the estimates \eqref{nec:positive},
\eqref{nec:full}, \eqref{nec:weight} and \eqref{asm:inverse} hold
with $D$ in place of $E$. The cutoff estimate in \eqref{asm:inverse}
can then be taken with additive constant zero. The peak conclusion
\eqref{asm:peaks} holds whenever $\eta\max\{\Delta,A^2\}<4r$.
\end{theorem}

\begin{proof}
Choose $\Delta<D_0<D$. For a finite set $F$ write
$S_F(t)=\sum_{n\in F} n^2q_n(t)^2$ and
$E_F(t)=\sum_{n\in F}\mathcal E_n(t)+S_F(t)^2/2$.
Choose $F$ so that the terminal value of $E_F$ exceeds $E-D_0$.
For all late times that strict inequality persists, so
\[
 \sum_{n\notin F}\mathcal E_n(t)
 =E-E_F(t)-\tfrac12\big(S(t)^2-S_F(t)^2\big)\le D_0.
\]
This keeps the nonnegative cross term between the two parts of the
strain. No convergence of the full strain at $T$ is used.

In the proof of \eqref{nec:cut}, the modes in $F$ contribute at
most $E\max_{n\in F}n^2$ to $M^2$. Those below $N$ outside $F$
contribute at most $D_0 N^2$, and the upper tail is still bounded
by \eqref{nec:moment}. After increasing the minimum cutoff we get
\begin{equation}\label{nec:defect-cut}
 U(t)\le zG(N)\quad\Longrightarrow\quad M(t)^2\le D N^2.
\end{equation}
The cutoffs and time bounds are uniform for fixed $z<4r$ and
$D>\Delta$. The proof of Theorem~\ref{nec:general} now uses
$z'=z$ and $E'=D$ directly, with no need to absorb an additive
error. The proof of Theorem~\ref{asm:both} gives the inverse estimate
with zero remainder. For the peak assertion choose $D>\Delta$
sufficiently close to $\Delta$ that $\eta\max\{D,A^2\}<4r$ and
apply the same argument.
\end{proof}

\begin{theorem}\label{nec:defect-rates}
Assume the hypotheses of Theorem~\ref{nec:rates}, in particular
\eqref{nec:data} with $r>0$, and retain its notation. If $\Delta>0$, then \eqref{nec:bounds}
holds with $B_\Delta(r)$ in place of $B_E(r)$, where
\[
 B_\Delta(r)=\left(\frac{k}{\Delta}\right)^k(4rP^b)^{k+1}.
\]
If $\Delta=0$, then $I(h)/J(h)\to\infty$ and
$\limsup_{h\downarrow0} M(T-h)/R(h)=\infty$.
In particular assume either $I(h)\le C J(h)$ along some sequence
$h\downarrow0$, or $M(T-h)\le C R(h)$ for every sufficiently small
$h>0$. Then the spectral radius $r_*$ is finite and positive,
$0<\Delta<E$, and in the respective cases
\begin{equation}\label{nec:defect-test}
 B_\Delta(r_*)\le C
 \qquad\text{or}\qquad
 \sqrt{kB_\Delta(r_*)}\le C .
\end{equation}
The solution has no strong energy trace. Moreover for every
$\sigma>0$,
\[
 \lim_{t\uparrow T}\left(\|A^{1/2+\sigma}u(t)\|_2^2
                 +\|A^\sigma u_t(t)\|_2^2\right)=\infty .
\]
\end{theorem}

\begin{proof}
The comparison in Theorem~\ref{nec:rates} requires only the
uniform implication \eqref{nec:cut}. Use \eqref{nec:defect-cut}
instead to obtain the two bounds with $B_D(r)$ for every
$D>\Delta$. As $D\downarrow\Delta$ the constants tend to
$B_\Delta(r)$ if $\Delta>0$ and to infinity if $\Delta=0$.
Thus either upper estimate forces $\Delta>0$. The same two bounds
also grow without limit as $r\to\infty$, so $r_*$ is finite.
Taking admitted radii increasing to $r_*$ gives \eqref{nec:defect-test}
regardless of convergence of the series at $r_*$.

For completeness fix any frequency cutoff $N$ and take
$F=\{n\le N\}$. Since $E_F(T)\le E_*$, we have
$E-E_F(t)\ge\Delta/2$ eventually. On the other hand
\[
 E-E_F(t)=\sum_{n>N}\mathcal E_n(t)
         +\tfrac12 (S(t)+S_F(t))(S(t)-S_F(t))
 \le C_*\sum_{n>N}\mathcal E_n(t).
\]
The resulting lower bound $\Delta/(2C_*)$ on the tail rules out
strong convergence even along subsequences. Multiplying it by
$N^{4\sigma}$ bounds the displayed higher-order quantity from
below at every sufficiently late time. Taking $N$ arbitrarily large
proves the full limit.
\end{proof}

\begin{corollary}\label{asm:defect}
Suppose that $\phi$ is eventually positive and nondecreasing
and that \eqref{nec:data} holds for some $r>0$. If $M$ is
unbounded and for some $C>0$ one has $h\le C F_\phi(M(T-h))$ for all sufficiently small
$h>0$, then the supremum $r_*$ of the admitted radii is finite,
the terminal defect is positive and
\[
 4r_*\le C\max\{\Delta,\sqrt{\Delta}\},\qquad
 \Delta\ge \min\{4r_*/C,(4r_*/C)^2\}.
\]
In particular the matching of the two clocks already excludes
strong energy convergence along any sequence approaching $T$.
\end{corollary}

\begin{proof}
Use $A=\sqrt D$ in the argument for \eqref{asm:radius}, now
applying Theorem~\ref{nec:defect-clock} for any $D>\Delta$.
This gives $4r\le C\max\{D,\sqrt D\}$ for every admitted radius.
Take the supremum over such radii and then decrease $D$ to
$\Delta$. The stated lower bound follows by considering which
entry realizes the maximum. The proof of
Theorem~\ref{nec:defect-rates} excludes strong convergence
whenever the defect is positive.
\end{proof}

\subsection{Mean oscillation forced by the initial radius}
\label{nec:osc-section}

An upper estimate on the accumulated mass at a single late time
has consequences throughout the ensuing time interval.
For $L\ge1$ and $t\le s<T$ put
\[
 \mathcal V_L(t,s)=\int_t^s\frac{|c(v)-L|}{\sqrt L}\,dv .
\]
The next lemma holds for an arbitrary weight, using only its values
on the spectrum.

\begin{lemma}\label{nec:osc-mode}
Suppose \eqref{nec:data} holds, $0<z<4r$ and $D>\Delta$.
For all sufficiently late $t$ and all sufficiently large $N$ there
are $s\in(t,T)$ and an integer $n\ge N$ with $\mathcal E_n(0)>0$
such that
\begin{align}
 M(s)^2 &> DN^2,\qquad U(s)\le U(t)+DN^2(T-t),\label{nec:osc-first}\\
 zn\phi(n)&<U(t)+\min\{DN^2(T-t),2n^2\mathcal V_L(t,s)\}
 \qquad(1\le L\le C_*).\label{nec:osc-split}
\end{align}
The time and frequency are common to all reference stiffnesses.
\end{lemma}

\begin{proof}
Let $v$ be a time in $(t,T)$ with $U(v)=U(t)+DN^2(T-t)$,
which exists by \eqref{nec:ratio}. The mean value theorem gives
$s\in(t,v)$ with $M(s)^2=DN^2(T-t)/(v-t)>DN^2$.
Monotonicity gives the second inequality in \eqref{nec:osc-first}.

Choose $z/2<d<2r$ and $\Delta<D_0<D$.
As in Theorem~\ref{nec:defect-clock}, a fixed finite set of
modes leaves at most $D_0$ in the tail for all late times.
If every $n\ge N$ satisfied
$\mathcal E_n(s)\le C_*^2\mathcal E_n(0)e^{d\phi(n)}$, then
\eqref{nec:moment} would give $M(s)^2\le D_0N^2+O(1)$, uniformly
in $s$ and $N$. Thus a mode violating this bound exists at the
chosen $s$. It must have positive initial energy by \eqref{nec:mode}.

At a reference stiffness $L$ the corresponding energy
$Y=p_n^2+Ln^2q_n^2$ satisfies
$|Y'|=|2(L-c)n^2q_np_n|\le n|c-L|Y/\sqrt L$.
Consequently
\[
 \mathcal E_n(s)\le L \mathcal E_n(t)e^{n\mathcal V_L(t,s)}
 \le C_*^2\mathcal E_n(0)
       \exp\big(Q(t)/n+n\mathcal V_L(t,s)\big)
 \qquad(1\le L\le C_*).
\]
The strict violation gives
$d n\phi(n)<Q(t)+n^2\mathcal V_L(t,s)$.
For all late times $Q\le(d/z)U$ by \eqref{nec:ratio}, and $z/d<2$.
This proves the second bound inside the minimum.
Taking the starting time in this comparison to be $s$ gives
$zn\phi(n)<U(s)$, proving the first one.
\end{proof}

\begin{theorem}\label{nec:osc}
In the setting of Theorem~\ref{nec:rates}, assume
$I(h)\le C J(h)$ along some sequence $h\downarrow0$.
Write $r_*$ for the initial radius, and put $m=4r_*P^b$, $\alpha=1+\gamma$.
For any $0<A<B$ satisfying
\[
 C<m A^\alpha,\qquad C+\Delta A^2<m B^\alpha ,
\]
set
\begin{equation}\label{nec:osc-K}
 K=\min\left\{\frac{m A^\alpha-C}{2A^2},
                  \frac{m B^\alpha-C}{2B^2}\right\}>0 .
\end{equation}
For every $w<K$ and all sufficiently small $h>0$ with
$I(h)\le C J(h)$, there exists $s\in(T-h,T)$ such that
\begin{equation}\label{nec:osc-mean}
 \mathcal V_L(T-h,s)>wh\qquad (1\le L\le C_*).
\end{equation}
In particular,
\begin{equation}\label{nec:osc-limit}
 \limsup_{t\uparrow T}\frac{|c(t)-L|}{\sqrt L}\ge K
 \qquad(L\ge1).
\end{equation}
Thus the stiffness has no limit at $T$. If instead the stiffness
does have a limit and there is a positive initial radius, then
$I(h)/J(h)\to\infty$ and $\limsup M(T-h)/R(h)=\infty$.
\end{theorem}

\begin{proof}
Theorem~\ref{nec:defect-rates} gives a finite positive $r_*$,
so the conditions can always be met by choosing $A$ first
and then $B$. By strictness, choose $D>\Delta$, an admitted
$r<r_*$ and $0<z<4r$ such that
\[
 C+D A^2<zP^bB^\alpha,\qquad
 C+2w x^2<zP^b x^\alpha\quad(x=A,B).
\]
Apply Lemma~\ref{nec:osc-mode} at $t=T-h$ and $N=A R(h)$.
It gives $zn\phi(n)<(C+D A^2)J(h)$, so by \eqref{nec:profile}
and eventual monotonicity, $n<B R(h)$.
For $A\le x\le B$,
\[
 \frac{z xR(h)\phi(xR(h))}{J(h)}
 =z x^\alpha
   \left(\frac{\log(e+xR(h))}{\ell(h)}\right)^b .
\]
The logarithmic factor converges uniformly to $P^b$ by comparison
with its endpoint values. With $zP^b$ decreased slightly to a
positive constant $k_0$, the endpoint inequalities still hold.
Concavity of $u\mapsto k_0u^{\alpha/2}$ on $[A^2,B^2]$ gives
$C+2wx^2\le k_0 x^\alpha$ on the whole interval.
At $x=n/R(h)$ this yields
\[
 I(h)+2wn^2h\le zn\phi(n).
\]
Equation \eqref{nec:osc-split} now proves \eqref{nec:osc-mean}.

For $L\in[1,C_*]$, any eventual bound
$|c-L|\le w\sqrt L$ with $0<w<K$ contradicts \eqref{nec:osc-mean}
along the given sequence. For $L>C_*$, the function
$\sqrt L-c/\sqrt L$ increases with $L$ and the same conclusion
follows at $C_*$. This proves \eqref{nec:osc-limit}. Any eventual
interval $[a,b']$ with $a\ge1$ containing $c$ therefore satisfies
$b'-a\ge2K\sqrt{(a+b')/2}$. In particular, convergence of $c$
precludes every bounded subsequence of $I/J$. An eventual upper
bound for $M/R$ would give an eventual bound for $I/J$ by
integration, proving the last assertion.
\end{proof}

\subsection{Recovering the initial spectrum from an upper growth bound}
\label{nec:spectrum}

The growth restriction also acts on individual initial Fourier modes.
Write $a_n=\mathcal E_n(0)$. Define a cost using only modes present
in the initial data,
\[
 \mathcal G(x)=\inf_{\substack{n\ge x\\ a_n>0}}
                   n\max\{1,-\log a_n\}.
\]
Every such tail is nonempty. Otherwise all sufficiently high modes
would vanish identically by \eqref{nec:mode}, and the energy bound
would keep $M$ bounded. The function $\mathcal G$ is nondecreasing
and $\mathcal G(x)\ge x$.

\begin{theorem}\label{nec:recover}
For every $D>\Delta$ and $0<z<2$, all sufficiently small
$h>0$ have the following property. For every $N>0$ there exists
an integer $n\ge N$ with $a_n>0$ and
\begin{equation}\label{nec:recover-mode}
 z n\max\{1,-\log a_n\}<I(h)+D h N^2 .
\end{equation}
No assumption on the initial spectral radius is needed.
\end{theorem}

\begin{proof}
Use the weight $\psi(x)=\mathcal G(x)/x$ for $x>0$.
At every $n$ with $a_n>0$, $\psi(n)\le\max\{1,-\log a_n\}$.
Fix $0<d<1$. If $\psi(n)\le1+2\log n/(1-d)$, then
$e^{d\psi(n)}a_n\le e^d n^{2d/(1-d)}a_n$.
In the opposite case $e^{d\psi(n)}a_n\le n^{-2}$.
Thus $\psi$ admits every radius below $1/2$ by the polynomial
moments. Monotonicity gives \eqref{nec:cost} for
$G=\mathcal G$ and $\phi=\psi$.

Choose $z<w<2$ and an admitted radius $r>w/4$. If
$I(h)\le w\mathcal G(N)$, the defect version of \eqref{nec:full}
and the lower bound
$2\int_N^\infty\mathcal G(v)v^{-3}\,dv\ge\mathcal G(N)/N^2$
give
\[
 w\mathcal G(N)\le I(h)+DhN^2 .
\]
This is automatic for $I(h)>w\mathcal G(N)$. Initially this argument
holds uniformly for $N\ge N_0$ and small $h$. By \eqref{nec:ratio},
$I(h)>w\mathcal G(N_0)$ eventually, covering all smaller cutoffs too.
Since $z<w$ and $\mathcal G(N)>0$, the infimum property gives
\eqref{nec:recover-mode}.
\end{proof}

\paragraph{Why this is the maximal normalisation.}
The weight $\psi$ has spectral radius exactly $1/2$ and its endpoint
series diverges. For every $N$ choose a positive mode $n\ge N$ with
\[
 n\max\{1,-\log a_n\}<\mathcal G(N)+1\le\mathcal G(n)+1 .
\]
Then $e^{\psi(n)}a_n>e^{-1/n}\ge e^{-1}$, so the endpoint terms
fail to tend to zero.

Conversely, if any weight $\phi$ admits $r>0$ and $G$ satisfies
\eqref{nec:cost}, then
\[
 2rG(x)\le\mathcal G(x)\qquad\text{for all sufficiently large }x.
\]
Indeed, at each sufficiently large active mode
$2r\phi(n)\le-\log a_n$ by \eqref{nec:data}. Take the infimum over
$n\ge x$. In the other direction, the displayed inequality alone
ensures that the weight $G(x)/x$ admits each $0<s<r$, by comparison
with $\psi$ at the radius $s/(2r)<1/2$. This also explains the
coefficient two in the limiting choice of $z$ in
\eqref{nec:recover-mode}.

\begin{corollary}\label{nec:density}
Assume \eqref{nec:data} for the power-logarithmic weight of
Theorem~\ref{nec:rates} and $I(h)\le C J(h)$ eventually. Fix any
$A>0$ and any $K>0$ satisfying
\begin{equation}\label{nec:density-cost}
 C+\Delta A^2<2K A^{1+\gamma}P^b .
\end{equation}
For every sufficiently large real $x$ some integer $n$ satisfies
\begin{equation}\label{nec:band}
 x\le n<\frac{K}{2r}x,\qquad
 e^{-K\phi(x)}<a_n\le e^{-2r\phi(n)} .
\end{equation}
In particular this conclusion holds for some fixed $K>2r$ whenever
$M(T-h)=O(R(h))$.
\end{corollary}

\begin{proof}
Choose $D>\Delta$ sufficiently close to $\Delta$ and $z<2$
sufficiently close to $2$ so that
$C+DA^2<z K A^{1+\gamma} P^b$.
At $x=AR(h)$, the right side of \eqref{nec:recover-mode} with
$N=x$ is at most $(C+DA^2)J(h)$, which is strictly smaller than
$zKx\phi(x)$ by \eqref{nec:profile} for all sufficiently small $h$.
The continuous function $h\mapsto AR(h)$ tends to infinity at zero,
so these values include every sufficiently large $x$. Hence for
each such $x$ a positive mode with $n\ge x$ satisfies
\[
 n(-\log a_n)<Kx\phi(x).
\]
For large $n$, summability in \eqref{nec:data} gives
$2r\phi(n)\le-\log a_n$. Since $\phi(n)\ge\phi(x)>0$,
the last two inequalities give \eqref{nec:band}. Finally the assumed
mass upper bound implies $I(h)=O(J(h))$ by integration as in the
proof of Theorem~\ref{nec:rates}.
\end{proof}

In particular an initial spectrum with arbitrarily large multiplicative
gaps cannot realise the matching upper growth bounds. Even nonzero modes
inside those gaps do not help if they all lie below the exponential
threshold in \eqref{nec:band} for every fixed choice of $K$ along
arbitrarily large starting frequencies.

\subsection{Loss of radius between the initial and terminal data}
\label{nec:transfer-section}

Write $a_n=\mathcal E_n(0)$ and
$a_n^*=(P_n^*)^2+(Q_n^*)^2$ using the coordinates of
\eqref{nec:defect}. The terminal radius is defined by the same
weighted sum as in \eqref{nec:data}, with $a_n^*$ replacing $a_n$.
For the power-logarithmic weight let
\[
 \Lambda_A(C)=\frac{C/2+(C_*-1)A^2}{2 A^{1+\gamma}P^b}
 \qquad(A>0).
\]

\begin{theorem}\label{nec:transfer}
Let $M$ be unbounded on the finite interval $[0,T)$ and take
$r,s\ge0$. Suppose $I(h)\le C J(h)$ eventually, with $C>0$.
For every $A>0$ and $r-s>\Lambda_A(C)$, summability at
radius $r$ at either endpoint implies summability at radius $s$
at the other. In particular, both radii are finite and
\[
 |r_{\rm in}-r_{\rm end}|\le\Lambda_A(C).
\]
If $M(T-h)\le B R(h)$ eventually, both conclusions hold with
$C=B^2/k$.
\end{theorem}

\begin{proof}
Taking the lower differential bound for the same corrected
logarithm used in \eqref{nec:mode} gives
\[
 \mathcal E_n(0)\le C_* \mathcal E_n(t)e^{Q(t)/n}.
\]
Indeed the absolute value of the derivative of $L+\beta x$
is bounded by $M^2/(2n)$, and the two endpoint terms have the
same bounds for either sign. A mode with initial energy zero is
identically zero. For the remaining interval, use
$|\mathcal E_n'|\le(C_*-1)n\mathcal E_n$ in both directions.
Thus each of $a_n,a_n^*$ is at most the other multiplied by
\[
 C_*\exp\!\left(\frac{Q(T-h)}{n}+(C_*-1)nh\right).
\]
For any $d>1/2$, equation \eqref{nec:ratio} gives
$Q(T-h)\le d C J(h)$ eventually. Choose $d$ sufficiently close
to $1/2$ that $dC+(C_*-1)A^2<2(r-s)A^{1+\gamma}P^b$.
As in the proof of \eqref{nec:band}, each sufficiently large $n$
can be written $n=A R(h)$ with $h$ small. For this choice,
\[
 Q(T-h)+(C_*-1)n^2h
 \le [dC+(C_*-1)A^2]J(h)<2(r-s)n\phi(n)
\]
by \eqref{nec:profile}. Multiplying the comparison in either
direction by $e^{2s\phi(n)}$ proves the summability assertions.

An infinite initial radius would contradict the integral upper
bound by Theorem~\ref{nec:rates}. An infinite terminal radius would
force an infinite initial radius by the transfer just proved.
Taking suprema gives the claimed difference bound, also when one
radius is zero. Finally a mass upper bound gives the integral
estimate for each $C>B^2/k$. Let $C$ decrease to this endpoint,
retaining the strict inequality when transferring individual series.
\end{proof}

\subsection{Transfer with a moving reference stiffness}
\label{nec:mean-section}

Say that $\omega\ge0$ bounds the mean distortion if, for every
$\nu>\omega$ and every sufficiently small $h>0$, there exists
$L_h\in[1,C_*]$ such that
\begin{equation}\label{nec:distortion}
 \mathcal V_{L_h}(T-h,s)\le\nu h\qquad (T-h<s<T).
\end{equation}
In particular the reference stiffness may depend on $h$.

\begin{theorem}\label{nec:mean-transfer}
All conclusions of Theorem~\ref{nec:transfer} hold with
\[
 \Lambda_{A,\omega}(C)=
   \frac{C/2+\omega A^2}{2A^{1+\gamma}P^b}
\]
in place of $\Lambda_A(C)$ for any such $\omega$.
In the setting of Theorem~\ref{nec:osc}, every such $\omega$
satisfies $K\le\omega$ for every pair of scales in
\eqref{nec:osc-K}.
\end{theorem}

\begin{proof}
The reference energy in the proof of Lemma~\ref{nec:osc-mode}
obeys the same estimate in reverse since the bound on its
derivative holds in absolute value. Apply it at $L_h$ and let
$s\uparrow T$. By \eqref{nec:distortion}, each of
$\mathcal E_n(T-h)$ and $a_n^*$ is bounded by the other
multiplied by $C_*e^{\nu n h}$. The comparison on the earlier
interval is unchanged. Thus the factor in the transfer proof
becomes
\[
 C_*^2\exp\!\left(\frac{Q(T-h)}n+\nu n h\right).
\]
Given $r-s>\Lambda_{A,\omega}(C)$ choose $\nu>\omega$ close
enough that $r-s>\Lambda_{A,\nu}(C)$. The argument of
Theorem~\ref{nec:transfer} applies verbatim with this new factor.
For the last assertion suppose $\omega<w<K$. Equation
\eqref{nec:distortion} with $\nu=w$ contradicts \eqref{nec:osc-mean}
at arbitrarily small times in the given sequence.
\end{proof}

To obtain an explicit coefficient, put
\[
 a=1+S_*,\qquad d=\sqrt{a^2+2\Delta}-a,\qquad L_*=a+d/2.
\]
Taking finite projections of the displacement and velocity separately
shows that $a-o(1)\le c(t)\le a+d+o(1)$ as $t\uparrow T$.
Indeed the lower bound follows from the terminal strain, and
$c^2=1+2(E-\sum_n p_n^2)$ gives the upper one from the terminal
kinetic energy. The whole interval $[a,a+d]$ lies in $[1,C_*]$.
Thus \eqref{nec:distortion} holds with $L_h=L_*$ and
\begin{equation}\label{nec:mean-center}
 \omega=\frac{d}{2\sqrt{L_*}}=\frac{\Delta}{2 L_*\sqrt{L_*}},
 \qquad 2K L_*\sqrt{L_*}\le\Delta
\end{equation}
where the inequality applies under the hypotheses of
Theorem~\ref{nec:osc}.

\subsection{A terminal virial identity}
\label{nec:virial-section}

The energy defect fixes a quadratic average of the stiffness.
This holds for every smooth solution with its weak terminal
coordinates, independently of spectral weights and growth estimates.
Write
\[
 a=1+S_*,\qquad G_a(x)=2a(x-a)+\tfrac32(x-a)^2 .
\]

\begin{theorem}\label{nec:virial}
For $0<h<T$ one has
\begin{align}
 \sup_{T-h\le s\le T}
 \left|\int_{T-h}^{s} \big(\Delta-G_a(c(v))\big)\,dv\right|&=o(h),
   \label{nec:virial-uniform}\\
 \lim_{h\downarrow0}\frac1h\int_{T-h}^T G_a(c(v))\,dv&=\Delta .
   \label{nec:virial-average}
\end{align}
The polynomial equation $G_a(L)=\Delta$ has a unique solution
$L\in[a,C_*]$.
\end{theorem}

\begin{proof}
Fix $H>0$ and keep the cutoff $H/h$ constant over the interval.
Write $S_{\rm lo}(v)$ and $V_{\rm lo}(v)$ for the sums of
$n^2q_n(v)^2$ and $p_n(v)^2$, respectively, over $n\le H/h$.
Then uniformly for $T-h\le v<T$,
\begin{equation}\label{nec:virial-low}
 S_{\rm lo}(v)\longrightarrow S_*,
 \qquad V_{\rm lo}(v)\longrightarrow \sum_n(Q_n^*)^2.
\end{equation}
Indeed, at these frequencies the unit-stiffness energy comparison
between $v$ and the endpoint gives
$\mathcal E_n(v)\le e^{(C_*-1)H}a_n^*$.
For fixed $H$ this is summable in $n$, and each fixed coordinate
converges. Splitting off an arbitrarily small tail proves the
claimed uniformity.

For the remaining modes use the virial
\[
 Y(v)=\sum_{n>H/h}q_n(v)p_n(v),
 \qquad |Y(v)|\le\frac{hE}{2H}.
\]
Here $2n|q_np_n|\le\mathcal E_n$. Differentiating on compact
subintervals of $(0,T)$ gives
\begin{align*}
 Y' &= \sum_{n>H/h}(p_n^2-cn^2q_n^2)\\
    &= E-S-\tfrac12S^2 -V_{\rm lo}-c(S-S_{\rm lo})\\
    &= \Delta-G_a(c)+\sum_n(Q_n^*)^2-V_{\rm lo}
           +c(S_{\rm lo}-S_*).
\end{align*}
On any compact subinterval \eqref{nec:mode} bounds the absolute
values of the differentiated summands by a fixed multiple of
$\mathcal E_n(0)$, justifying termwise differentiation.
The last two differences tend to zero uniformly by
\eqref{nec:virial-low}. Integration gives
\[
 \left|\int_{T-h}^{s}\big(\Delta-G_a(c(v))\big)\,dv\right|
 \le h E/H +o_H(h)
 \qquad (T-h\le s<T).
\]
As the integrand is bounded, this extends to $s=T$ even without
a limit for $c$. First let $h\downarrow0$ and then $H\to\infty$.
This proves \eqref{nec:virial-uniform} and hence
\eqref{nec:virial-average}.
Finally $a^2+2\Delta\le C_*^2$, so
$G_a(a)=0\le\Delta\le G_a(C_*)$. The function $G_a$ is
strictly increasing on $[a,C_*]$, proving the root assertion.
\end{proof}

\begin{theorem}\label{nec:virial-excursions}
Let $L$ be this root. Under the hypotheses of Theorem~\ref{nec:osc},
choose $K$ as in \eqref{nec:osc-K}. For any
\[
 0<\delta<\frac{K\sqrt L}{3C_*}
\]
and every sufficiently small $h>0$ satisfying $I(h)\le C J(h)$,
the stiffness takes values both below $L-\delta$ and above
$L+\delta$ on $[T-h,T)$.
\end{theorem}

\begin{proof}
Take $3C_*\delta/\sqrt L<w<K$.
For $1\le c\le C_*$ we have
\[
 R_c:=\Delta-G_a(c)=\left(\tfrac32(c+L)-a\right)(L-c).
\]
The factor in parentheses lies between $2$ and $3C_*$.
Hence $2|c-L|\le |R_c|$. If $c\le L+\delta$ then
$|R_c|\le6 C_*\delta+R_c$. If $c\ge L-\delta$ then
$|R_c|\le6 C_*\delta-R_c$. Either restriction throughout
$[T-h,T)$ would imply, at the time $s$ in \eqref{nec:osc-mean},
\[
 2w\sqrt L\, h
 <2\int_{T-h}^s |c(v)-L|\,dv
 \le 6C_*\delta h+o(h)
\]
by \eqref{nec:virial-uniform}. This contradicts the choice of $w$.
\end{proof}

\subsection{A strong left derivative at the weak terminal trace}

\begin{theorem}\label{nec:terminal-derivative}
For every smooth solution on $[0,T)$, let $(u_*,v_*)$ be its weak
terminal state, with sine coefficients $P_n^*/n$ and $Q_n^*$ as in
\eqref{nec:defect}. Extend the displacement by $u(T)=u_*$.
Then $u$ has strong left derivative $v_*$ in $L^2$ at $T$,
\[
 \lim_{h\downarrow0}
 \left\|\frac{u_*-u(T-h)}{h}-v_*\right\|_{L^2}=0 .
\]
This conclusion allows a positive energy defect.
\end{theorem}

\begin{proof}
Write $a_n^*=(P_n^*)^2+(Q_n^*)^2$ and
\[
 d_n(h)=\frac{P_n^*/n-q_n(T-h)}h-Q_n^* .
\]
Since $q_n'=p_n$ and $p_n(t)\to Q_n^*$, each fixed $d_n(h)$ tends
to zero. For any $K>0$ we claim that
\begin{align}
 d_n(h)^2 &\le B_K a_n^*+\frac{3}{K^2}\mathcal E_n(T-h),
       \label{nec:quotient-maj}\\
 B_K &=2\big(e^{(C_*-1)K}+1\big)+\frac{3}{K^2}+3 .\notag
\end{align}
For $nh\le K$, the inequality
$|\mathcal E_n'|\le (C_*-1)n\mathcal E_n$ gives
$\mathcal E_n(s)\le e^{(C_*-1)K}a_n^*$ on $[T-h,T)$.
The mean value theorem now bounds $d_n(h)^2$ by
$2(e^{(C_*-1)K}+1)a_n^*$. For $nh>K$, expand the three terms
in $d_n(h)$ and use the sum of three squares to obtain
\[
 d_n(h)^2\le
 \frac{3}{K^2}\big((P_n^*)^2+n^2q_n(T-h)^2\big)+3(Q_n^*)^2 .
\]
This proves \eqref{nec:quotient-maj}.

The series of $\min\{d_n(h)^2,B_Ka_n^*\}$ tends to zero by dominated
convergence for each fixed $K$. By \eqref{nec:quotient-maj} and
the energy bound, the sum of the discarded terms is at most
$3E/K^2$. Letting $K\to\infty$ gives $\sum_n d_n(h)^2\to0$.
Parseval's identity proves the assertion.
\end{proof}

The limit controls displacement quotients. It requires neither
strong convergence of $u_t(t)$ in $L^2$ nor strong convergence of
the full state in the energy space.

\subsection{Matching the sampled cutoff and passage integral}
\label{iv:matching-section}

Use the profiles of \eqref{nat:window}, with $ad>1$, and the
minorant $\psi(x)=\inf_{y\ge x}\phi(y)$.
For $K_0\ge0$ take the sampled envelope $G$ of
Section~\ref{nec:section}. For $z>0$ and $B\ge zG(1)$ put
\[
 N(h)=\inf\{x\ge0:zG(x)\ge I(h)\},\qquad
 \mathcal L_z(B)=2\int_0^\infty\frac{(zG(v)-B)_+}{v^3}\,dv .
\]
Here $N$ depends on $z$ and $K_0$. We write $M=M(T-h)$.

\begin{theorem}\label{iv:matching}
Under \eqref{nat:window} one has $J_G(x)\asymp F_\psi(x)$
as $x\to\infty$. There exists $c>0$, independent of the solution,
$r$ and $z$, with the following property.
For every smooth solution with unbounded $M$ on $[0,T)$
with an initial radius $r>0$ admitted at $\phi$, every $0<z<4r$ and every
$D>\Delta$, as $h\downarrow0$ one has $N=N(h)\to\infty$,
$I(h)\asymp N\phi(N)$ and eventually
\begin{equation}\label{iv:universal}
 M^2\le D N^2,\qquad 0<c z J_G(N)\le\mathcal L_z(I(h))\le D h.
\end{equation}

On the common grid of Theorem~\ref{thm:schedule}, suppose
$\mathcal C_2$ of \eqref{sch:test} holds as well. There exists a single solution
with the conclusions of that theorem for which, simultaneously
for all fixed $K_0\ge0$, $z>0$ and $\sigma>0$,
\begin{equation}\label{iv:sampled}
\begin{aligned}
 I(h)&\asymp M\phi(M),& M&\asymp N(h),\\
 Z_\sigma(T-h)&\asymp N(h)^{4\sigma},&
 h&\asymp J_G(M)\asymp J_G(N(h))\asymp\mathcal L_z(I(h)).
\end{aligned}
\end{equation}
These estimates hold throughout a terminal interval which may
depend on the fixed $K_0,z,\sigma$.
In particular the hypotheses of Corollary~\ref{nat:oscillations}
suffice for both assertions with the original physical weight.
\end{theorem}

\begin{proof}
First there are constants $p,P>0$ with
$p x\psi(x)\le G(x)\le P x\psi(x)$ for $x\ge1$.
Every sample $n\ge x$ costs at least $x\psi(x)$.
For $a^j\le x<a^{j+1}$ take $n=\lfloor x\rfloor+1\le2x$.
The windows give $\phi(n)\le C a^j w_j$ and $\psi(x)\ge c_1 a^j w_j$.
Also $a^jw_j\ge(ad)^j\ge1+j(ad-1)$, whence
$1+K_0\log n\le1+K_0(\log(2a)+j\log a)=O(a^j w_j)$.
This sample proves the upper estimate.

Choose $R>1$ with $pR\ge2P$. Then $G(Rx)\ge2G(x)$.
The tail integral of $G(v)v^{-3}$ is finite by comparison
with $F_\psi$, which is finite by \eqref{asm:tail} and summability
of the waits. Thus \eqref{asm:increments} and positivity give
$G(x)/x^2\le R^2J_G(x)$ and
\[
 J_G(x)\le 2\int_x^\infty G(v)v^{-3}\,dv\le(1+R^2)J_G(x).
\]
This proves $J_G\asymp F_\psi$. For every fixed $V>0$ and
$a^j\le x<a^{j+1}$, the points $Va^kx$ lie in fixed windows
at index $j+k$. Hence
\[
 G(Vx)\asymp x\phi(x),\qquad
 J_G(Vx)\asymp F_\psi(Vx)\asymp\sum_{k\ge j}w_k
\]
by \eqref{asm:tail}. In particular $J_G(2x)\ge cJ_G(x)$
eventually with a fixed $c>0$.

For $N=N(h)$ large, the definition of the inverse gives
$zG(N/2)< I(h)\le zG(2N)$, so $I(h)\asymp N\phi(N)$.
For large $x$ the exact identity
$\mathcal L_z(zG(x))=zJ_G(x)$ follows by splitting at $x$.
Since the integrand decreases with the level,
\begin{equation}\label{iv:bracket}
 zJ_G(2N)\le \mathcal L_z(I(h))\le zJ_G(N/2).
\end{equation}
These inequalities give finiteness and apply also at jumps.
Indeed, if $I(h)>zG(1)$ and $n$ is the first positive
integer with $zG(n)\ge I(h)$, the set in the definition of $N(h)$
is $(n-1,\infty)$. Its infimum is $n-1$ and $zG(N(h))<I(h)$.
This explains the use of a bracket in \eqref{iv:bracket}.
Now Theorems~\ref{asm:both} and~\ref{nec:defect-clock} give
$N\to\infty$, the mass bound and the upper bound in
\eqref{iv:universal}. The lower bound follows from \eqref{iv:bracket}.

For the construction put $P_j=a^{2j}w_j$. By \eqref{eq:partition}
and \eqref{eq:bandrate}, a complete interval contributes
$\asymp P_j$ to the integral of $M^2$. Since
$aP_j\le P_{j+1}\le a^2P_j$, summing through the current interval
gives an upper bound $O(P_j)$, while the previous interval supplies
a lower bound of order $P_j$. Thus even at the joins
\[
 I(h)\asymp P_j\asymp M\phi(M)\asymp M\psi(M),
 \qquad Z_\sigma(T-h)\asymp M^{4\sigma}.
\]
Write $mM\psi(M)\le I(h)\le CM\psi(M)$.
Choose $0<A\le1\le B$ with $APz<m$ and $Bpz\ge C$.
Monotonicity of $\psi$ gives
$zG(AM)<I(h)\le zG(BM)$ for large $M$.
Therefore $AM\le N(h)\le BM$. As $M\asymp a^j$, the window
argument above applies at $M$, $N$ and their fixed multiples.
It gives $J_G(M)\asymp J_G(N)\asymp\sum_{k\ge j} w_k\asymp h$.
Equation~\eqref{iv:bracket} completes \eqref{iv:sampled}.
\end{proof}

The passage integral itself can be evaluated using only samples.
For $B\ge zG(1)$ the integrand vanishes on $(0,1]$. On $(1,\infty)$
it is bounded by $zG(v)/v^3$, which is integrable by the preceding
comparison. Thus one has the convergent expansion
\begin{equation}\label{iv:level-series}
 \mathcal L_z(B)=\sum_{n=2}^\infty (zG(n)-B)_+
      \left(\frac1{(n-1)^2}-\frac1{n^2}\right).
\end{equation}
Indeed the set of eligible integer frequencies is constant on
$(n-1,n]$, so $G(v)=G(n)$ there. The cell $(0,1]$ contributes
zero. Integrating $2v^{-3}$ over the other cells gives the formula.
The same identity holds for any sampled envelope whenever the
integral is finite.

\subsection{A criterion on the physical integers}
\label{iv:integer-section}

The preceding comparison has a version in which the hypotheses
involve no real interpolation. Let $v=(v_n)_{n\ge1}$ be real, and
write $W_n=v_n/n$.

\begin{theorem}\label{iv:integer}
A profile satisfying $\mathcal C_2$ and \eqref{nat:window} at the
positive integers alone, with $\phi(n)=v_n$, exists on some grid
if and only if $v_1>0$ and the following three conditions hold.
\begin{align}
 &\exists b\in\mathbb N,\ b\ge2\quad v_{bn}\ge 2v_n
     &&(n\ge1),\label{iv:integer-growth}\\
 &\exists C>0\quad W_m\le C W_n
     &&(m\ge n\ge1),\label{iv:integer-duration}\\
 &\forall\varepsilon>0\ \exists B>0\quad
     \log m\ge Bv_n\ \Longrightarrow\
     (\log m) W_m\le\varepsilon W_n
     &&(n,m\ge1).\label{iv:integer-log}
\end{align}
In this case such a profile exists on every grid, and
Theorem~\ref{iv:matching} applies to $\phi(x)=v_{\lceil x\rceil}$
for $x>0$. Every test of the initial spectrum uses $v_n$ itself.
\end{theorem}

\begin{proof}
Since $x\le\lceil x\rceil<x+1$, a window $[Va^j,Ua^j]$
is mapped inside $[Va^j,(U+1)a^j]$. Thus testing the profile
on the integers is equivalent to testing the ceiling extension
on real arguments. If there is a profile, Corollary~\ref{nat:oscillations}
gives \eqref{nat:growth}--\eqref{nat:tail} for this extension.
The last two conditions restrict directly to the integers.
For the first, write $\phi(x)\le D\phi(y)$ for $1\le x\le y$
as in the proof of that corollary. If $b_0$ is the factor in
\eqref{nat:growth}, choose $k$ with $2^k>2D$. Then
$2^k\phi(x)\le\phi(b_0^k x)\le D\phi(y)$ for $y\ge b_0^k x$.
This gives \eqref{iv:integer-growth} with any integer $b\ge b_0^k$,
$b\ge2$.

Conversely \eqref{iv:integer-growth} gives $v_{b^j}>0$, and
\eqref{iv:integer-duration} then gives $v_n>0$ by taking $b^j\ge n$.
Choose $k\ge1$ so that $2^k\ge4C$. For $x\ge1$ put
$n=\lceil x\rceil$ and $m=\lceil b^k x\rceil$.
Since $m\le b^k n\le2m$,
\[
 4C v_n\le 2^k v_n\le v_{b^k n}\le2C v_m .
\]
This proves \eqref{nat:growth} for $\phi$ at dilation $b^k$.
Also $W_n\le\phi(x)/x\le2W_n$, and the ceiling is nondecreasing.
Thus \eqref{nat:durations} holds with constant $2C$.
Apply \eqref{iv:integer-log} at $n=\lceil x\rceil$,
$m=\lceil y\rceil$ with tolerance $\varepsilon/2$ and use
$\log y\le\log m$ to get \eqref{nat:tail}.
Corollary~\ref{nat:oscillations} gives the assertion on every grid.
\end{proof}

\begin{corollary}\label{iv:integer-tail}
Under the criterion of Theorem~\ref{iv:integer}, the series
$\sum_{n\ge1}v_n/n^2$ converges. Put
\[
 Q_v(x)=\sum_{n>x}\frac{v_n}{n^2}.
\]
Then $Q_v(x)\asymp J_G(x)$ as $x\to\infty$. In the necessary
estimate \eqref{iv:universal} we have $c' z Q_v(N)\le Dh$
for some $c'>0$ independent of the solution, $z$ and $r$.
The same solution as in \eqref{iv:sampled} satisfies
\[
 Q_v(M(T-h))\asymp Q_v(N(h))\asymp h.
\]
\end{corollary}
\begin{proof}
For the ceiling extension take the minorant $\psi$ above.
Fix $K>0$ with $\psi(n)\le v_n\le K\psi(n)$ on the positive integers.
Integrating the two endpoint bounds on $[n,n+1]$ and using
\eqref{iv:integer-duration} gives
\[
 \frac{v_{n+1}}{CK(n+1)^2}
 \le\frac{\psi(n)}{n(n+1)}
 \le F_\psi(n)-F_\psi(n+1)
 \le\frac{\psi(n+1)}{n(n+1)}
 \le\frac{2v_{n+1}}{(n+1)^2}.
\]
Since $F_\psi$ decreases to zero, summing from $n=\lfloor x\rfloor$
for $x\ge1$ proves convergence and
$Q_v(x)\asymp F_\psi(\lfloor x\rfloor)$.
Here $\lfloor x\rfloor\ge x/2$, so the window comparison of
Theorem~\ref{iv:matching} gives
$F_\psi(\lfloor x\rfloor)\asymp F_\psi(x)\asymp J_G(x)$.
The two assertions follow from \eqref{iv:universal} and
\eqref{iv:sampled}.
\end{proof}

\section{Sharp rates from a single dilation bound}\label{dil:section}

For which weights can one invert the comparison
$T-t\asymp F_\phi(M(t))$ in \eqref{eq:cont-clock}?
A strict upper bound on the growth of $\phi$ under one dilation
suffices. The quotient $W(x)=\phi(x)/x$ may oscillate, and $\phi$
itself may have jumps.

Fix $X>0$. Suppose $\phi$ is positive and nondecreasing on
$[X,\infty)$ and that for some $b>1$ and $0<D<b$,
\begin{equation}\label{dil:upper}
 \phi(bx)\le D\phi(x)\qquad(x\ge X).
\end{equation}
Necessarily $D\ge1$. For small $h>0$ put
\begin{equation}\label{dil:inverse}
 Y(h)=F_\phi^{-1}(h),\qquad
 N_\phi(h)=\sup\{x\ge1:W(x)\ge h\},\qquad
 F_\phi(x)=\int_x^\infty\frac{\phi(y)}{y^2}\dd y .
\end{equation}
We take the ordinary inverse on $[X,\infty)$. The two frequency
scales in \eqref{dil:inverse} will be shown to be comparable.

\begin{theorem}[Rates under dilation bounds]\label{dil:theorem}
If in addition to \eqref{dil:upper} there is a $p>1$ with
\begin{equation}\label{dil:lower}
 \phi(bx)\ge p\phi(x)\qquad(x\ge X),
\end{equation}
one solution has all the regularity, spectral and terminal
conclusions of Theorem~\ref{thm:schedule} and satisfies, as
$h\downarrow0$,
\begin{equation}\label{dil:sharp}
 M(T-h)\asymp Y(h),\quad I(h)\asymp hY(h)^2,\quad
 Z_\sigma(T-h)\asymp Y(h)^{4\sigma}\quad(\sigma>0).
\end{equation}

Under \eqref{dil:upper} alone, every smooth solution on $[0,T)$
with $0<T<\infty$, unbounded $M$ and an admitted radius $r>0$
for $\phi$ satisfies
\begin{equation}\label{dil:necessary}
 \liminf_{h\downarrow0}\frac{I(h)}{hY(h)^2}>0,\qquad
 \limsup_{h\downarrow0}\frac{M(T-h)}{Y(h)}>0 .
\end{equation}
For $\sigma>0$ and $\alpha=4\sigma$ we also have
\begin{equation}\label{dil:moments}
 \limsup_{h\downarrow0}\frac{Z_\sigma(T-h)}{Y(h)^\alpha}>0
\end{equation}
if $b\phi(x)\le b^\alpha\phi(bx)$ for $x\ge X$.
This includes $\sigma\ge 1/4$ and, under \eqref{dil:lower},
all orders with $p b^{4\sigma}\ge b$.
If the lower limit in \eqref{dil:necessary} is finite, then
\eqref{dil:moments} holds for every $\sigma>0$.
In all these assertions $N_\phi$ can replace $Y$.
\end{theorem}

\begin{proof}
\emph{Stability of inversion.}
For $b^m x\le y<b^{m+1}x$ with $m\ge0$ integral and $x\ge X$,
\[
 W(y)\le D(D/b)^m W(x).
\]
Consequently for each $\eps>0$ there is an $A\ge1$ such that
\begin{equation}\label{dil:separation}
 W(y)<\eps W(x)\qquad(x\ge X,\ y\ge Ax).
\end{equation}
Integrating the constant lower bound $\phi(x)$ and using the
upper endpoint on each geometric interval gives
\begin{equation}\label{dil:tail}
 W(x)\le F_\phi(x)
 \le (b-1)\sum_{j\ge1}W(b^j x)\le C W(x),
 \qquad C=\frac{b-1}{1-D/b}.
\end{equation}
Here $W(b^j x)\le(D/b)^j W(x)$. Thus $F_\phi$ is finite,
continuous and strictly decreasing to zero on $[X,\infty)$.

By \eqref{dil:separation} the superlevel set in
\eqref{dil:inverse} is bounded for every $h>0$, and its supremum
tends to infinity as $h\downarrow0$. For $N=N_\phi(h)$ large,
take a superlevel point in $(N/2,N]$ and compare also with $2N$.
Monotonicity of $\phi$ gives $h/2\le W(N)\le2h$, whether or not
the supremum is attained. More generally, if $x\to\infty$ and
$c_1 h\le W(x)\le c_2 h$ for fixed positive constants, choose
$\eps<\min(c_1,1/c_2)$ in \eqref{dil:separation}. Then
$W(x/A)>h$ and $W(y)<h$ for every $y\ge Ax$, so
$x/A\le N_\phi(h)\le Ax$. Applying this to $x=Y(h)$ proves
$N_\phi\asymp Y$ and also justifies inversion whenever
$F_\phi(x)\asymp h$ and $x\to\infty$.

\smallskip\noindent\emph{Selecting the waits.}
Assume \eqref{dil:lower}. Extend $\phi$ constantly below $X$ for
this step. This changes only finitely many terms in each spectral
test and preserves \eqref{dil:upper} on the entire positive axis.
Fix the frequency ratio $a>1$ from Theorem~\ref{thm:schedule}.
Choose positive integers $r_0,m$ so that
$a<b^{r_0}$ and $D^{r_0}<(b/D)^m$. Take $k$ with
$a^{k-1}\le b^m<a^k$. Then
\[
 b\le a^k\le b^{m+r_0},\qquad q:=D^{m+r_0}<b^m<a^k.
\]
Hence $S_j=\phi(Xa^j)$ satisfies
$p S_j\le S_{j+k}\le q S_j$. To turn these bounds into adjacent
ratios, form the geometric means
\[
 B_j=\left(\prod_{i=0}^{k-1}S_{j+i}\right)^{1/k},
 \qquad w_j=\frac{B_j}{a^j B_0}.
\]
Monotonicity gives $S_j\le B_j\le qS_j$, and cancellation gives
\[
 \frac{p^{1/k}}{a}\le\frac{w_{j+1}}{w_j}
 =\frac1a\left(\frac{S_{j+k}}{S_j}\right)^{1/k}
 \le\frac{q^{1/k}}{a}=:\rho<1 .
\]
The lower ratio gives strict growth of $a^jw_j$. The upper ratio
gives summability and even $\mathcal C_1$ in \eqref{sch:test}.
Indeed, cutting the numerator at $\ell+n$ bounds the quotient by
$(\ell+n)/(J^2 p^{\ell/k})+\rho^n/(1-\rho)$.
First send $J$ to infinity uniformly in $\ell$, then $n$ to
infinity. On the windows in \eqref{nat:window}, a bounded number
of applications of \eqref{dil:upper} compares $\phi(x)$ with
$S_j$ in both directions, since $x/(Xa^j)\in[V/X,U/X]$.

By Theorem~\ref{thm:schedule} we now have a single solution
for which $h=T-t\asymp w_j\asymp W(a^j)$ in generation $j$ as
$j\to\infty$. It follows that $a^j\asymp Y(h)$, giving the
comparisons for $M$ and $Z_\sigma$ by \eqref{eq:bandrate}.
For the integral put $P_j=a^{2j}w_j$. By \eqref{eq:partition}
and \eqref{eq:bandrate}, a complete interval contributes
$\asymp P_j$ to the integral of $M^2$. We have
$aP_j\le P_{j+1}\le a^2P_j$. The sum up to and including the
current interval costs $O(P_j)$, and the preceding complete
interval contributes at least a fixed positive multiple of $P_j$.
This proves $I(h)\asymp P_j\asymp hY(h)^2$, including at the seams.

\smallskip\noindent\emph{Universal lower bounds.}
From now on we use \eqref{dil:upper} alone unless an additional
hypothesis is indicated. Write $Y=Y(h)$ and retain the notation
of Section~\ref{nec:section}. The first term in \eqref{nec:grid}
with $a=2$ gives, for all sufficiently large $x$,
\[
 I(h)\le (r/4)x\phi(x)\quad\Longrightarrow\quad
 h\ge K W(x),\qquad K=\frac{r}{2(E+1)} .
\]
Use \eqref{dil:separation} with $\eps=K/C$ and put $x=Y/A$.
By \eqref{dil:tail}, $h\le C W(Y)<K W(x)$, whence
\begin{equation}\label{dil:mass}
 I(h)>(r/4)x\phi(x)>B hY^2,\qquad B=\frac{r}{4KA^2}.
\end{equation}
Since $hY\ge\phi(Y)\ge\phi(X)>0$, we have $\sqrt h\,I(h)\to\infty$.
Its derivative must be negative for arbitrarily small $h>0$.
At those times
\begin{equation}\label{dil:peak}
 h M(T-h)^2>I(h)/2,
\end{equation}
which proves the second assertion of \eqref{dil:necessary}.

\smallskip\noindent\emph{Fractional moments.}
Put $I=I(h)$ and fix $\eps>0$. The energy bound,
\eqref{nec:mode} and \eqref{nec:moment} give
\begin{equation}\label{dil:split}
 M(T-h)^2\le E\eps^2Y^2+C_r+
  \sum_{\substack{n\ge\eps Y\\rn\phi(n)\le I+|\beta(0)|}}
       n^2\mathcal E_n(T-h).
\end{equation}
Indeed the first term controls $n<\eps Y$, while the exponent in
\eqref{nec:mode} is at most $r\phi(n)$ if $rn\phi(n)>I+|\beta(0)|$.
In the displayed sum $rn\phi(n)\le2I$ for small $h$.

Suppose $b\phi(x)\le b^\alpha\phi(bx)$ on the tail.
Then $H(x)=W(x)x^\alpha$ satisfies $H(bx)\ge H(x)$.
For $u\le x\le bu$ with $u\ge X$ we have $H(x)\ge H(u)/b$.
Thus $H(x)\ge H(u)/b$ for every $x\ge u$ by iteration.
Choose $A\ge1/\eps$ large enough that $W(Y)<W(Y/A)$
by \eqref{dil:separation}. For small $h$ this gives
\[
 H(x)\ge b^{-1}H(Y/A)\ge c_\eps hY^\alpha\qquad(x\ge\eps Y)
\]
by \eqref{dil:tail}. The remaining modes in \eqref{dil:split}
satisfy $n^2\le 2I n^\alpha/(r c_\eps hY^\alpha)$.
Choose $\eps$ with $E\eps^2\le B/8$. At the times
\eqref{dil:peak}, the first two terms in \eqref{dil:split}
are at most $I/(4h)$ for small $h$ by \eqref{dil:mass}.
Since $\sum_n n^\alpha\mathcal E_n=Z_\sigma$, the sum gives
$Z_\sigma(T-h)\ge (r c_\eps/8)Y^\alpha$.

\smallskip\noindent\emph{A finite lower limit.}
Assume now that $I(h)<R hY^2$ for arbitrarily small $h$, with
$R>0$ fixed. For $X\le x\le y$, \eqref{dil:tail} implies
\[
 xF_\phi(x)\le C\phi(x)\le C yF_\phi(y).
\]
Choose $L>1$ with $BL>2RC$ and set $g=F_\phi(LY)<h$.
Then $Y(g)=LY$ and \eqref{dil:mass} gives
$I(g)>B g(LY)^2\ge (BL/C)hY^2>2R hY^2$.
Moving from $h$ down towards $g$, stop when $I$ reaches
$2R hY^2$. The mean value theorem up to this point gives
$v\in(g,h)$ with
\[
 M(T-v)^2>R Y^2,\qquad I(v)\le2R hY^2.
\]
Writing $y=Y(v)$, we have $Y\le y\le LY$ and $hY\le Cvy$.
Thus $M(T-v)^2>(R/L^2)y^2$ while $I(v)\le2RCvy^2$.
For these $v$ the sum in \eqref{dil:split}, evaluated at $v$,
contains only modes $n\le C_1y$. Indeed for $n\ge y$,
\[
 rn\phi(y)\le 2I(v)\le4RCvy^2\le4RC^2y\phi(y).
\]
Fix $\eps$ so that $E\eps^2<R/(4L^2)$.
For every $\alpha>0$, the remaining modes satisfy
$n^2\le C_1^2\eps^{-\alpha} y^{2-\alpha}n^\alpha$.
The bounded term $C_r$ is $o(y^2)$, so
$Z_\sigma(T-v)\gtrsim y^\alpha$. Since $v<h$ and the original
$h$ can be arbitrarily small, this proves the last assertion.
\end{proof}

\subsection{When inversion preserves constants}

The upper bound in \eqref{dil:upper} also characterizes stability
of the clock under inversion. This criterion concerns the weight
alone and imposes no lower dilation bound.

\begin{proposition}\label{dil:stability}
Suppose $\phi$ is positive and nondecreasing on $[X,\infty)$,
where $X>0$ and $F_\phi(X)<\infty$. Write $Y=F_\phi^{-1}$
on $(0,F_\phi(X)]$. The following are equivalent.
\begin{enumerate}
\item There exist $b>1$ and $0<D<b$ such that
$\phi(bx)\le D\phi(x)$ for all sufficiently large $x$.
\item $Y(h/2)=O(Y(h))$ as $h\downarrow0$.
\item $F_\phi(x)=O(W(x))$ as $x\to\infty$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $F=F_\phi$. Positivity and integrability ensure that $F$
is continuous and strictly decreasing to zero. Under the first
condition, \eqref{dil:separation} and \eqref{dil:tail} give
$F(Ax)\le F(x)/2$ on a tail for some $A>1$, hence the second.
Conversely, the second gives this same inequality by taking
$h=F(x)$. For large $y=Ax$ it follows that
\[
 F(y)\le F(x)-F(y)\le (1/x-1/y)\phi(y)=(A-1)W(y).
\]
Finally, if $F\le CW$ eventually, then
$F(x)-F(2x)\ge W(x)/2\ge F(x)/(2C)$ there.
Summing over $n$ dyadic intervals and using $W\le F$ gives
\[
 n W(2^n x)\le n F(2^n x)\le 2C F(x)\le 2C^2 W(x).
\]
Taking $n>2C^2$ yields the first condition with
$b=2^n$ and $D=2C^2 b/n$.
\end{proof}

\begin{corollary}\label{dil:ratio}
Under the assumptions of Proposition~\ref{dil:stability}, suppose
$\phi(ax)/\phi(x)\to q$ for a single $a>1$. Then the inverse
is stable under halving if and only if $q<a$.
\end{corollary}

\begin{proof}
If $q<a$, we may take $b=a$ and any $D$ between $q$ and $a$.
Conversely, stability gives \eqref{dil:separation}. Choose $n$
large enough that $W(a^n x)\le W(x)/2$ eventually. Taking limits
in the product of $n$ successive ratios gives $q^n\le a^n/2$.
\end{proof}

\subsection{Weights beyond regular variation}\label{dil:examples}

For an eventually positive nondecreasing weight it is enough that
$\phi(bx)/\phi(x)$ tend to a number in $(1,b)$ at a single
$b>1$. This includes the eventually nondecreasing regularly
varying weights of index strictly between zero and one.
The next example shows why there is no need to assume a ratio limit.

Fix $1<p<D<b$ and choose any sequence $p\le r_j\le D$.
On $b^k\le x<b^{k+1}$, $k\ge0$, set
$\phi(x)=\prod_{0\le j<k} r_j$. This nondecreasing weight has
$\phi(bx)/\phi(x)=r_k$, so Theorem~\ref{dil:theorem} applies.
Choose $r_0=p$ and let $r_j$ alternate between $p$ and $D$
on successive blocks $2^m\le j<2^{m+1}$. This weight is not
comparable even up to fixed factors with any positive $\psi$ for
which $\psi(bx)/\psi(x)$ has a finite limit $q$.
Indeed, suppose $c_1\phi\le\psi\le c_2\phi$ eventually.
If $q>p$, take $p<z<q$. On a sufficiently late block of $n$
successive ratios equal to $p$ we obtain $(z/p)^n\le c_2/c_1$.
If $q\le p$, take $p<z<D$ and use a block of ratios equal to $D$
to obtain $(D/z)^n\le c_2/c_1$. Both bounds contradict the
unbounded block lengths.

The weight in Proposition~\ref{nat:plateau} exhibits unbounded amplification of a factor two
when the clock is inverted. In fact $\phi(bx)\ge\sqrt b\,\phi(x)$
for every $b>1$. If any such $b$ also admitted a strict upper bound
\eqref{dil:upper} on a tail, the construction of the geometric means
in Theorem~\ref{dil:theorem} would give a schedule satisfying the
linear test, contrary to the saturation estimate. By
Proposition~\ref{dil:stability}, both $Y(h/2)/Y(h)$ as $h\downarrow0$
and $F_\phi(x)/W(x)$ as $x\to\infty$ are unbounded.

\section{Inversion and optimality at every logarithmic depth}
\label{iv:section}

Let $\phi=\Phi_{q,n}$ as in \eqref{sch:iter-def}, $n\ge0$.
The statements also hold with $n=1$ and the shifted weight
$\phi=\Phi_q$ of \eqref{sch:double-def}. The lowest depth corresponds
to the one-logarithm scale of
\cite[Theorem~1, Section~8 and Corollary~10]{XuG}.
There the denominator is $\log^q(\ee+x)$. Its ratio to
$\ell(x)^q$ tends to one, so the two positive-radius data
classes coincide by changing the radius by a constant factor.

\begin{theorem}\label{iv:bounds}
Suppose \eqref{nec:data} holds with $r>0$ and $M$ is unbounded
on the finite smooth interval $[0,T)$. Then $q>1$.
Put $b_0=2$ and $b_n=1$ for $n\ge1$. For $D=E$ and each $c>0$,
\begin{equation}\label{iv:necessary}
\begin{aligned}
 cD<\frac{8r b_n^{q-1}}{q-1}
 &\ \Longrightarrow\quad
 h L_{n+1}(I(h))^{q-1}>c,\\
 cD<\frac{8r}{q-1}
 &\ \Longrightarrow\quad
 h L_{n+1}(M(T-h))^{q-1}>c.
\end{aligned}
\end{equation}
The first conclusion holds for all sufficiently small $h>0$.
The second holds for arbitrarily small $h>0$ with $M(T-h)$ above
any prescribed threshold. If every $r>0$ is admitted, both
conclusions hold for every $c>0$. The same implications hold
for $D=\Delta$ from \eqref{nec:defect}, including $\Delta=0$.
At a finite positive critical radius $r_*$ they hold with $r_*$
in place of $r$, even when the series diverges at $r_*$.

For the solutions obtained by applying the construction to the
schedules in Theorem~\ref{sch:classification}, one has, simultaneously
for all $\sigma>0$, with $\alpha=1/(q-1)$,
\begin{equation}\label{iv:rates}
 L_{n+1}(Z_\sigma(T-h))\asymp L_{n+1}(M(T-h))
 \asymp L_{n+1}(I(h))\asymp h^{-\alpha}.
\end{equation}
The comparisons hold throughout a terminal interval which may depend on $\sigma$.
\end{theorem}

\begin{proof}
First consider $\Phi_{q,n}$. For $0<x\le y$,
$\ell(y)-\ell(x)\le\log(y/x)$, so
$\ell(x)\log(\ell(y)/\ell(x))\le\log(y/x)$.
Since $\ell(x)\ge1$, induction gives
\[
 \log\frac{A_n(y)}{A_n(x)}
 \le (|q-1|+n)\log\frac yx .
\]
Consequently $\Phi_{q,n}$ is nondecreasing once
$\ell(x)\ge1+|q-1|+n$. It is positive for $x>0$.
Take $a=\ee$, $N=\ee^m$ for a sufficiently large integer $m$
and $h=T$ in \eqref{nec:grid}. Since $I(T)=0$, the series with
terms $\phi(\ee^j)/\ee^j=1/(j A_n(j))$ converges from $j=m$
onwards. Restoring the finite prefix down to $j=1$ and applying
Lemma~\ref{iv:iter-tail} gives $q>1$.

Set $G(x)=x\phi(x)$, continuous and eventually increasing.
By the primitive calculation in Lemma~\ref{iv:iter-tail} at
depth $n+1$, for $x>\tau_{n+1}$,
\[
 F_\phi(x)=\frac{L_{n+1}(x)^{1-q}}{q-1},\qquad
 \frac{\phi(x)}x L_{n+1}(x)^{q-1}
 =\frac1{\prod_{m=1}^{n+1}L_m(x)}\longrightarrow0.
\]
Thus $J_G(x)L_{n+1}(x)^{q-1}\to2/(q-1)$.
The increment bound above with lower argument one gives
$\log A_{n+1}(x)=O(\log\log x)$, since $A_n(1)=1$.
For fixed $z,A>0$,
\[
 \frac{L_{n+1}(zG(x))}{L_{n+1}(x)}\longrightarrow b_n,\qquad
 \frac{L_{n+1}(Ax)}{L_{n+1}(x)}\longrightarrow1 .
\]
Indeed the first logarithms have ratios tending to two and one,
respectively. The logarithms of two divergent positive quantities
with a finite positive limiting ratio have ratio tending to one.

Choose $0<z<4r$. For $N=N(h)$ from Theorem~\ref{asm:both},
$N\to\infty$, $zG(N)=I(h)$ and $zJ_G(N)\le Dh$.
Consequently
\[
 Dh L_{n+1}(I(h))^{q-1}
 \ \ge\ zJ_G(N)L_{n+1}(zG(N))^{q-1}
 \ \longrightarrow\ \frac{2z b_n^{q-1}}{q-1},
\]
where the limit refers to the right side. For the instantaneous
bound take $A=\sqrt D$ and $\eta=z/D$ in \eqref{asm:peaks}.
At arbitrarily small $h$ with $x=M(T-h)/A$ arbitrarily large,
\[
 Dh L_{n+1}(M(T-h))^{q-1}
 > zJ_G(x)L_{n+1}(Ax)^{q-1}.
\]
The right side tends to $2z/(q-1)$ as $x\to\infty$.
Taking $z$ sufficiently close to $4r$ proves \eqref{iv:necessary}.
If every radius is admitted one may choose $r$ as large as needed.

By Theorem~\ref{nec:defect-clock} the same proof works for
every $D>\Delta$. Each strict hypothesis in \eqref{iv:necessary}
persists for some $D>\Delta$ whenever it holds at $D=\Delta$.

For the shifted weight $\Phi_q$, the ratio
$\Phi_{q,1}(x)/\Phi_q(x)$ tends to one. Indeed
$\log(a+x)/\log x\to1$ for each fixed $a>0$, and the same
holds after taking one more logarithm in numerator and denominator.
Thus every $0<s<r$ is admitted at $\Phi_{q,1}$, by a termwise
comparison on the tail. Choosing $s$ sufficiently close to $r$
preserves either strict hypothesis in \eqref{iv:necessary}.

For either weight, a finite positive supremum $r_*$ can be
approached through admitted radii. The strict inequalities therefore
give the claims at $r_*$ without assuming endpoint convergence.

Now let $j$ denote the active generation of a constructed solution,
and $a>1$ its frequency ratio. The band estimates, including all
joining times, give $j\to\infty$ and
\[
 h\asymp\sum_{k\ge j}w_k,\qquad
 M(T-h)\asymp a^j,\qquad Z_\sigma(T-h)\asymp (a^j)^{4\sigma}.
\]
Lemma~\ref{iv:iter-tail} gives $h\asymp L_n(L+j)^{1-q}$,
and $L_n(L+j)\asymp L_{n+1}(a^j)$ since
$(L+j)/\log(a^j)\to1/\log a$.
If $Y\asymp(a^j)^p$ with fixed $p>0$, then
$\log Y=pj\log a+O(1)$. Taking $n$ further logarithms gives
$L_{n+1}(Y)\asymp h^{-\alpha}$. This applies to $p=1$ and to
each $p=4\sigma$ on the same orbit.

Finally fix $s\in(0,T)$ so late that the upper estimate for
$L_{n+1}(M)$ holds from $s$ onwards. For $T-h>s$ the mean value
theorem gives $s<v<T-h$ with
\[
 I(h)-I(T-s)=M(v)^2(T-h-s).
\]
By \eqref{iv:necessary}, $I(h)\to\infty$, so $M(v)\to\infty$.
Eventually $I(h)\le (|I(T-s)|+T)M(v)^2$. Taking $n+1$
logarithms bounds $L_{n+1}(I(h))$ by a constant times
$L_{n+1}(M(v))$, hence by a constant times $(T-v)^{-\alpha}
\le h^{-\alpha}$. The first inequality in \eqref{iv:necessary}
provides the reverse bound. This proves \eqref{iv:rates}.
\end{proof}

At depth one the comparison is between $\log\log M$ and
$h^{-\alpha}$. The two constants remain inside both exponentials
when one returns to $M$. The same distinction applies at higher
depths.

\section{Regularity at the two ends of the trajectory}\label{sec:endpoint}

\subsection{The weak endpoint and a critical trace criterion}
\label{weak:criterion}

For a smooth solution on $[0,T)$, $0<T<\infty$, put
$x_n=nq_n$, $y_n=v_n$, $S=\sum_n x_n^2$, $c=1+S$,
$E=\HH(z(0))$ and $C=\sqrt{1+2E}$. Thus $1\le c\le C$.
Write $Z_\sigma(z)=\sum_n n^{4\sigma} E_n(z)$ for an individual
state, allowing $+\infty$.

\begin{theorem}\label{weak:trace}
There is a unique weak limit $z_*=(u_*,v_*)$ in
$H^1_0\times L^2$ as $t\uparrow T$. Put $S_*=\|\partial_x u_*\|_2^2$
and $\Delta=E-\HH(z_*)$. Then $\Delta\ge0$ and
$\HH(z_*)>0$ if $E>0$. With $w=u(t)-u_*$ one has
\begin{equation}\label{weak:residual}
 \|u_t(t)-v_*\|_2^2+(1+S_*)\|\partial_x w\|_2^2
 +\tfrac12\|\partial_x w\|_2^4\longrightarrow\Delta .
\end{equation}
Consequently $\Delta=0$ is equivalent to strong convergence, even
if the latter is required only along a sequence. Moreover
\begin{equation}\label{weak:bounded}
 \sup_{0\le t<T}M(t)<\infty
 \quad\Longleftrightarrow\quad
 \Delta=0\ \text{and}\ Z_{1/4}(z_*)<\infty .
\end{equation}
\end{theorem}

\begin{proof}
Since $x_n'=ny_n$ and $y_n'=-ncx_n$, every fixed pair is
Lipschitz. The limits define a finite-energy vector by Fatou's
lemma. Uniform boundedness and approximation by finite sequences
give weak convergence in the energy space. Also
$|E_n'|\le (C-1)nE_n$, so
\begin{equation}\label{weak:mode}
 \ee^{-(C-1)nh} E_n(z_*)\le E_n(z(T-h))
 \le \ee^{(C-1)nh} E_n(z_*).
\end{equation}
Thus every occupied mode survives. Weak convergence gives
$S=S_*+\|\partial_x w\|_2^2+o(1)$ and the analogous splitting of
the kinetic energy. Substitution into the conservation law yields
\eqref{weak:residual}. Boundedness of $M$ gives a uniform energy
tail of order $O(N^{-2})$ above $N$, hence strong convergence.
Fatou's lemma gives $Z_{1/4}(z_*)<\infty$.

For the converse, truncate at $n\le N$ and set
\begin{align*}
 S_N&=\sum_{n\le N}x_n^2,&
 H_N&=E-\sum_{n\le N} y_n^2-S_N-\tfrac12 S_N^2,\\
 D_n&=y_n^2+(1+S_N)x_n^2,&
 U_N&=\sum_{n\le N} nD_n+NH_N .
\end{align*}
We have $0\le S-S_N\le H_N$. Finite differentiation gives
\[
 H_N'=(S-S_N)S_N',\qquad
 D_n'=S_N'x_n^2-2n(S-S_N)x_n y_n.
\]
As $|S_N'|\le\sum_{n\le N}nD_n$, these identities imply
\begin{equation}\label{weak:finite}
 |D_n'|\le U_N D_n\quad(n\le N),\qquad |U_N'|\le U_N^2 .
\end{equation}
Each $U_N$ has a limit at $T$ by its finite formula. When
$\Delta=0$, $H_N(T)\le(2+E)\sum_{n>N}E_n(z_*)$, so that
$U_N(T)\le K=(2+E)Z_{1/4}(z_*)$. By \eqref{weak:finite} the
function $(1+U_N)^{-1}$ is $1$-Lipschitz. Hence $U_N\le2(1+K)$
for $T-t\le 1/[2(1+K)]$, uniformly in $N$. Fix a smooth time $s$
in this interval. Taking $N\ge n$ in the first estimate of
\eqref{weak:finite} gives
$E_n(z(t))\le C\ee^{2(1+K)T}E_n(z(s))$ for $s\le t<T$.
Multiplication by $n^2$ and summation prove \eqref{weak:bounded}.
\end{proof}

\subsection{Pointwise growth from the terminal spectrum}
\label{weak:terminal}

The following estimates use no weighted hypothesis on $z(0)$.
For $\Delta>0$ set
\[
 a_*=1+S_*,\quad m=\sqrt{a_*^2+2\Delta}-a_*,\quad
 L_*=a_*+m/2,\quad \omega_*=\frac{m}{2\sqrt{L_*}}.
\]
Thus $mL_*=\Delta$. The quantity $m$ is the missing mass if the
entire defect is assigned to the displacement. It is also an upper
bound on the asymptotic range of $c$. In fact weak lower
semicontinuity applied to strain and kinetic energy, together with
$c^2=1+2E-2\|u_t\|_2^2$, gives
\[
 a_*\le\liminf_{t\uparrow T} c(t)
 \le\limsup_{t\uparrow T} c(t)\le a_*+m.
\]
In particular, for every $\omega>\omega_*$ the estimate
$|c-L_*|\le\omega\sqrt{L_*}$ holds on a final interval.

\begin{proposition}\label{weak:barrier}
Suppose $\Delta>0$, $r>0$, $0<a<m$ and $G_{\phi,r}(z_*)<\infty$.
Let $\omega>\omega_*$. For every fixed $R$, all sufficiently
small $h>0$ and every $N>0$ satisfying
\begin{equation}\label{weak:cut}
 \omega nh\le 2r\phi(n)\qquad(R\le n\le N),
\end{equation}
one has simultaneously
\begin{equation}\label{weak:all}
 M(T-h)\ge\sqrt a\,N,\qquad
 Z_\sigma(T-h)\ge a N^{4\sigma}\quad(\sigma>0).
\end{equation}
In particular $h^{4\sigma}Z_\sigma(T-h)\to\infty$ for each
$\sigma>0$ whenever $\Delta>0$.
More generally \eqref{weak:cut}--\eqref{weak:all} hold with
$\omega$ replaced by any number strictly above $\nu$ if
$|c-L|\le\nu\sqrt L$ eventually for some constant $L\ge1$.
\end{proposition}

\begin{proof}
Fix $a<a'<m$. Above any fixed cutoff the modal mass exceeds
$a'$ at all sufficiently late times. Indeed, if the mass of the
omitted modes were at most $a'$, the full energy would be at most
the energy of the retained modes plus
$(1+S_{\rm low})a'+(a')^2/2$. Along times tending to $T$ this
would give
$E\le\HH(z_*)+(1+S_*)a'+(a')^2/2<E$.

Take $L=L_*$ for the first assertion, or use a constant
$L\ge1$ with $|c-L|\le\nu\sqrt L$ eventually and $\nu<\omega$. For $Y_n=y_n^2+Lx_n^2$,
\[
 |Y_n'|=2n|L-c||x_ny_n|\le\omega nY_n,\qquad
 E_n(z(T-h))\le L\ee^{\omega nh}E_n(z_*).
\]
Choose the cutoff at least $R$ and so large that the omitted
weighted terminal sum is less than $(a'-a)/L$. The mass in the
omitted modes satisfying $\omega nh\le2r\phi(n)$ is less
than $a'-a$. The remaining modes have mass at least $a$, and
all exceed $N$. This proves \eqref{weak:all}. For any fixed
$A>0$ take the constant exponent $2r\phi(n)=\omega A$, for which
the terminal sum always converges, and put $N=A/h$. Letting $A$
increase gives the last assertion.
\end{proof}

The terminal spectrum also controls the instantaneous norm.
Suppose $\Delta>0$, $r>0$, $G_{\phi,r}(z_*)<\infty$,
$0<d<m$ and $\omega>\omega_*$. If $W(x)=\phi(x)/x$ eventually
decreases, then
\begin{equation}\label{weak:implicit}
 2r W\bigl(M(T-h)/\sqrt d\bigr)<\omega h
\end{equation}
for all sufficiently small $h$. Indeed, take $d<a<m$ in the
preceding proof. Modes at $n\ge M(T-h)/\sqrt d$ have total mass
at most $d$ by the definition of $M$. Removing them leaves mass
at least $a-d$ above any fixed cutoff and satisfying
$2r\phi(n)<\omega nh$. Comparison at one such frequency gives
\eqref{weak:implicit}.

A positive analytic radius at $z_*$ thus precludes unbounded
$M$. Otherwise \eqref{weak:bounded} would give $\Delta>0$, while
\eqref{weak:cut} with $\phi(n)=n$ would hold for every $N$ at
each sufficiently late time.

\begin{corollary}\label{weak:power}
Suppose $M$ is unbounded and $G_{\phi_{\gamma,b},r}(z_*)<\infty$
for some $r>0$, with the parameters of \eqref{eq:parameters}.
Then $\Delta>0$. For all $0<a<m$ and $A>0$ satisfying
\begin{equation}\label{weak:scale}
 \omega_* /(2r)<A^{\gamma-1}P^b,
\end{equation}
the estimates \eqref{weak:all} hold with $N=A f(h)$ throughout
a final time interval. Also
\[
 \liminf_{h\downarrow0}\frac{I(h)}{hf(h)^2}\ge \frac{aA^2}{k}.
\]
For each $0<\eta<m$ and $B>0$ there is a constant $D>0$
such that at every sufficiently late time with $M(T-h)\le Bf(h)$,
\begin{equation}\label{weak:packet}
 \sum_{Af(h)<n<Df(h)}E_n(z(T-h))\ge\eta .
\end{equation}
If for some $B>0$ either $M(T-h)\le Bf(h)$ or
$I(h)\le (B^2/k)hf(h)^2$ along a sequence $h\downarrow0$, the radius
$\rho=\rad_{\phi_{\gamma,b}}(z_*)$ is finite. More precisely,
\begin{align}
 K&=2\rho (B/\sqrt m)^{\gamma-1}P^b\le\omega_*,
 \label{weak:radius}\\
 4\rho P^b L_*^{1+\gamma/2}&\le B^{1-\gamma}\Delta^{(1+\gamma)/2}.
 \label{weak:gap}
\end{align}
Every constant $L\ge1$ satisfies
\begin{equation}\label{weak:oscillation}
 \limsup_{t\uparrow T} |c(t)-L|/\sqrt L\ge K>0 .
\end{equation}
In particular the stiffness has no limit. Every interval
$[\alpha,\beta]$ with $\alpha\ge1$ that contains all sufficiently
late stiffness values has width at least
$2K\sqrt{(\alpha+\beta)/2}$.
\end{corollary}

\begin{proof}
The exponential weight eventually dominates $n$, so
\eqref{weak:bounded} gives $\Delta>0$. The ratio
$\phi_{\gamma,b}(x)/x$ eventually decreases and
$\phi_{\gamma,b}(Af(h))/(Af(h)h)\to A^{\gamma-1}P^b$.
Thus \eqref{weak:scale} implies \eqref{weak:cut} with some
$\omega>\omega_*$ and large fixed $R$. For $J(h)=hf(h)^2$ one has
$-J'(h)=(k+2bP/\log(1/h)) f(h)^2$. Integrate
$-I'(h)\ge a A^2 f(h)^2$ up to a fixed small time and use
$J(h)\to\infty$ to obtain the integral estimate.
For \eqref{weak:packet} take $d>0$ with $\eta+d<m$.
The proof of the barrier gives mass at least $\eta+d$
above $Af(h)$. Removing the modes at $n\ge Bf(h)/\sqrt d$
costs at most $d$ when $M(T-h)\le Bf(h)$.

For any $\omega$ such that $|c-L|\le\omega\sqrt L$ eventually
with $L\ge1$, each admitted radius $r$ must satisfy
$2r(B/\sqrt m)^{\gamma-1}P^b\le\omega$. Otherwise one can take
$A>B/\sqrt m$ with $2rA^{\gamma-1}P^b>\omega$, then $a<m$
with $\sqrt a A>B$. The preceding estimates with a coefficient strictly between
$\omega$ and $2rA^{\gamma-1}P^b$ contradict either upper bound
along the sequence. Taking the supremum gives
$K\le\omega$, proving \eqref{weak:oscillation}. Taking
$\omega\downarrow\omega_*$ gives \eqref{weak:radius}, and
$mL_*=\Delta$ yields \eqref{weak:gap}. For the assertion on
intervals use $L=(\alpha+\beta)/2$.
\end{proof}

\begin{corollary}[Departure from every constant stiffness]\label{weak:mean}
Under the hypotheses of \eqref{weak:implicit}, put $N=M(T-h)/\sqrt d$.
For every sufficiently small $h>0$ and all $s<T$ sufficiently close
to $T$, simultaneously for $1\le L\le C$,
\begin{equation}\label{weak:mean-clock}
  2r W(N)<\int_{T-h}^{s}\frac{|c(t)-L|}{\sqrt L}\dd t .
\end{equation}
In the setting of Corollary~\ref{weak:power}, fix $B>0$ and an admitted
positive terminal radius $r$. For each
$\nu<2r(B/\sqrt m)^{\gamma-1}P^b$, every sufficiently small $h>0$
with $M(T-h)\le Bf(h)$ satisfies \eqref{weak:mean-clock} with the
left side replaced by $\nu h$. In both assertions the center may
depend on the interval. Under either frequent upper estimate in
Corollary~\ref{weak:power}, for every $\nu<K$ there are arbitrarily
small $h>0$ for which the bound by $\nu h$ holds simultaneously
for all centers and all sufficiently late $s$.
\end{corollary}

\begin{proof}
In the proof of \eqref{weak:implicit}, require the retained modes
to satisfy $E_n(z(T-h))>C\ee^{2r\phi(n)}E_n(z_*)$. The additional
discarded mass is at most $C$ times the weighted terminal tail, so
a sufficiently large fixed cutoff leaves positive mass. Pick one
retained $n<N$. By coordinate convergence the strict inequality
persists with $z(s)$ in place of $z_*$ for all sufficiently late $s$.
The differential inequality for $Y_n$ gives
\[
 E_n(z(T-h))\le
 C E_n(z(s))\exp\left(n\int_{T-h}^s |c(t)-L|/\sqrt L\dd t\right).
\]
Thus the integral exceeds $2rW(n)\ge 2rW(N)$. For the second
assertion choose $d<m$ close enough to $m$ that
$\nu<2r(B/\sqrt d)^{\gamma-1}P^b$. Now $N\le Bf(h)/\sqrt d$,
and $W(Bf(h)/\sqrt d)/h\to(B/\sqrt d)^{\gamma-1}P^b$.

For the last assertion choose $B'>B$ close enough to $B$ and an
admitted radius $r$ sufficiently close to $\rho$ from below so that
$\nu<2r(B'/\sqrt m)^{\gamma-1}P^b$. There are arbitrarily small
$h$ with $M(T-h)\le B'f(h)$. In the case of the integral upper
estimate, the contrary would imply
$\liminf I(h)/(hf(h)^2)\ge (B')^2/k$ by the same integration used
in Corollary~\ref{weak:power}. Apply the second assertion with $B'$.
\end{proof}

\subsection{An improved coefficient from the virial constraint}
\label{weak:virial-section}

Continue to assume $\Delta>0$. Write $a_*=1+S_*$ and set
\[
 U=a_*+m,\qquad H=2a_*+\tfrac32 m,\qquad
 \omega_{\rm v}=\frac{m\sqrt U}{H}.
\]
Since $U^2=a_*^2+2\Delta$, the upper endpoint $U$ is an admissible
comparison stiffness. When $m>0$ one has $\omega_{\rm v}<\omega_*$
by $H^2-4U L_*=m^2/4$.

\begin{theorem}\label{weak:virial}
For every $\omega>\omega_{\rm v}$ and all sufficiently small $h>0$,
\begin{equation}\label{weak:virial-mean}
 \int_{T-h}^{s}\frac{|c(t)-U|}{\sqrt U}\dd t\le \omega h
 \qquad (T-h<s<T).
\end{equation}
Consequently the hypothesis $\omega>\omega_*$ for
\eqref{weak:cut}--\eqref{weak:all} and \eqref{weak:implicit}
can be relaxed to $\omega>\omega_{\rm v}$.

In Corollary~\ref{weak:power} one may use $\omega_{\rm v}$ in
\eqref{weak:scale}. In fact for every such $A$ and every
$\eta,d>0$ with $\eta+d<m$, all sufficiently small $h>0$ satisfy
\begin{equation}\label{weak:virial-band}
 \sum_{Af(h)<n<M(T-h)/\sqrt d} E_n(z(T-h))\ge\eta .
\end{equation}
Under either frequent upper estimate in that corollary,
\begin{equation}\label{weak:virial-radius}
 K\le\omega_{\rm v},\qquad
 4\,\frac{\omega_*}{\omega_{\rm v}}\,
 \rho P^b L_*^{1+\gamma/2}
 \le B^{1-\gamma}\Delta^{(1+\gamma)/2}.
\end{equation}
\end{theorem}

\begin{proof}
For $z=c-a_*$ in $[0,m]$,
\[
 H|c-U|
 = mU+\Delta-G_{a_*}(c)+\tfrac32 z(z-m)
 \le mU+\Delta-G_{a_*}(c).
\]
The distance of $z$ from this interval tends to zero. By continuity
the inequality holds up to $o(1)$ uniformly on $[T-h,T)$.
Integration and \eqref{nec:virial-uniform} yield
\eqref{weak:virial-mean} since $mU/(H\sqrt U)=\omega_{\rm v}$.

Using the fixed comparison energy $y_n^2+Ux_n^2$ and integrating
its logarithmic growth bound up to $s$, then sending $s\uparrow T$,
gives
\[
 E_n(z(T-h))\le U\exp(\omega nh) E_n(z_*).
\]
The proof of Proposition~\ref{weak:barrier} now applies with this
coefficient. The same argument as in Corollary~\ref{weak:power}
gives the power-logarithmic bounds for every $A$ in the enlarged
range. For \eqref{weak:virial-band}, start with mass $\eta+d$
above $Af(h)$ and remove at most $d$ by the second moment. Taking
the supremum over admitted terminal radii as in \eqref{weak:radius}
gives $K\le\omega_{\rm v}$. Thus
$(\omega_*/\omega_{\rm v})K\le\omega_*$, and the calculation
of \eqref{weak:gap} gives \eqref{weak:virial-radius}.
\end{proof}

The coefficient in \eqref{weak:virial-mean} is optimal given only
the interval $[a_*,U]$ and the averaged virial constraint.
Indeed, assign weights $U/H$ and $L_*/H$ to $a_*$ and $U$.
Their sum is one, and the expectation of $G_{a_*}$ equals $\Delta$.
For every $L>0$ the unnormalized absolute deviation satisfies
\[
 U|a_*-L|+L_*|U-L|\ge \tfrac m2(U+L)\ge m\sqrt{UL}.
\]
Division by $H\sqrt L$ gives the lower bound $\omega_{\rm v}$,
with equality at $L=U$. This argument concerns probability
measures with a single prescribed moment. Whether a solution
realizes the extremal measure is a separate question.

\subsection{Spatial scales and spectral radii}\label{sec:spatial}

\begin{proposition}[Spatial interpretation of the Dirichlet radius]
Let $s>0$ and $f,g\in C([0,\pi])$. Call $Q>0$ a spatial scale
for the pair if each $v\in\{f,g\}$ belongs to $C^\infty([0,\pi])$
and satisfies
\[
 v^{(2j)}(0)=v^{(2j)}(\pi)=0\quad(j\ge0),\qquad
 \|v^{(k)}\|_\infty\le C_v(s/Q)^{sk}(k!)^s\quad(k\ge0).
\]
Endpoint derivatives are one-sided. A positive spatial scale exists
if and only if the pair belongs to a positive spectral Gevrey radius
of order $s$. More precisely, admission of a spectral radius $R>0$
implies admission of every spatial scale $0<Q<R$, and conversely
a spatial scale $R>0$ implies spectral summability at every $0<Q<R$.
Thus the two sets have the same positive supremum whenever it exists,
including the unbounded case in the extended sense.
\end{proposition}
\begin{proof}
Write $\widehat v_n$ for the normalized sine coefficients, $n\ge1$.
Spectral summability at $R$ gives
$|\widehat v_n|\le D\exp(-R n^{1/s})$ separately for each component.
For $0<Q<R$, one term of the exponential series gives
\[
 n^k\le (s/Q)^{sk}(k!)^s\exp(Qn^{1/s}).
\]
The sine series and its derivatives of every order converge absolutely
and uniformly. Completeness and continuity identify the sum with $v$
on the entire interval. Each even derivative vanishes at the two
endpoints. The displayed derivative bound follows with
$C_v=\sqrt{2/\pi}\,D\sum_{n\ge1}\exp(-(R-Q)n^{1/s})$.

Conversely, let $R$ be a spatial scale. Repeated integration by parts
uses the even boundary conditions at every step and yields
\[
 n^{2j}|\widehat v_n|
 \le D(s/R)^{2sj}((2j)!)^s,\qquad
 D=\sqrt{2/\pi}\,\pi C_v .
\]
Take $Q<q<R$. Raising to the power $1/s$, multiplying by
$(q/s)^{2j}/(2j)!$ and summing over $j$ gives
\[
 |\widehat v_n|^{1/s}\cosh\!\big((q/s)n^{1/s}\big)
 \le \frac{D^{1/s}}{1-(q/R)^2}.
\]
Hence $|\widehat v_n|\lesssim \exp(-q n^{1/s})$ and the spectral
series converges at $Q$, including the factor $n^2$ for the
displacement. All transfers used strict inequalities between the
radii, so this argument leaves membership at the common endpoint open.
\end{proof}

In particular, for a pair with exact power-logarithmic threshold
$(\gamma,b)$, the above spatial Gevrey conditions of order $s>0$
hold exactly when $1/s<\gamma$, or $1/s=\gamma$ and $b\ge0$.
This follows by testing the pure power $(1/s,0)$ against the
lexicographic threshold.

At a fixed smooth time, the two-way modal comparison preserves the
spectral summability set. Consequently the supremal spatial scale
is constant along the smooth orbit. The constants $C_v$ in the
derivative estimates may depend on time.

\subsection{Growth of each weighted energy}\label{sec:weighted}
Write $G_{\phi,r}(t)$ for $G_{\phi,r}(z(t))$ on the smooth orbit.
The two-way propagation argument preserves precisely which series
converge. Their sizes have a different behavior.

\begin{proposition}[Growth at every admissible positive radius]
Let $\phi(x)=x^\gamma\log(\mathrm e+x)^b$ with $0<\gamma<1$
and $b\in\mathbb R$, and write
$f(h)=h^{-1/(1-\gamma)}\log(1/h)^{b/(1-\gamma)}$.
Suppose a smooth solution satisfies $M(T-h)\asymp f(h)$.
For every fixed $r>0$ with $G_{\phi,r}(0)<\infty$,
the weighted energy is finite at every smooth time and
\[
  \log G_{\phi,r}(T-h)\asymp h f(h)
   =h^{-\gamma/(1-\gamma)}\log(1/h)^{b/(1-\gamma)}.
\]
This includes the critical radius if its series converges.
\end{proposition}
\begin{proof}
Finite-time propagation gives the summability assertion.
For each fixed $a>0$, $\phi(af(h))\asymp hf(h)$, and $hf(h)\to\infty$.
Write $t=T-h$, $G(t)=G_{\phi,r}(t)$ and let $E$ denote the conserved doubled physical energy.
The weight is positive and eventually increasing. It tends to infinity
and dominates $\log x$, so every sufficiently large $N$ satisfies
$\max_{1\le n\le N}\phi(n)\le\phi(N)$ and
$n^2\le\exp(r\phi(n))$ for $n\ge N$.
Taking $N=a f(h)$ with $a>0$ sufficiently small, the mass lower bound gives
\[
 E N^2+1\le M(t)^2
 \le E N^2+\exp(-r\phi(N)) G(t).
\]
Hence $\log G(t)\ge r\phi(N)$. For the reverse inequality split at
$N=f(h)$. The modes below the cut cost at most
$E\exp(2r\phi(N))$. On the remaining modes the modal estimate gives
\[
 \sum_{n>N}\exp(2r\phi(n))E_n(t)
 \le C G(0)\exp\bigl((C_0+I(h))/N\bigr).
\]
Since $I(h)\lesssim h f(h)^2$, the desired upper bound follows.
\end{proof}

\begin{corollary}[Pointwise finiteness and uniform boundedness]
Suppose $M$ is unbounded. For every $\delta>0$, $d\in\mathbb R$
and $r>0$ with $G_{\phi_{\delta,d},r}(0)<\infty$,
the weighted energy is finite at every smooth time and unbounded on $[0,T)$.
If $M(t)\to\infty$, it tends to infinity as $t\uparrow T$.
\end{corollary}
\begin{proof}
For fixed sufficiently large $N$, apply the lower estimate of the
preceding proof to $\phi_{\delta,d}$ whenever $M(t)^2\ge E N^2+1$.
This gives $G_{\phi_{\delta,d},r}(t)\ge \exp(r\phi_{\delta,d}(N))$.
The right-hand side can be taken arbitrarily large.
\end{proof}

\section{Further necessary growth of spectral moments}\label{sec:fractional}

\subsection{Pointwise growth without a spectral weight}
\label{asm:pointwise}

Let $M$ be unbounded on $[0,T)$, with $0<T<\infty$.
No smallness of the energy or regularity of the trace is assumed.
Keep the notation of Section~\ref{nec:section}, in particular
$h=T-t$, $C_*=\sqrt{1+2E}$ and $Z_\sigma=\sum n^{4\sigma}\mathcal E_n$.
Recall the classical energy estimate and continuation alternative
in \cite[Lemma~3.1 and Theorem~A]{GGalmost}. The first moment already
controls modal growth in \cite[(3.17)--(3.18)]{GGqa}. We use that
first-order method with explicit constants, then a quartic correction.
The cancellation of the cubic contribution to the energy in normal
form is familiar from \cite[(4.43), Lemma~4.8 and Remark~1.4]{BHtime}.
Martinez \cite[Section~1.2, Theorem~1]{Martinez} obtains modified
energies with a quintic bound controlled by the square of the
energy at Sobolev regularity $H^{5/4}\times H^{1/4}$, assuming
smallness in the energy space. In our notation the corresponding
squared norm is $Z_{1/8}$. Here we use finite projections and treat
the two alternatives for the terminal energy separately.

\begin{theorem}\label{asm:critical}
For every $t\in[0,T)$,
\begin{equation}\label{asm:first-order}
 hM(t)\ge 4/\sqrt{C_*},\qquad hZ_{1/4}(t)\ge 2/\sqrt{C_*}.
\end{equation}
Both $\int_0^T M(v)\,dv$ and $\int_0^T |c'(v)|\,dv$ diverge.
In fact
\begin{equation}\label{asm:full-limit}
 \lim_{h\downarrow0} h^{4\sigma} Z_\sigma(T-h)=\infty
 \qquad(\sigma\ge 1/4).
\end{equation}
In particular $hM(T-h)\to\infty$.

The set
\begin{equation}\label{asm:half}
 \mathcal P=\{h\in(0,T):\sqrt{C_*}\,h^{1/2}Z_{1/8}(T-h)>1\}
\end{equation}
accumulates at zero. Along this same set,
$h^{4\sigma} Z_\sigma(T-h)\to\infty$ for every $\sigma>1/8$.
The constant in \eqref{asm:half} concerns peaks. Theorem~\ref{asm:prefix} gives a pointwise bound with a different constant.
\end{theorem}

\begin{proof}
\emph{The first-order estimate.}
Write $D_n=(p_n^2+cn^2q_n^2)/\sqrt c$ as in the proof of
\eqref{nec:mode}, and set
\[
 a_n=(p_n^2-cn^2q_n^2)/\sqrt c,\qquad b_n=2n q_np_n,
 \qquad z=c'=\sum_n n b_n .
\]
The formula for $z$ follows from integration by parts and Parseval.
The modal equations give
\[
 a_n^2+b_n^2=D_n^2,\qquad
 D_n'=-\frac{z}{2c} a_n,\qquad
 a_n'=-2\sqrt c\,n b_n-\frac{z}{2c}D_n,\qquad
 b_n'=2\sqrt c\,n a_n .
\]
For $w=M$ or $w=|z|$ put $d(t)=\exp(-\int_0^t w(v)\,dv/4)$.
In either case $|z|\le cw$ by $(c')^2\le4(c-1)M^2$.
Each $D_n d^2$ is nonincreasing. As
$\mathcal E_n/\sqrt{C_*}\le D_n\le\sqrt{C_*}\mathcal E_n$,
we have $M(v)d(v)\le\sqrt{C_*}M(t)d(t)$ for $v\ge t$.
Thus $d(v)\to0$ at $T$. Taking $w=M$ and integrating
$-4d'=Md$ from $t$ to $T$ proves the first bound in
\eqref{asm:first-order}. For $w=|z|$ use
\[
 -2(d^2)'(v)=|z(v)|d(v)^2
 \le\sum_n nD_n(t)d(t)^2
 \le\sqrt{C_*}Z_{1/4}(t)d(t)^2 .
\]
This proves the second bound.

\emph{A finite correction.}
For a finite set $F$ write $Y=\sum_F nD_n$, $H=\sum_F n a_n$,
$P=\sum_F n b_n$. Set
\[
 k_{nm}=\frac{nm}{n+m},\quad L_{nm}=a_na_m-b_nb_m,\quad
 K_F=\sum_{n,m\in F} k_{nm}D_nD_m,\quad
 W=Y-\sum_{n,m\in F}\frac{k_{nm} L_{nm}}{8c^{3/2}} .
\]
The terms with a frequency from differentiating $L_{nm}$ have
the common factor $-2\sqrt c\,(n+m)$ multiplying
$b_na_m+a_nb_m$. Consequently
\[
 W'=\frac{P-z}{2c}H+z\sum_{n,m\in F} k_{nm}
     \frac{3L_{nm}+D_na_m+a_nD_m}{16c^{5/2}} .
\]
In particular
\begin{equation}\label{asm:quartic}
 |W-Y|\le K_F,\quad |W'|\le |P-z|Y+|z|K_F,\quad
 |z|\le Y+|P-z|.
\end{equation}
On any compact time interval before $T$ and for any $\eta>0$,
take $F=\{1,\ldots,N\}$ with $N$ sufficiently large. Then uniformly
there,
\begin{equation}\label{asm:truncate}
 |P-z|\le\eta,\qquad Z_{1/4}\le\sqrt{C_*}Y+\eta,\qquad
 Y\le\sqrt{C_*} Z_{1/4}.
\end{equation}
Indeed $|b_n|\le\mathcal E_n$ and the omitted first moment is
bounded by $M^2/N$. All later comparisons may use a different
finite $F$ for each compact interval.

\emph{The full limit.}
If $\Delta>0$, Proposition~\ref{weak:barrier} gives the limit for
all $\sigma>0$. Assume $\Delta=0$. For every $\varepsilon>0$
the sum of $\mathcal E_n$ off some fixed finite set is at most
$\varepsilon$ for all sufficiently late times, by the finite
projection argument in Theorem~\ref{nec:defect-clock}.
Using $k_{nm}\le m$ for $m$ in that set and $k_{nm}\le n$
outside it, we obtain
\[
 K_F\le A_\varepsilon+\sqrt{C_*}\varepsilon Y
\]
uniformly in $F$, since $\sum D_n\le \sqrt{C_*}E$.

Fix $0<\eta\le1/2$ and choose $\sqrt{C_*}\varepsilon\le\eta/2$.
For late enough times and any cutoff satisfying \eqref{asm:truncate},
we have $Y\ge1$ and $K_F\le\eta Y$ by \eqref{asm:first-order}.
Thus $Y/2\le W\le2Y$ and $|W'|\le3\eta Y^2\le12\eta W^2$.
Given late times $s<t<T$, choose a single such cutoff on $[s,t]$.
Integration of the reciprocal gives
\[
 \frac{1}{2\sqrt{C_*} Z_{1/4}(s)}
 \le \frac1{W(s)}
 \le \frac1{W(t)}+12\eta(t-s)
 \le \frac{4\sqrt{C_*}}{Z_{1/4}(t)}+12\eta(T-s).
\]
For fixed $\eta$ let $t\uparrow T$. This gives
$(T-s)Z_{1/4}(s)\ge1/(24\sqrt{C_*}\,\eta)$ for all $s$ sufficiently
close to $T$, with the interval depending on $\eta$. Letting $\eta$
decrease to zero proves \eqref{asm:full-limit} for $\sigma=1/4$.

\emph{The half-frequency moment.}
The kernel bound $2k_{nm}\le\sqrt{nm}$ gives
$2K_F\le C_*Z_{1/8}^2$. Suppose $\mathcal P$ misses an interval
$(0,h_0)$. Choose $\eta=1/8$ in \eqref{asm:truncate}. At every
sufficiently late time and for any cutoff as in that estimate,
$h\le1$, $2hK_F\le1$ and $hY\ge4$, the last by the critical limit.
Hence $K_F\le Y/8$ and
\[
 hW'\le hY/8+h(Y+1/8)K_F\le Y/8+(Y+1/8)/2
 \le W .
\]
Thus $(T-t)W(t)$ is nonincreasing on each such compact interval.
By \eqref{asm:truncate} and $Y/2\le W\le2Y$, for late $s<t<T$,
\[
 (T-t)Z_{1/4}(t)\le 4 C_* (T-s)Z_{1/4}(s)+1 .
\]
Fixing $s$ and sending $t$ to $T$ contradicts the critical limit.

\emph{Passage to higher moments.}
For zero defect, fix $\alpha>0$, $\beta>\alpha$ and $A>1$.
If $F_0$ is a fixed finite set with
$\sum_{n\notin F_0}\mathcal E_n\le\varepsilon$ at late times,
split its complement at $hn=A$ to get
\[
 h^\alpha Z_{\alpha/4}(t)
 \le O_{F_0}(h^\alpha)+A^\alpha\varepsilon+
       A^{\alpha-\beta} h^\beta Z_{\beta/4}(t).
\]
On any set where the left side has a fixed positive lower bound,
$h^\beta Z_{\beta/4}(t)\to\infty$. Indeed, choose $A$ arbitrarily
large, then $\varepsilon$ sufficiently small, then $h$ small.
Apply this with $\alpha=1$ on the full interval and with
$\alpha=1/2$ on $\mathcal P$. Positive defect was already covered
by Proposition~\ref{weak:barrier}.
\end{proof}

The full limit $hM(T-h)\to\infty$ and the stronger peak bound
\eqref{asm:smooth} are compatible. Neither gives a pointwise
power-logarithmic lower bound at the scale of Theorem~\ref{nec:rates}.

\subsection{A pointwise bound at the eighth power}
\label{asm:prefix-section}

A second modified energy gives a lower limit at the eighth power
for arbitrary conserved energy. We use coefficients depending on
lower frequencies, as in the approach of
\cite[Sections~2 and~3, especially Definition~3.1]{Martinez}.
For the affine Kirchhoff law we retain a strict initial segment at
each frequency and include half of the diagonal interaction. This
makes the uncancelled term at a finite cutoff explicit.

\begin{theorem}\label{asm:prefix}
Under the hypotheses of Theorem~\ref{asm:critical} set
\[
 S=\sqrt{C_*},\qquad A=C_*+3E,\qquad K=1+16(2S)^3 .
\]
Then
\begin{equation}\label{asm:eighth-liminf}
 \liminf_{h\downarrow0}\sqrt h\,Z_{1/8}(T-h)
 \ \ge\ \frac{1}{A\sqrt{2K}} .
\end{equation}
For every $\sigma>1/8$,
\begin{equation}\label{asm:fractional}
 \lim_{h\downarrow0} h^{4\sigma}Z_\sigma(T-h)=+\infty .
\end{equation}
\end{theorem}

\begin{proof}
If $\Delta>0$, Proposition~\ref{weak:barrier} gives divergence for
every $\sigma>0$. Suppose $\Delta=0$. Write
$e_i=\mathcal E_i$, $w_i=\sqrt i$, $U=\sum_i w_i e_i=Z_{1/8}$,
$U_N=\sum_{i<N}w_i e_i$, using positive integer frequencies.
Set
\[
 \begin{gathered}
 s_i=i^2q_i^2,\qquad b_i=2i q_i p_i,\qquad z_i=i b_i=s_i',\\
 c_i=1+\sum_{n<i}s_n,\qquad d_i=c_i'=\sum_{n<i}z_n,\qquad
 r_i=\sqrt{c_i},\qquad g_i=c-c_i .
 \end{gathered}
\]
Since $|b_i|\le e_i$, we have
\[
 1\le c_i\le C_*,\qquad |d_i|\le w_iU,\qquad
 0\le w_i g_i\le U.
\]
In particular $i g_j\le w_j U$ when $i\le j$.

\emph{Two-frequency cancellation.}
For $i\le j$ let
\[
 a_{ji}=p_i^2/c_j-s_i,\qquad y_{ji}=p_i^2/c_j+s_i .
\]
The modal equations give
\begin{align*}
 a_{ji}'&=-2z_i+H_{ji},&
 y_{ji}'&=H_{ji},&
 b_i'&=2i c_j a_{ji}+J_{ji},\\
 H_{ji}&=-\frac{g_j z_i+d_j p_i^2/c_j}{c_j},&&&
 J_{ji}&=-2 i g_j s_i .
\end{align*}
Thus $|a_{ji}|\le y_{ji}\le e_i$ and
$|H_{ji}|,|J_{ji}|\le 2w_j U e_i$.
Both $(1/c_j)'$ and $(1/(2r_j))'$ are bounded in absolute value
by $w_j U$.

For the diagonal part of the energy take
\[
 B_i=\frac{w_i}{r_i}\left(p_i^2+c_i s_i+\tfrac12 s_i^2\right),
 \qquad \Phi_i=\frac{w_i z_i}{r_i}.
\]
Direct differentiation gives
\[
 B_i'=\Omega_i-\frac{w_i}{2r_i}a_{ii}d_i-\Phi_i g_{i+1},
 \qquad
 \Omega_i=-\frac{w_i d_i s_i^2}{4 c_i r_i}.
\]
Here $|\Omega_i|\le U(w_i e_i)^2$ and $|\Phi_i|\le i^2 e_i$.
For $i<j$ define
\[
 \lambda_{ij}=\frac{i}{2(w_i+w_j)(i+j)},\quad
 P_{ij}=\frac{1}{2r_j}
 \left(w_i s_i y_{jj}+i\lambda_{ij}a_{ji}a_{jj}
                 +j\lambda_{ij}\frac{b_i b_j}{c_j}\right).
\]
Both coefficients $i\lambda_{ij}$ and $j\lambda_{ij}$ lie in $[0,w_i]$.
Using $2\lambda_{ij}(j^2-i^2)=(w_j-w_i)i$, we find
\[
 P_{ij}'=\frac{z_i}{2r_j}
       \left(w_i y_{jj}+(w_j-w_i)a_{jj}\right)+R_{ij},
 \qquad
 |R_{ij}|\le 14 U(w_i e_i)(w_j e_j).
\]
Indeed, in units of $U(w_i e_i)(w_j e_j)$ the three terms inside
the parentheses defining $P_{ij}$ contribute errors at most
$2$, $4$ and $5$, respectively. These arise from $H$, $J$ and
$(1/c_j)'$. Differentiating the prefactor contributes at most $3$.
The leading term equals
\[
 \frac{w_j}{2r_j} a_{jj}z_i+\Phi_i s_j+L_{ij},\qquad
 L_{ij}=w_i z_i s_j(1/r_j-1/r_i).
\]
Since $|1/r_j-1/r_i|\le c_j-c_i\le g_i$,
$|L_{ij}|\le U(w_i e_i)(w_j e_j)$.

\emph{The finite identity.}
Let $W_N=\sum_{j<N}(B_j+\sum_{i<j}P_{ij})$.
Using $g_{i+1}=\sum_{i<j<N}s_j+g_N$ gives
\begin{align}
 W_N'&=\sum_{j<N}\biggl(\Omega_j+\sum_{i<j}(L_{ij}+R_{ij})\biggr)
               -g_N\sum_{i<N}\Phi_i,\label{asm:prefix-finite}\\
 |W_N'|&\le16 U^3+M^2g_N.\label{asm:prefix-error}
\end{align}
Only finite sums have been differentiated. Moreover
\[
 w_i e_i/S\le B_i\le C_* w_i e_i,\qquad
 \sum_{i<j}|P_{ij}|\le 3U_j e_j .
\]
The upper bound on $B_i$ uses $c_i+s_i\le C_*$.
In particular $W_N\le A U$ for all $N$.

\emph{Comparison on late intervals.}
As the defect vanishes, choose a finite set $F$ with
$\sum_{j\notin F}e_j\le1/(6S)$ for all sufficiently late times.
For $j\in F$ use $U_j\le w_j E$, and for $j<N$ outside $F$
use $U_j\le U_N$. For some fixed $B\ge0$ this yields
\[
 \sum_{j<N}\sum_{i<j}|P_{ij}|\le B+U_N/(2S),\qquad
 U_N\le 2S(B+W_N).
\]
For any late $s<t<T$ take a single $N$ so large that
$U-U_N\le1$ and $M^2g_N\le1$ on $[s,t]$. Indeed
$w_N(U-U_N)\le M^2$ and $w_N g_N\le U\le M^2$, while $M^2$ is
continuous on this compact interval. For $V_N=1+B+W_N$ we now have
\[
 V_N\ge1,\qquad U\le2S V_N,\qquad
 V_N\le1+B+AU,\qquad |V_N'|\le K V_N^3 .
\]
Consequently $V_N(s)^{-2}\le V_N(t)^{-2}+2K(t-s)$.
Choose $T-t\in\mathcal P$ as in \eqref{asm:half}.
Then $V_N(t)^{-2}\le4S^4(T-t)$, so
\[
 1\le \bigl(4S^4(T-t)+2K(T-s)\bigr)(1+B+A U(s))^2 .
\]
The cutoff has disappeared. For fixed $s$ let $t$ tend to $T$
through these times, then let $s$ tend to $T$. This gives
\eqref{asm:eighth-liminf}. The final moment splitting argument
of Theorem~\ref{asm:critical} with $\alpha=1/2$ now works on the
whole late interval and yields \eqref{asm:fractional}.
\end{proof}

\subsection{A trace criterion at the eighth power}
\label{asm:trace-section}

The comparison in Theorem~\ref{asm:prefix} can be run backwards
from the terminal state if one also includes a weighted tail.
To do this we need to correct interactions across the cutoff.

\begin{theorem}\label{asm:trace}
Let a smooth solution on $[0,T)$, $0<T<\infty$, have modal trace
$(x^*,p^*)$ in strain and velocity coordinates, so that
$x_i^*=\lim_{t\uparrow T}i q_i(t)$ and $p_i^*=\lim_{t\uparrow T}p_i(t)$.
Then
\[
 \sup_{0\le t<T} M(t)<\infty
 \quad\Longleftrightarrow\quad
 \Delta=0\ \text{ and }\
 \sum_i \sqrt i\,\bigl((x_i^*)^2+(p_i^*)^2\bigr)<\infty .
\]
The condition $\Delta=0$ is equivalent to strong convergence in the energy space.
\end{theorem}
\begin{proof}
Necessity follows from the first-moment criterion and
$\sqrt i\le i$. For sufficiency suppose both trace conditions hold
but $M$ is unbounded. Retain the notation of the proof of
Theorem~\ref{asm:prefix}. Define
\[
 H_N=E-\sum_{i<N}(p_i^2+s_i)
        -\tfrac12\left(\sum_{i<N}s_i\right)^2,\quad
 Y_N=U_N+w_N H_N,\quad D_N=H_N/c_N .
\]
The exact identities and bounds
\begin{align*}
 H_N&=\sum_{j\ge N}p_j^2+c_N g_N+\tfrac12g_N^2,&
 H_N'&=d_N g_N,\\
 \sum_{j\ge N}e_j&\le H_N\le (1+C_*)\sum_{j\ge N}e_j,&
 D_N'&=d_N(g_N-D_N)/c_N
\end{align*}
follow from conservation of energy and the finite equations.
For each $i\le N$ we have $|d_i|\le w_iY_N$ and $w_i g_i\le Y_N$.
Indeed, split $g_i$ into $\sum_{i\le j<N}s_j+g_N$.
Consequently the double sum and diagonal in
\eqref{asm:prefix-finite} have total absolute value at most $16Y_N^3$.

\emph{Corrections across the cutoff.}
For integers $i<N\le j$ put
\[
 \mu_{ij}=\frac{(w_N-w_i)i}{2(j^2-i^2)},\qquad
 Q_{ij}=\frac{\mu_{ij}}{2r_N}
     \left(i a_{Ni}a_{Nj}+j\,b_i b_j/c_N\right).
\]
Here $a_{Nj}=p_j^2/c_N-s_j$ also for $j\ge N$.
The two coefficients $i\mu_{ij},j\mu_{ij}$ are nonnegative
and bounded by $w_i$. Moreover $j^2\mu_{ij}\le w_i N$, since
$w_N-w_i=(N-i)/(w_N+w_i)$ and
$j(N-i)\le N(j-i)$. Thus
\begin{align*}
 |Q_{ij}|&\le 2 w_i e_i e_j,\\
 Q_{ij}'&=\frac{w_N-w_i}{2r_N}z_i a_{Nj}+\widetilde R_{ij},&
 |\widetilde R_{ij}|&\le 11Y_N(w_i e_i)(w_N e_j).
\end{align*}
For the last inequality, use the formulas for $H_{Ni},J_{Ni}$
and $H_{Nj},J_{Nj}$ in the preceding proof, with the common
coefficient $c_N$. Each term involving $j g_N$ is multiplied by
$i\mu_{ij}$ or $j\mu_{ij}$. Hence its coefficient is at most
$w_i N g_N\le w_i w_N Y_N$. The two products inside $Q_{ij}$
contribute errors at most $4$ and $5$ in the displayed units,
and differentiating $1/(2r_N)$ contributes at most $2$.

For $L\ge N$ form the finite energy
\[
 P_{N,L}=W_N+\frac{w_N H_N}{r_N}
       +\sum_{i<N}\frac{w_i s_i D_N}{2r_N}
       +\sum_{i<N}\sum_{N\le j<L} Q_{ij}.
\]
The derivative of the second term is
$w_N d_N(2g_N-D_N)/(2r_N)$.
In the third term, the part from differentiating $D_N/(2r_N)$
is bounded in absolute value after summation by $3Y_N^3$,
using $|D_N'|\le2w_NY_N H_N$.
After including the boundary term of \eqref{asm:prefix-finite}
and the leading terms of $Q_{ij}'$, what remains to be estimated is
\[
 \sum_{i<N}w_i z_i g_N(1/r_N-1/r_i)
 -\sum_{i<N}\frac{(w_N-w_i)z_i}{2r_N}
 \left(D_N-2g_N-\sum_{N\le j<L}a_{Nj}\right).
\]
The first sum is bounded by $Y_N^3$ since
$|1/r_N-1/r_i|\le g_i$ and $i g_i\le w_NY_N$.
Subtracting the two finite energy formulas at $N,L$ gives
\[
 D_N-2g_N-\sum_{N\le j<L}a_{Nj}
   =\frac{H_L+(c_L-c_N)^2/2}{c_N}-2g_L.
\]
Its absolute value is bounded by $H_N^2+3H_L$, since
$0\le c_L-c_N\le g_N\le H_N$ and $g_L\le H_L$.
Using $\sum_{i<N}|z_i|\le w_NU_N$ and $w_N H_N\le Y_N$ now gives
\begin{equation}\label{asm:trace-derivative}
 |P_{N,L}'|\le 32Y_N^3+3N U_N H_L.
\end{equation}
For any fixed $N$ the last term can be made at most one
throughout any compact interval before $T$ by increasing $L$,
since $U_N\le M^2$ and $w_L H_L\le(1+C_*)M^2$.

\emph{Comparison at the trace.}
For all sufficiently large $N$ and all sufficiently late times,
$H_N\le 1/(12S)$ by the zero defect and energy tightness.
Indeed, $H_N\le C_*\sum_{j\ge N}e_j$, so one cutoff suffices
for all larger $N$.
As proved above, $U_N\le2S(B+W_N)$ with $B\ge0$ independent of $N$.
The last two terms in $P_{N,L}$ have total absolute value at most
$3 U_N H_N\le U_N/(4S)$. The bound $W_N\le A U_N$ follows from
$\sum_{i<j}|P_{ij}|\le3 U_j e_j$.
Consequently $V=1+B+P_{N,L}$ satisfies
\[
 1\le V,\qquad Y_N\le4S V,\qquad
 V\le1+B+(C_*+6E+1)Y_N .
\]
For an $L$ chosen on a compact interval as above, we have
$|(V^{-2})'|\le 2K'$ there, with $K'=1+32(4S)^3$.

For fixed $N$ the quantity $Y_N$ involves only finitely many
coordinates and the conserved energy, so it has a terminal limit
$Y_N^*$. Since $\Delta=0$, the same estimate for $H_N$ at the trace
gives $Y_N^*\le (2+E)\sum_j w_j e_j^*$, using $C_*\le1+E$.
Thus choose
$D>\sup_N Y_N^*$ and let $J=1+B+(C_*+6E+1)D$.
Take $s$ so late that $2K'(T-s)\le1/(2J^2)$.
For each sufficiently large $N$ choose $t\in(s,T)$ with $Y_N(t)<D$,
then choose $L$ on $[s,t]$. We get
\[
 1/J^2\le V(t)^{-2}\le V(s)^{-2}+2K'(t-s),
 \qquad U_N(s)\le4S V(s)\le8SJ .
\]
Letting $N\to\infty$ gives a uniform bound on $U(s)$ at all such
late times, contrary to \eqref{asm:half}.
\end{proof}

\subsection{From integrated growth to fractional energies}

Put $P=1/(1-\gamma)$, $k=2P-1$, $q=2bP$,
$L=\log(1/h)$, $f=h^{-P}L^{bP}$ and $G=hf^2=h^{-k}L^q$.
All comparisons in this subsection are for $0<h<1$ close to zero.
The primitive satisfies $I'(h)=-M(T-h)^2$ and
\[
  -G'(h)=f^2(k+q/L).
\]
If $M(T-h)^2\le a f^2$ eventually and $d>a/k$, take
$a/k<c<d$. Then $(I-cG)'\ge0$ near zero, so
$I\le cG+O(1)\le dG$ there, since $G\to\infty$.
Reversing the inequalities gives the companion lower comparison.
Consequently $M(T-h)\asymp f$ implies $I\asymp G$, and
$\liminf I/G\ge B>0$ implies $\limsup M(T-h)/f\ge\sqrt{kB}$.
Only this last implication uses a limit superior.

\begin{proposition}\label{prop:fractional-peaks}
Suppose $M$ is unbounded on $[0,T)$ and the initial data have
positive radius for $\phi(x)=x^\gamma\log(\mathrm e+x)^b$, where
$0<\gamma<1$ and $b$ is real. Then
\begin{equation}\label{eq:fractional-peaks}
  \limsup_{h\downarrow0}\frac{Z_\sigma(T-h)}{f(h)^{4\sigma}}>0
\end{equation}
if $4\sigma>1-\gamma$, or if $4\sigma=1-\gamma$ and $b\ge-1$.
If $\liminf_{h\downarrow0} I(h)/G(h)<\infty$, the same conclusion
holds for every $\sigma>0$.
\end{proposition}

\begin{proof}
Write $\alpha=4\sigma$ and $I=I(h)$. The integral lower bound gives
$I\ge B_0G$ eventually for some $B_0>0$. Fix a summable radius $r>0$.
The coarse modal estimate gives constants $a_0,C_0\ge0$ such that
\[
  E_n(T-h)\le C_0 E_n(0)\exp((I+a_0)/n).
\]
At each fixed smooth time this bound implies summability of every
polynomial energy moment. At the modes with $rn\phi(n)\ge I+a_0$,
the sum of $n^2 E_n(T-h)$ is uniformly bounded by
$C_0\sum_n n^2\exp(r\phi(n)) E_n(0)<\infty$.

First let $4\sigma$ meet the stated power or endpoint condition.
Since $\log I\gtrsim L$, the function $(\log I)/\sqrt L$ tends
to infinity. Its derivative is negative for arbitrarily small $h$,
which gives
\[
  hM(T-h)^2>\tfrac12 J,\qquad J=I\frac{\log I}{L}\gtrsim G .
\]
Choose $\varepsilon>0$ small. Modes below $\varepsilon f$ contribute at
most $E\varepsilon^2f^2$ to $M^2$, where $E$ is the doubled energy.
On the remaining modes it suffices to treat
$n\ge\varepsilon f$ and $rn\phi(n)\le I+a_0\le2I$.
Then $n\le I$ for small $h$, since $r\phi(n)\to\infty$.
The function
\[
  x^{\alpha-1}\phi(x)\log(\mathrm e+x)
     =x^{\alpha+\gamma-1}\log(\mathrm e+x)^{b+1}
\]
is eventually nondecreasing, including at equality when $b=-1$.
At $\varepsilon f$ it is comparable with $hf^\alpha L$ by
$\log(\mathrm e+\varepsilon f)/L\to P$ and $hf^{1-\gamma}=L^b$.
Hence $hf^\alpha L\,n^2\lesssim I n^\alpha\log I$. Summation gives
\[
  M^2\le E\varepsilon^2 f^2+O(1)+
             C_\varepsilon\frac{J}{hf^\alpha} Z_\sigma .
\]
At the selected times the first two terms are at most $J/(4h)$
by the choice of $\varepsilon$ and then of $h$. This proves
\eqref{eq:fractional-peaks}.

For the last assertion take $R>0$ with $I<RG$ for arbitrarily
small $h$. Set $d=k/2$. There are arbitrarily small $h$ with both
$I<RG$ and $hM^2>d I$. Indeed, $h^d I\to\infty$, so the second
inequality holds arbitrarily close to zero. If the two never hold
together near zero, then $(RG-I)'\le0$ wherever $RG-I>0$ there,
since $k+q/L>d$. By the mean value theorem on the positive set,
one positive value forces positivity at all smaller $h$, a
contradiction.

At these common times the middle modes satisfy
$rn\phi(n)\le2RG$. For fixed $A>0$,
\[
  \frac{rAf\,\phi(Af)}{G}\longrightarrow
        r A^{1+\gamma}P^b .
\]
Choosing $A$ large and using eventual monotonicity gives
$n\le Af$. Thus on $\varepsilon f\le n\le Af$,
$n^2\le A^2\varepsilon^{-\alpha}f^{2-\alpha}n^\alpha$ for every
$\alpha>0$. The same low and high estimates as before now imply
\eqref{eq:fractional-peaks} from $M^2>dI/h\ge dB_0 f^2$.
\end{proof}

\clearpage
\subsection{A compensation by the spectral weight}

\begin{proposition}\label{prop:compensated}
Let $M$ be unbounded and suppose $r>0$ is an admitted radius for any
real spectral weight $\phi$. Put $y_n=n\max(1,\phi(n))$. Then
\[
  \limsup_{h\downarrow0} h\log(1/h)
    \sum_{n\ge1}\frac{n^2 E_n(T-h)}{y_n\log(\mathrm e+y_n)}\ge4r .
\]
If $0<\gamma<1$, $b\in\mathbb R$, $\phi(n)=n^\gamma\log(\mathrm e+n)^b$, and $M(T-h)\asymp f(h)$,
the series is comparable to $1/(h\log(1/h))$ on a terminal interval.
\end{proposition}
\begin{proof}
Denote the series by $D_\phi$. It converges since $y_n\ge1$.
Fix $0<z<c<4r$ and $c/2<d<2r$. As $I\to\infty$, the corrected
modal exponent is at most $dI/(cn)$ at all sufficiently late times.
Thus modes with $cy_n\ge I$ contribute $O(1)$ to $M^2$, by
$\sum n^2\exp(d\max(1,\phi(n)))E_n(0)<\infty$.
For $cy_n<I$ one has $z y_n\log(\mathrm e+y_n)\le I\log I$
eventually, since $\log(\mathrm e+I/c)=\log I+O(1)$. Hence
$zM^2\le I\log I\,D_\phi+O(1)$. Put $L=\log(1/h)$.
For each $0<s<1$ the function $(\log I)/L^s$ tends to infinity,
by the smooth integral bound. At arbitrarily small $h$ its derivative
is negative, so $hM^2>sI\log I/L$. Therefore
$hLD_\phi>zs-o(1)$ along such a sequence. Send $s\uparrow1$ and $z\uparrow4r$.

For the last assertion, $I\asymp hf^2$ and $\log I\asymp L$.
Hence $zM^2\le I\log I\,D_\phi+O(1)$ gives $D_\phi\gtrsim1/(hL)$.
The multiplier is bounded by $V(n)=n^{1-\gamma}\log(\mathrm e+n)^{-1-b}$.
Both $V(x)$ and $x^2/V(x)$ increase eventually, and
$V(f)\asymp1/(hL)$. Splitting at $f$ therefore gives
$D_\phi\lesssim V(f)(E+M^2/f^2)\lesssim1/(hL)$.
\end{proof}

\section{Formal statements and provenance}\label{sec:formal}

The accompanying Lean development uses Lean 4.37.1 and the pinned
Mathlib revision in the dependency manifest. The statement module
\ttt{Challenge} imports only Mathlib. Its placeholders specify the
comparison targets. The proof module \ttt{Solution} imports the
construction and the universal bounds independently.

The zero-based index $i$ in the code represents frequency $i+1$.
The predicate \ttt{Data} requires summability. When using a real
supremum we check membership at a positive radius and boundedness
of the admissible set, or use the equivalent positive-supremum
condition. The infinite-radius case uses a separate quantifier
over all positive radii. The predicate \ttt{Comparable} uses two
positive constants and an eventual estimate. An upper-limit lower
bound is given by a frequent inequality for every strictly smaller
constant. The analogous lower-limit bound uses an eventual
inequality. Both allow infinite growth.

The predicate \ttt{Outcome} includes convergence of all displacement
and velocity coordinates in the energy representation. Their norm
bound makes this equivalent to weak convergence. The formalization
also proves convergence for the weak topology of the product space
with the Dirichlet graph norm. The solution is unique on the common
time interval of any two smooth solutions with these data, and $T$
is the greatest endpoint of such a half-open interval.

\clearpage
In the
table, names without a prefix belong to \ttt{Kirchhoff.Sharp}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.43\linewidth}
 >{\raggedright\arraybackslash}p{.53\linewidth}@{}}
\toprule
Mathematical statement & Lean declaration\\
\midrule
Theorem~\ref{thm:power} and Corollary~\ref{cor:gevrey}
 & \ttt{power\_log\_string}, \ttt{gevrey\_string}\\
Theorem~\ref{thm:necessary}
 & \ttt{necessary\_rates}, \ttt{necessary\_exact\_radius}\\
Theorem~\ref{thm:schedule}
 & \ttt{general\_string}, \ttt{natural\_string}\\
Theorem~\ref{nat:theorem} and Corollary~\ref{nat:oscillations}
 & \ttt{physicalWeight\_iff}, \ttt{physicalWeight\_all\_iff}\\
Theorem~\ref{sch:classification}
 & \ttt{iter\_schedule\_linear\_iff}, \ttt{iter\_schedule\_square\_iff}\\
Theorem~\ref{thm:doubles}
 & \ttt{double\_string}, \ttt{iterated\_string}\\
Theorems~\ref{nec:general} and \ref{asm:both}
 & \ttt{positive\_clock}, \ttt{generalized\_clock}, \ttt{costTail\_peaks}\\
Theorem~\ref{nec:defect-rates}
 & \ttt{TracePair.necessary\_rates}, \ttt{TracePair.critical\_rates}\\
Theorem~\ref{nec:osc}
 & \ttt{TracePair.critical\_mean\_oscillation}\\
Theorems~\ref{nec:transfer} and \ref{nec:virial}
 & \ttt{TracePair.radius\_transfer}, \ttt{TracePair.virial\_average}\\
Theorem~\ref{nec:terminal-derivative}
 & \ttt{TracePair.strong\_left\_derivative}\\
Theorems~\ref{iv:matching} and \ref{iv:integer}
 & \ttt{sampled\_string}, \ttt{integerWeight\_iff\_window}, \ttt{integer\_tail\_string}\\
Theorem~\ref{dil:theorem}
 & \ttt{Dilation.Upper.necessary\_exact}, \ttt{dilation\_string}\\
Theorem~\ref{iv:bounds}
 & \ttt{double\_necessary}, \ttt{iter\_necessary}, \ttt{TracePair.iter\_critical}\\
Theorem~\ref{weak:trace} and Corollary~\ref{weak:power}
 & \ttt{terminal\_graph}, \ttt{TracePair.bounded\_iff}, \ttt{TracePair.terminal\_power\_log}\\
Theorem~\ref{weak:virial}
 & \ttt{TracePair.virial\_power\_log}\\
Sections~\ref{sec:spatial} and \ref{sec:weighted}
 & \ttt{Threshold.spatial\_radius}, \ttt{weighted\_log\_rate}\\
Theorems~\ref{asm:critical} and \ref{asm:prefix}
 & \ttt{universal\_mass}, \ttt{universal\_eighth\_lower}, \ttt{universal\_fractional}\\
Theorem~\ref{asm:trace}
 & \ttt{TracePair.bounded\_iff\_eighth}\\
\bottomrule
\end{tabular}
\end{center}

The verified connections and the finite-dimensional inversion,
the Dirichlet realization, and the original fixed-time weighted
propagation argument are based on \cite{Xu,XuG}. The new proof
retains the computational certificates for the same four connections.
The dependence of the selection on a general schedule, the use of
measured returns over periods of generations, the spectral tests
and the resulting growth theorems are developed here. The source
distribution includes a detailed correspondence between statements
and proofs.

\clearpage
\paragraph{Authorship and use of AI.}
Jianuo Xu specified the research problem, the target estimates,
and the starting constructions. OpenAI Codex was used extensively
for the mathematical arguments, literature checks, development and
repair of the Lean proofs, preparation of the manuscript and
verification. AI systems generated most of the text and new proof
code. The checks described here are automated. No independent
human review of the new proofs or line-by-line reading of the
manuscript is claimed.

\paragraph{Licence.}
\textcopyright\ Jianuo Xu. The original text and accompanying
original code are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons
Attribution 4.0 International}. Adapted work by Jianuo Xu from
\cite{Xu,XuG} is credited under the same licence. Third-party
dependencies retain their respective licences.

\end{document}